%% file: main.tex
\documentclass[11pt]{article}
\usepackage[a4paper,margin=2.5cm]{geometry}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs,longtable,array,calc,enumitem}
\usepackage{pgfplots}
\pgfplotsset{compat=1.18}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\R}{\mathbb{R}}
\newcommand{\E}{\mathbb{E}}
\providecommand{\tightlist}{\setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}}

\allowdisplaybreaks
\title{Two ReLU teacher neurons need one extra student neuron,\\ three can trap a student of any width}
\author{Sebastian Senge\\Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We study the population squared loss of a student $\sum_{i\le m}\sigma(w_i\cdot x)$ with $\sigma=\mathrm{ReLU}$ and output weights $1$ that learns a teacher of the same form with two or three neurons, for rotation-invariant input in $\R^d$, $d\ge2$.
\begin{itemize}[nosep]
\item Two teacher neurons of any lengths at an angle below $\pi$: for every width $m\ge3$, every local minimum is a global minimum. For $m=2$ this fails at every such angle when one neuron is short enough.
\item Two opposite teacher neurons with length ratio $\rho\le1$: for $m\ge2$, a local minimum with positive loss exists if and only if $\rho<2/m$.
\item Two teacher neurons of equal length: every local minimum is global, for every angle and every $m\ge2$. We give all critical points with rows in the teacher plane.
\item Three unit teacher neurons at angles $-a,0,a$ in a plane: for every $0<a<2\pi/3$ and every $m\ge3$ there is a local minimum with positive loss. This is stable under small changes of the teacher, and every open cone contains such teachers.
\item Three teacher neurons of lengths $1,\rho,1$ at angles $-a,0,a$ with $a$ small: if $\rho<(2+4\sqrt7)/3\approx4.194$, there is a local minimum with positive loss at every width $m\ge3$. Otherwise every local minimum is global for every $m\ge4$. We also give a criterion for any number of neurons in a narrow cone.
\end{itemize}
So one additional neuron removes all bad local minima for two teacher neurons below angle $\pi$, and for three teacher neurons no width does in general. Parts of the proofs are finite sets of inequalities, verified with exact rational interval arithmetic.
\end{abstract}

\section{Introduction}

A student network that is wider than its teacher is easier to train. Experiments with small ReLU networks show that a few additional neurons make bad local minima rare \cite{common,mild}. How many neurons are needed so that no bad local minimum is left at all? We answer this for the smallest teachers in the standard model with fixed output weights.

\paragraph{Model.} Let $\sigma(t)=\max(t,0)$. The teacher has neurons $v_1,\dots,v_k\in\R^d$ and the student has rows $w_1,\dots,w_m\in\R^d$, with $d\ge2$. The loss is
\[
 L(W)=\tfrac12\,\E\bigl(f^*(x)-f_W(x)\bigr)^2,\qquad
 f^*(x)=\sum_{j\le k}\sigma(v_j\cdot x),\quad f_W(x)=\sum_{i\le m}\sigma(w_i\cdot x),
\]
where the law of $x$ is rotation invariant with $\E|x|^2=d$, for example standard Gaussian. Since the integrand is homogeneous of degree two, all these laws give the same loss. For $m\ge k$ the minimum of $L$ is $0$. A local minimum with positive loss is called \emph{spurious}. Local minima need not be strict.

\paragraph{Previous results.} For orthonormal teachers with $6\le k\le20$ neurons and $m=k$ there are spurious local minima \cite{common}. If the row lengths of a non-global minimum of width $m\le k$ sum to at most $k$, some row can be divided into two parallel rows so that the result is a saddle \cite{mild}. For larger orthonormal teachers and one or two additional neurons, families of local minima with several neurons pointing against the teacher were found to persist in \cite{sharp}, by numerical solution of the critical point equations under a symmetry assumption and by simulation. For symmetric spurious minima with orthonormal teachers it was proved in \cite{annihilation} that additional neurons can turn them into saddles, and that less symmetric minima need more additional neurons. For monomial activations of even degree and trained output weights there are bad local minima at every sufficiently large width \cite{poly}. For ReLU networks of width $m$ with biases and signed output weights there is a strongly convex polynomial target on a box for which minima with any number of distinct hinge planes from $1$ to $m$ attract open sets of starts \cite{effective}. For smooth activations, the critical points that arise when a neuron is split into parallel copies were classified in \cite{plateau}. For $k=m=2$, the absence of spurious local minima for unit teachers was conjectured in \cite{tian} and proved in \cite{two} for angles up to $\pi/2$ and nonzero rows, with a complete list of the critical points. For rows in the teacher plane, the list in \cite{two} extends up to the angle $\alpha_c\approx127.52^\circ$ defined below, and further critical points above $\alpha_c$ are given there. For teachers with any number of neurons, all rows at a local minimum lie in the span of the teacher \cite{skip}. For planar teachers, a learned linear skip connection removes all spurious local minima with non-negative output weights, and without it the teacher with unit neurons at angles $0,5\pi/6,4\pi/3$ has a spurious local minimum at every width $m\ge3$ \cite{skip}.

\paragraph{Results.} Table~\ref{tab:main} summarizes the paper. The first theorem is about two teacher neurons of equal length. Let $\alpha_c\approx127.52^\circ$ be the solution of $\tan(\alpha/2)=\pi-\alpha/2$ in $(\pi/2,\pi)$.

\begin{table}[t]
\centering
\caption{Existence of spurious local minima. For two neurons $\rho\le1$ is the ratio of the lengths. In the last two rows $\rho_*=(2+4\sqrt7)/3$.}
\label{tab:main}
\begin{tabular}{@{}lll@{}}
\toprule
Teacher & Student width & Spurious local minimum\\
\midrule
two neurons, $\rho=1$, any angle & every $m\ge2$ & none\\
two neurons, angle $<\pi$ & $m=2$ & exists for small $\rho$\\
two neurons, angle $<\pi$ & every $m\ge3$ & none, for every $\rho$\\
two neurons, angle $\pi$ & every $m\ge2$ & exists if and only if $\rho<2/m$\\
three unit neurons at $-a,0,a$, $0<a<2\pi/3$ & every $m\ge3$ & exists\\
lengths $1,\rho,1$ at $-a,0,a$, small $a$, $\rho<\rho_*$ & every $m\ge3$ & exists\\
lengths $1,\rho,1$ at $-a,0,a$, small $a$, $\rho\ge\rho_*$ & every $m\ge4$ & none\\
\bottomrule
\end{tabular}
\end{table}

\begin{theorem}[equal lengths]\label{thm:angle}
Let the teacher consist of two unit vectors at angle $0<\alpha\le\pi$ and let $m\ge2$. Then every local minimum of $L$ is a global minimum. The critical points with all rows nonzero and in the teacher plane that are not global minima are the following, up to splitting the length on a ray among parallel rows.
\begin{enumerate}[label=(\roman*),nosep]
\item For every $\alpha<\pi$ there are three families with all rows on the line of the bisector: on its ray, on the opposite ray, or on both.
\item For $\alpha_c<\alpha<\pi$ there are in addition two families on a single ray strictly between the bisector and a teacher neuron, and two families on two non-parallel rays with different lengths. The two members of each pair are mirror images.
\item For $\alpha=\pi$ there are the three families on the line perpendicular to the teacher and the points with all rows on one teacher neuron.
\end{enumerate}
All of them are saddles.
\end{theorem}

\begin{theorem}[different lengths]\label{thm:lengths}
Let the teacher consist of two vectors of lengths $1$ and $\rho$, $0<\rho\le1$, at angle $0<\alpha\le\pi$.
\begin{enumerate}[label=(\roman*),nosep]
\item For every $\alpha<\pi$ there is $\rho_0(\alpha)>0$ such that for $m=2$ and all $0<\rho<\rho_0(\alpha)$ the loss has a strict spurious local minimum.
\item For every $\alpha<\pi$, every $\rho$ and every $m\ge3$, every local minimum of $L$ is a global minimum.
\item For $\alpha=\pi$ and $m\ge2$ there is a spurious local minimum if and only if $\rho<2/m$.
\end{enumerate}
\end{theorem}

\begin{theorem}[three neurons]\label{thm:three}
Let the teacher consist of three unit vectors in a plane at angles $-a,0,a$ with $0<a<2\pi/3$.
\begin{enumerate}[label=(\roman*),nosep]
\item For $m=3$ there is a strict spurious local minimum with a positive definite Hessian. Two rows have length $s$ and angles $\pm b$, the third has length $r<1$ and angle $\pi$.
\item For every $m\ge3$ there is a spurious local minimum with the same loss, given by any division of the third row into $m-2$ parallel rows of positive lengths.
\item There is a neighbourhood of the teacher in $(\R^d)^3$ in which every teacher has a spurious local minimum at every width $m\ge3$.
\item For every $k\ge3$, every open cone contains $k$ distinct teacher neurons for which $L$ has a spurious local minimum at every width $m\ge k$.
\end{enumerate}
As $a\to0$ we have $b/a\to4/5$, $s\to3/2$ and $r\sim58a^3/(375\pi)$.
\end{theorem}

The next theorem decides, for teachers in a narrow cone, which of them trap students of every width. For fixed $x_1<\dots<x_k$ and $p_1,\dots,p_k>0$ let the teacher neurons have lengths $p_j$ and angles $ax_j$ in a plane. Put $f_\mu(x)=\sum_jp_j(x-x_j)_+$. As $a\to0$ the student rows in the cone fit $f_\mu$ in the least-squares sense by a convex broken line $f_\nu$ with fewer kinks and the same two outer lines. For a critical point of this fit, with a fixed number of kinks, let
\[
 u=f_\nu-f_\mu,\qquad h(z)=-6\int_{\R}|z-t|\,u(t)\,dt .
\]

\begin{theorem}[narrow cones]\label{thm:cone}
All statements hold for $0<a<a_0$, where $a_0$ depends on the $x_j$ and $p_j$ but not on the width $m$.
\begin{enumerate}[label=(\roman*),nosep]
\item Let $k=3$ with lengths $1,\rho,1$ at angles $-a,0,a$, and let $\rho_*=(2+4\sqrt7)/3$. If $\rho<\rho_*$, there is a spurious local minimum at every width $m\ge3$. If $\rho\ge\rho_*$, every local minimum is a global minimum for every $m\ge4$. For large $\rho$ there is a spurious local minimum at $m=3$.
\item Let $k\ge2$. Suppose that every critical fit with $u\ne0$ and positive semidefinite Hessian has a positive definite Hessian and no common zero of $h'$ and $u$. If $h$ has a strict local maximum for one of these fits, there is a spurious local minimum at every width $m\ge k$. If not, every local minimum is a global minimum for every $m\ge k+1$.
\end{enumerate}
\end{theorem}

For the lengths in (i) we also give explicit angles.

\begin{theorem}[explicit angles]\label{thm:explicit}
Let the teacher have lengths $1,\rho,1$ at angles $-a,0,a$ in radians. A spurious local minimum exists at every width $m\ge3$ if
\begin{itemize}[nosep]
\item $0<a\le10^{-2}$ and $0.1\le\rho\le4.16$, or
\item $0<a\le10^{-3}$ and $0.1\le\rho\le4.19$, or
\item $0<a\le10^{-5}$ and $0.1\le\rho\le4.194$.
\end{itemize}
If $0<a\le2\cdot10^{-5}$ and $4.195\le\rho\le4.8$, every local minimum is a global minimum for every $m\ge4$.
\end{theorem}

For $k=3$ the critical fits with two kinks are the roots of a cubic, and both conditions in Theorem~\ref{thm:cone}(ii) are explicit rational inequalities (statement H2 in Appendix~\ref{app:cone}). It is not enough to look at the local minima of the fit there (statement H5).

Theorems~\ref{thm:lengths} and~\ref{thm:three} together show that the number of teacher neurons matters, and not only the difference of the widths. The spurious minima of Theorem~\ref{thm:three} are shallow for small $a$ (Figure~\ref{fig:three}). The theorem makes no statement on how often gradient descent reaches them.

\begin{figure}[t]
\centering
\begin{tikzpicture}[baseline=(current bounding box.south)]
\node[font=\bfseries] at (-2.3,2.45) {a};
\foreach \t in {30,90,150} \draw[->,line width=1.1pt,black] (0,0)--(\t:1.55);
\draw[->,line width=1.1pt,dashed,blue!70!black] (0,0)--(44.16:2.27);
\draw[->,line width=1.1pt,dashed,blue!70!black] (0,0)--(135.84:2.27);
\draw[->,line width=1.1pt,dashed,blue!70!black] (0,0)--(270:0.45);
\node[font=\small] at (90:1.8) {$v_2$};
\node[font=\small] at (22:1.75) {$v_1$};
\node[font=\small] at (158:1.75) {$v_3$};
\node[font=\small,blue!70!black] at (44.16:2.55) {$w_1$};
\node[font=\small,blue!70!black] at (135.84:2.55) {$w_2$};
\node[font=\small,blue!70!black] at (270:0.7) {$w_3$};
\end{tikzpicture}\hfill
\begin{tikzpicture}[baseline=(current bounding box.south)]
\begin{semilogyaxis}[width=7.6cm,height=5.4cm,xlabel={angle $a$ in degrees},ylabel={$L/L(0)$},xmin=15,xmax=120,ymin=1e-5,ymax=1e-1,xtick={20,40,60,80,100,120},tick label style={font=\small},label style={font=\small}]
\addplot[blue!70!black,line width=1.1pt] table[col sep=comma,x=a,y=loss,row sep=\\]{a,loss\\15,7.094770e-05\\16,8.662639e-05\\17,1.045674e-04\\18,1.249554e-04\\19,1.479826e-04\\20,1.738489e-04\\21,2.027621e-04\\22,2.349384e-04\\23,2.706026e-04\\24,3.099880e-04\\25,3.533370e-04\\26,4.009012e-04\\27,4.529409e-04\\28,5.097261e-04\\29,5.715357e-04\\30,6.386577e-04\\31,7.113891e-04\\32,7.900357e-04\\33,8.749116e-04\\34,9.663389e-04\\35,1.064647e-03\\36,1.170173e-03\\37,1.283259e-03\\38,1.404252e-03\\39,1.533505e-03\\40,1.671372e-03\\41,1.818209e-03\\42,1.974374e-03\\43,2.140220e-03\\44,2.316099e-03\\45,2.502355e-03\\46,2.699324e-03\\47,2.907333e-03\\48,3.126692e-03\\49,3.357696e-03\\50,3.600618e-03\\51,3.855706e-03\\52,4.123179e-03\\53,4.403224e-03\\54,4.695987e-03\\55,5.001573e-03\\56,5.320034e-03\\57,5.651370e-03\\58,5.995515e-03\\59,6.352335e-03\\60,6.721619e-03\\61,7.103071e-03\\62,7.496298e-03\\63,7.900807e-03\\64,8.315988e-03\\65,8.741110e-03\\66,9.175304e-03\\67,9.617552e-03\\68,1.006668e-02\\69,1.052133e-02\\70,1.097996e-02\\71,1.144082e-02\\72,1.190193e-02\\73,1.236109e-02\\74,1.281582e-02\\75,1.326335e-02\\75.5,1.348347e-02\\76,1.370062e-02\\76.5,1.391436e-02\\77,1.412424e-02\\77.5,1.432977e-02\\78,1.453046e-02\\78.5,1.472577e-02\\79,1.491514e-02\\79.5,1.509800e-02\\80,1.527375e-02\\80.5,1.544173e-02\\81,1.560129e-02\\81.5,1.575172e-02\\82,1.589230e-02\\82.5,1.602226e-02\\83,1.614081e-02\\83.5,1.624712e-02\\84,1.634031e-02\\84.5,1.641948e-02\\85,1.648368e-02\\85.5,1.653194e-02\\86,1.656321e-02\\86.5,1.657642e-02\\87,1.657048e-02\\87.5,1.654420e-02\\88,1.649639e-02\\88.5,1.642580e-02\\89,1.633110e-02\\89.5,1.621095e-02\\90,1.606393e-02\\90.5,1.588911e-02\\91,1.568759e-02\\91.5,1.546099e-02\\92,1.521093e-02\\92.5,1.493900e-02\\93,1.464680e-02\\93.5,1.433591e-02\\94,1.400789e-02\\94.5,1.366429e-02\\95,1.330665e-02\\95.5,1.293645e-02\\96,1.255519e-02\\96.5,1.216431e-02\\97,1.176524e-02\\97.5,1.135937e-02\\98,1.094807e-02\\98.5,1.053266e-02\\99,1.011442e-02\\99.5,9.694610e-03\\100,9.274433e-03\\100.5,8.855056e-03\\101,8.437599e-03\\101.5,8.023138e-03\\102,7.612701e-03\\102.5,7.207268e-03\\103,6.807770e-03\\103.5,6.415085e-03\\104,6.030042e-03\\104.5,5.653416e-03\\105,5.285930e-03\\105.5,4.928254e-03\\106,4.581003e-03\\106.5,4.244740e-03\\107,3.919971e-03\\107.5,3.607153e-03\\108,3.306685e-03\\108.5,3.018915e-03\\109,2.744141e-03\\109.5,2.482605e-03\\110,2.234502e-03\\110.5,1.999975e-03\\111,1.779119e-03\\111.5,1.571982e-03\\112,1.378566e-03\\112.5,1.198828e-03\\113,1.032683e-03\\113.5,8.800046e-04\\114,7.406263e-04\\114.5,6.143449e-04\\115,5.009212e-04\\115.5,4.000827e-04\\116,3.115253e-04\\116.5,2.349154e-04\\117,1.698923e-04\\117.5,1.160703e-04\\118,7.304078e-05\\118.5,4.037443e-05\\};
\end{semilogyaxis}
\node[font=\bfseries] at (-1.2,4.0) {b};
\end{tikzpicture}
\caption{(a) The local minimum of Theorem~\ref{thm:three} for $m=3$ and $a=60^\circ$: teacher neurons (solid) and student rows (dashed). The angle of $w_1$ and $w_2$ to $v_2$ is $b=45.8^\circ$. The row $w_3$ has length $0.069$ and is drawn longer for visibility. (b) Its loss relative to $L(0)$ as a function of $a$, numerical values.}
\label{fig:three}
\end{figure}

\section{Ideas of the proofs}\label{sec:ideas}

Take $d=2$, write $u(t)=(\cos t,\sin t)$, $R=f^*-f_W$, and let $w_i=r_iu(t_i)$. The gradient with respect to a nonzero row is $-F(t_i)$ with $F(t)=\E[R(x)\mathbf 1_{u(t)\cdot x>0}\,x]$, and $F'(t)=q(t)u'(t)/\pi$, where
\begin{equation}\label{eq:q}
 q(t)=\sum_j|v_j|\,|\sin(t-\beta_j)|-\sum_i r_i|\sin(t-t_i)|
\end{equation}
and $\beta_j$ is the angle of $v_j$. On the circle of lines, $q''+q$ is a sum of point masses, positive at the teacher lines and negative at the row lines. This function decides everything that follows.

\begin{lemma}[splitting]\label{lem:split}
Let $W$ be a critical point with nonzero rows, and let $t$ be the angle of one of its rays.
\begin{enumerate}[label=(\roman*),nosep]
\item If two rows lie on this ray and $q(t)>0$, then $W$ is not a local minimum.
\item If one row lies on this ray, $q(t)<0$ and the Hessian of $L$ at $W$ is positive definite, then replacing this row by any number of parallel rows with the same sum gives a local minimum with the same loss.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Let the two rows have lengths $r_1,r_2$ and move them to $r_1u(t)+\varepsilon u'(t)$ and $r_2u(t)-\varepsilon u'(t)$. To first order the output of the network does not change. The second-order term comes only from the change of the gates and equals $-\frac{\varepsilon^2}{2\pi}q(t)\bigl(\frac1{r_1}+\frac1{r_2}\bigr)$, which is negative.

(ii) Write nearby rows as $p_iy+z_i$, where $y$ is their sum, $p_i>0$, $\sum p_i=1$, and the $z_i$ are orthogonal to $u(t)$ with $\sum z_i=0$. At $z=0$ the loss is that of the configuration with the single row $y$ and has a strict minimum in the remaining variables. Its first derivative in $z$ vanishes there, since all these rows have the same gate. By the computation in (i) the second derivative in $z$ is positive definite at the given point, and by continuity also near it. The orthogonal directions outside the plane have the same sign. Hence the loss does not decrease nearby.
\end{proof}

So the sign of $q$ at the rows decides whether additional width helps.

\paragraph{Two teachers.} At a critical point $F$ vanishes at all rows, so between two neighbouring rows the integral of $q\,u'$ is zero. This forces $q$ to vanish there or to change its sign at least twice, and the second case needs a teacher line between the rows. With two teacher lines only few configurations remain. At a critical point with positive loss at most three rays are occupied, and $q>0$ on each of them. If $m\ge3$ and at most two rays are occupied, two rows share a ray and Lemma~\ref{lem:split}(i) gives a direction of descent. Three distinct rays are excluded by a curvature argument whose last step is one inequality on a bounded box. This proves Theorem~\ref{thm:lengths}(ii). For $m=2$ and $\rho\to0$, the rescaled loss reduces to a function of one angle, which has a nondegenerate minimum with positive value. For $\alpha=\pi$ the second-order test is degenerate, and a third-order test gives the threshold $2/m$. For Theorem~\ref{thm:angle}, matching the values of $q$ at the ends of the arc that contains all rays leaves two equations for two non-parallel rays. They have no solution for $\alpha\le\alpha_c$ and one solution, up to reflection, for $\alpha_c<\alpha<\pi$.

\paragraph{Three teachers.} With a third teacher line, $q$ can be negative at a row. For the symmetric teacher of Theorem~\ref{thm:three} the symmetric critical points reduce to one scalar equation for $b/a$. We show for all $a$ that it has a solution at which the Hessian is positive definite and $q(\pi)=2\sin a-2s\sin b<0$. Lemma~\ref{lem:split}(ii) carries this minimum to every width. Only the third row can be divided, since $q>0$ at the other two. All conditions are imposed at width three and are open, so one neighbourhood of the teacher serves all widths, and short additional teacher neurons can be added.

\paragraph{Narrow cones.} The number of distinct rays at a critical point with nonzero rows in the plane and positive loss is at most $4k$ for every width, so a sequence of spurious minima with $a\to0$ has a limit after rescaling. At most $k-1$ rows stay in the cone. They converge to a critical fit, and $q>0$ on them. The other rows are either a single row at an angle strictly between the cone and its opposite, again with $q>0$, or rows opposite to the cone at stationary points of $h$. Only rows of the last kind can be divided, and only at a local maximum of $h$. Conversely, a strict local maximum of $h$ gives a minimum for small $a$ by the implicit function theorem. For lengths $1,\rho,1$ the critical fits are explicit. The symmetric fit loses stability at $\rho=4$, where two asymmetric fits branch off, and these lose the maximum of $h$ at $\rho_*$. At $\rho=4$ and $\rho=\rho_*$ the next order in $a$ decides.

\paragraph{Higher dimension.} At a local minimum all rows lie in the span of the teacher \cite{skip}. We give a short proof for output weights $1$ in Section~B.7: along a family of linear changes of the rows the loss solves an elliptic equation, and the strong minimum principle excludes a local minimum with a row outside the span. For the minima of Theorems~\ref{thm:lengths}(i) and~\ref{thm:three} the Hessian in the directions orthogonal to the plane is computed directly.

\section{The threshold for small angles}\label{sec:threshold}

We derive the number $\rho_*=(2+4\sqrt7)/3$ of Theorem~\ref{thm:cone}(i). Let the lengths be $1,\rho,1$ and the angles $-a,0,a$, so $f_\mu$ has kinks at $-1,0,1$.

\paragraph{The limit problem.} For small angles $g$ the correlation of two unit neurons is $\cos g+|g|^3/(3\pi)$ up to a constant factor and terms of order $|g|^5$. The cosine part fixes the vector sum of the rows in the cone, that is, the two outer lines of $f_\nu$. The cubic part gives the loss $\frac{a^3}{\pi}\int u^2$ to leading order. So the rows in the cone solve a least-squares problem for broken lines. A fit with one kink has $u\le0$ and no maximum of $h$, and a fit with $u\neq0$ has at most two kinks. Let it have two, at $y_1<y_2$. Criticality means that on $[y_1,y_2]$ the line $f_\nu$ is the least-squares fit of $f_\mu$ by an affine function.

\paragraph{The critical fits.} Map $[y_1,y_2]$ to $[0,1]$, let $\tau$ be the image of the middle kink and $w=1-\tau$. The least-squares fit of $(x-\tau)_+$ on $[0,1]$ is $w^2(1+2\tau)x-w^2\tau$, which lies below $(x-\tau)_+$ by $w^2\tau$ at $0$ and by $w\tau^2$ at $1$. The outer lines must meet these values, so the outer kinks of $f_\mu$ lie at distance $\rho w^2\tau$ to the left of $0$ and $\rho w\tau^2$ to the right of $1$. Both have the same distance to the middle kink, hence $\tau+\rho w^2\tau=w+\rho w\tau^2$, or
\begin{equation}\label{eq:roots}
 (\tau-w)(1-\rho\tau w)=0 .
\end{equation}
The symmetric fit $\tau=w=\frac12$ exists for every $\rho$. For $\rho>4$ there are two more, with $\tau w=1/\rho$. The Hessian of the fit is positive definite if and only if the derivative of the left side of \eqref{eq:roots} in $\tau$ is positive. This holds for the symmetric fit if and only if $\rho<4$, and for the other two whenever they exist.

\paragraph{The row opposite to the cone.} A row at angle $\pi+az$ has correlation $a^3h(z)/(3\pi)$ with the remaining error. It is stationary if $h'(z)=0$ and then has length $a^3h(z)/(3\pi)$, where $h>0$ always holds. Since $h''=-12u$, and $q$ is $-2au$ at this row to leading order, we have $q<0$ exactly at strict local maxima of $h$. By Lemma~\ref{lem:split} these are the rows that can be divided. The function $u$ is positive exactly between $\tau/(1+2\tau)$ and $1-w/(1+2w)$, and $h$ has a maximum there if $h'$ is positive at the first of these points and negative at the second. Integrating $-12u$ gives the condition
\begin{equation}\label{eq:median}
 -\frac2{1+2\tau}<\rho(w-\tau)<\frac2{1+2w} .
\end{equation}

\paragraph{The threshold.} For $\rho<4$ the symmetric fit satisfies \eqref{eq:median}. For $\rho>4$ let $v=w-\tau=\sqrt{1-4/\rho}$, up to reflection. Then $\rho=4/(1-v^2)$ and $w=(1+v)/2$, and \eqref{eq:median} becomes
\[
 \frac{4v}{1-v^2}<\frac2{2+v}\quad\Longleftrightarrow\quad 3v^2+4v-1<0\quad\Longleftrightarrow\quad v<\frac{\sqrt7-2}3 ,
\]
which is $\rho<\rho_*$. Figure~\ref{fig:fit} shows both sides of the threshold. Appendix~\ref{app:cone} proves that no other local minima with positive loss survive at width four or more, and treats $\rho=4$ and $\rho=\rho_*$.

\begin{figure}[t]
\centering

\caption{The stable broken-line fits for lengths $1,\rho,1$. For $\rho=6$ one of the two mirror images is shown. (a) The error $u=f_\nu-f_\mu$. (b) The function $h$. For $\rho=2$ it has a local maximum at $z=0$, where an opposite row can sit and be divided. For $\rho=6$ it has none.}
\label{fig:fit}
\end{figure}

\paragraph{Explicit angles.} For the first part of Theorem~\ref{thm:explicit} we minimize the loss over a compact box of configurations with two rows in the cone and one opposite row, and show with exact rational checks that the minimum is not on the boundary. This also works where the fit degenerates at $\rho=4$. For the second part, estimates at fixed $a$ show that a spurious local minimum of width $m\ge4$ would have exactly two rays in the cone and all other rows nearly opposite to it. Either this pair has a direction of negative curvature or the equation for the angle of the opposite rows has no solution, as in \eqref{eq:median}. The proof is in Appendix~\ref{app:explicit}.

\section{Interval arithmetic and scope}

The finite inequalities are verified by programs that use only integers with a common denominator and outward rounding. Floating-point numbers play no role in their decisions. The appendices state every inequality and the subdivision rules. The programs and floating-point comparisons of the formulas are in the repository \cite{repo}. For two orthogonal unit teachers and rows in the teacher plane, we proved in Lean 4 with Mathlib that every critical point with two nonparallel rows or with a zero row represents the teacher exactly, for every width. There a critical point is defined by the gradient formula. The Lean files are in the repository \cite{repo}. The other proofs are not formalized.

The output weights are fixed to $1$ and the loss is the population loss. The value of $\rho$ up to which the local minimum of Theorem~\ref{thm:lengths}(i) exists is known only numerically: about $0.116$, $0.110$, $0.113$, $0.125$, $0.149$ and $0.175$ for $\alpha=30^\circ,60^\circ,90^\circ,120^\circ,150^\circ$ and $170^\circ$. Theorem~\ref{thm:three} gives one family of local minima and does not list the others. Theorem~\ref{thm:cone} is about small $a$, and explicit angles are known only in the ranges of Theorem~\ref{thm:explicit}. Outside narrow cones it is open which teachers with three neurons have no spurious local minimum at large width.

\section*{Use of AI}

The results, the proofs and the text of this paper are products of an autoresearch workflow (LAIF) in which AI models, mostly from OpenAI, Anthropic and Google, searched for, derived, checked and wrote them. The author chose the problems and is responsible for the content.

\appendix
\noindent Each appendix is self-contained and fixes its own coordinates.
\input{appA}
\input{appB}
\input{appC}
\input{appD}
\input{appE}
\end{document}

%% file: appA.tex
\section{Proof of Theorem~\ref{thm:angle}: unit teachers at any angle}
\subsection*{Theorem}

Let \(m\ge2\), \(s(t)=\max(t,0)\) and \(u(t)=(\cos t,\sin t)\),
\(v=u'\). Take two unit teachers \(u(\pm a)\) with
\(2a=\alpha\in(0,\pi]\), in a frame with first axis the bisector. At
\(\alpha=\pi\) choose either perpendicular to the teacher line as first
axis. Write

\[f^*(x)=\sum_{\pm}s(u(\pm a)\cdot x),\quad
f_W(x)=\sum_i s(w_i\cdot x),\quad R=f^*-f_W,\quad
L=\tfrac12\mathbb E R^2 .\]

The input law is rotation invariant with \(\mathbb E|x|^2=2\).
Criticality means zero gradient at every nonzero row and nonnegative
one-sided loss derivative in every direction at each zero row. Define
the even \(2\pi\)-periodic kernel and correlation

\[\begin{gathered}K(g)=\frac{\sin g+(\pi-g)\cos g}{\pi}\quad(0\le g\le\pi),\\
P(t)=K(t-a)+K(t+a),\qquad C=L(0)=\frac{1+K(2a)}2 .\end{gathered}\]

A mass on a ray is the sum of the lengths there. Every listed positive
mass can be split arbitrarily into positive rows, subject to the given
width. Permutations are arbitrary. For every critical configuration with
occupied angles \(t_j\) and masses \(r_j\), its relative loss is

\[\frac{L}{C}=1-\frac{\sum_j r_j P(t_j)}{4C}
=1-\frac{\sum_{i,j}r_i r_j K(t_i-t_j)}{4C}.
\tag{A.1}\]

The global minima have unit mass on each teacher ray and may have zero
rows. These are the only critical points with a zero row. All other
critical points use every row and are as follows.

\begin{itemize}
\tightlist
\item
  For \(0<\alpha<\pi\) there are always the three choices of a nonempty
  subset of angles \(0,\pi\), with mass \(P(t)\) on each selected ray.
\item
  Define \(\alpha_c=2a_c\) by the unique root
  \[\tan a_c=\pi-a_c,\qquad 0<a_c<\pi/2.\] For \(\alpha_c<\alpha<\pi\)
  there are also two single-ray choices \(t=\pm d\) with mass \(P(d)\),
  where \[0<d<a,\qquad \frac{\tan d}{d}=\frac{\tan a}{\pi-a}.\]
\item
  Exactly for \(\alpha_c<\alpha<\pi\) there is one further pair of
  configurations related by reflection about the bisector, specified
  below. Each has two nonparallel rays and is asymmetric.
\item
  At \(\alpha=\pi\) the three nonempty choices on the perpendicular line
  \(0,\pi\) still occur, each occupied mass being \(2/\pi\). The
  remaining nonglobal configurations use just one teacher ray with mass
  one.
\end{itemize}

All nonglobal critical points have a straight direction of strictly
negative second derivative except for the single teacher ray at
\(\alpha=\pi\). That exception is a saddle with positive semidefinite
Hessian. In particular \textbf{every local minimum is global}, including
at \(\alpha=\pi\).

\paragraph{The two nonparallel rays}

For \(\alpha_c<\alpha<\pi\) set \(z=(\pi-\alpha)/2\) and use the
following functions of \(0<h<\pi\).

\[\begin{gathered}H=h/2,\quad \ell=\pi-h,\quad S=\sin h,\quad T=\tan H,\\
p_\pm=\pi+\ell\pm S,\quad A=\frac{\pi(h+S)}{p_+},\quad B=\frac{\pi(h-S)}{p_-}.\end{gathered}\]

For each such \(\alpha\) there is exactly one solution with \(0<c<z\),
\(c+z<H\) to

\[\begin{aligned}
(h-A)T &= 2c\tan c+2z\tan z+AT\tan c\tan z,\\
2c-(h-B)\tan c/T &= (2z\tan c+B/T)\tan z .
\end{aligned}
\tag{A.2}\]

Equivalently the first equation determines \(c\) by strict monotonicity
whenever its root lies in the indicated interval, leaving one equation
for \(h\). The ray angles in increasing order and their masses are

\[\begin{aligned}
t_L&=-\pi/2-c-H,\qquad t_R=-\pi/2-c+H,\\
x&=H+c-z,\qquad Z=H+c+z,\qquad k=\pi+\ell,\\
L_e&=\frac{2\pi(k\sin x-S\sin(h-x))}{k^2-S^2},\qquad
R_e=\frac{2\pi(k\sin(h-x)-S\sin x)}{k^2-S^2},\\
r_L&=\frac{\sin(h-x)+\sin(h-Z)-R_e}{S},\qquad
r_R=\frac{\sin x+\sin Z-L_e}{S}.
\end{aligned}
\tag{A.3}\]

The other choice negates both angles. Unequal masses on distinct
nonparallel rays rule out reflection symmetry. The common loss is given
by (A.1). As \(\alpha\downarrow\alpha_c\) the configuration tends to the
two opposite bisector rays with their stationary masses. As
\(\alpha\uparrow\pi\) it tends to two half masses on a single teacher
ray. For width two the least Hessian eigenvalue tends to zero at this
latter end.

\subsection{Forces and loss}

For a degree-two positively homogeneous integrand \(G\), averaging
rotations gives \(\mathbb E G(x)=\pi^{-1}\int_0^{2\pi}G(u(t))\,dt\). In
particular \(\mathbb E xx^\top=I\), and zero loss implies pointwise
equality by continuity and homogeneity. At a nonzero row
\(-\nabla_i L=F(t_i)\), where \(w_i=r_i u(t_i)\) and

\[F(t)=\mathbb E[R(x)\mathbf1_{\{u(t)\cdot x>0\}}x]
=\pi^{-1}\int_{t-\pi/2}^{t+\pi/2}R(u(y))u(y)\,dy .\]

Indeed the activation boundary away from zero has probability zero and
difference quotients are dominated locally by a constant times
\(|x|^2\). The force at a fixed residual depends only on direction. Zero
rows are omitted from angular sums. The right loss derivative at a zero
row in direction \(u(t)\) is \(-u(t)\cdot F(t)\). With
\(D=u(a)+u(-a)-\sum_i w_i\) we have

\[\begin{aligned}
R(x)-R(-x)&=D\cdot x,\\
q(t)=R(v(t))+R(-v(t))&=\sum_{\pm}|\sin(t\pm a)|-\sum_i r_i|\sin(t-t_i)|,\\
F(t+\pi)+F(t)&=D/2,\qquad F'(t)=q(t)v(t)/\pi,\\
q''+q&=2\sum_\pm\delta_{\pm a}-2\sum_i r_i\delta_{t_i}\quad\bmod\pi .
\end{aligned}\]

The force sum follows by antisymmetrizing \(\mathbb E[Rx]\), its
derivative by the integral endpoints, and the last identity by
derivative jumps of the absolute sine. For vectors \(b,d\ne0\) take
\(b/|b|=u(0)\) and \(d/|d|=u(g)\) in a suitable frame, \(0\le g\le\pi\).
Product-to-sum integration gives

\[2\pi\mathbb E[s(d\cdot x)\mathbf1_{\{b\cdot x>0\}}x]
=2|d|\int_{g-\pi/2}^{\pi/2}\cos(t-g)u(t)\,dt
=|d|\sin g\, b/|b|+(\pi-g)d .\]

Taking the component along \(b/|b|\) proves the kernel formula for twice
the unit feature inner product. The even periodic extension of \(K\) is
\(C^2\) since \(K'(g)=-(\pi-g)\sin g/\pi\) on \([0,\pi]\) with matching
one-sided second derivatives at the seams. Hence the loss is \(C^2\)
away from zero rows, including at coincidences and opposites.

At stationarity \(\mathbb E[Rf_W]=0\) by the radial equations, giving
(A.1). If there is a zero row, its derivative tests in the teacher
directions give \(\mathbb E[Rf^*]\le0\), so \(\mathbb E R^2=0\). This
also rules out the all-zero configuration, for which \(L=C>0\). At zero
loss \(q=D=0\). The jump identity fixes the unsigned masses on the
teacher lines. For independent teachers the vector identity fixes both
signed masses to one. For opposite teachers the total mass is two and
the signed mass zero. These conditions give exactly the stated minima,
which conversely realize the teacher.

\subsection{A single arc of occupied rays}

Assume henceforth nonzero rows and at least two distinct row lines.
Merge equal rays. A gap is the interval between consecutive row lines on
the circle modulo \(\pi\). Each gap has length in \((0,\pi)\). On any
interval of length less than \(\pi\) with midpoint \(t_0\), use abscissa
\(\tan(t-t_0)\) and divide ordinates by \(\cos(t-t_0)>0\). Sinusoids
become affine. Thus \(q\) becomes convex on a gap and concave on an
interval without interior teacher lines.

Equal endpoint forces imply \(\int qv=0\) on the interval. Any
continuous function with this zero moment either vanishes identically or
has at least two sign alternations. A centered cosine tests a single
sign, and a signed sine vanishing between the signs tests one
alternation, including a separating zero interval. For a transformed
convex function the nonzero case therefore has signs \(+,-,+\) with
strictly positive endpoints. On a gap with zero moment this case occurs
precisely when there is an interior teacher line, by the jumps.

Temporarily put the teachers at \(0,\alpha\). Partition the lines into
\(\mathcal B=[\alpha-\pi,0]\) and \(\mathcal A=(0,\alpha)\), with
\(\mathcal B\) a singleton at \(\alpha=\pi\). These sets represent every
line exactly once, with both teacher lines assigned to \(\mathcal B\)
even when occupied. The ordering uses only \(0<\alpha\le\pi\). On the
indicated lift of \(\mathcal B\) both teacher projections on \(v(t)\)
are nonnegative, so \[q(t)\le D\cdot v(t). \tag{A.4}\] If \(D=0\), both
lifts of each row line have zero force, so all gaps have zero moment. A
vanishing gap propagates around the circle by endpoint positivity. If
none vanishes, the open gaps must contain distinct teacher lines, so no
teacher line is a row line. With at least two gaps this last possibility
requires two distinct teacher lines separated by two row lines, one in
\(\mathcal B\), contradicting (A.4) at its positive endpoint value. Thus
\(q=D=0\) and \(2R(v)=q+D\cdot v=0\).

Let \(D\ne0\). Opposite rays cannot both occur. Indeed their forces
would sum to zero. Hence each line has just one occupied orientation.
Mark each lifted row line \(+\) if occupied on this lift, \(-\)
otherwise. Its force is respectively zero or \(D/2\). Marks reverse
after \(\pi\), so the number of mark changes, called switches, is odd.
On a switch choose the occupied start \(U\) and the perpendicular \(V\)
pointing into the traversal. In that basis the path is \(u(t)\), its
derivative \(v(t)\), and for length \(g\),
\[D=\frac2\pi\int_0^g q(t)v(t)\,dt.\] Here and below local angles also
reparametrize \(q\). Reversing the traversal uses \(-u(g-t)\) with
derivative \(v(g-t)\), so either endpoint can be used.

Write \(s_g=\sin g\), \(k_g=\cos g\), \(\Delta=g^2-s_g^2\). The matrix
\(M=(2/\pi)\int_0^g vv^\top\) and four coefficients are

\[\pi M=\begin{pmatrix}g-s_g k_g&-s_g^2\\-s_g^2&g+s_g k_g\end{pmatrix},\qquad
(A_g,B_g,L_g,J_g)=\frac\pi\Delta(s_g^2,g-s_g k_g,g s_g,s_g-g k_g).\]

All four are positive by integration or
\(\sin g-g\cos g=\int_0^g t\sin t\,dt\). The eigenvalues
\((g\pm s_g)/\pi\) are in \((0,1)\), hence \(B_g>1\). Subtracting
\(v^\top M^{-1}D\) leaves zero moment without changing convexity. For
\(d=D\cdot U,p=D\cdot V\) the endpoint bounds are therefore

\[q(0)\ge A_g d+B_g p,\qquad q(g)\ge-L_g d-J_g p ,
\tag{A.5}\]

with equality on teacher-free interiors.

At any row with two incident switches and \(q(0)\le |p|\), choose first
the side with \(p\ge0\). Then \(d<0\) by (A.5) and \(D\ne0\). On
\textbf{either} side one now has \[q(g)>|D\cdot v(g)|=|k_g p-s_g d|.\]
Indeed \(L_g>s_g\), and \(J_g>|k_g|\). For \(g\le\pi/2\) the latter
follows from \(J_g\ge2/g\) by \(\sin t\ge2t/\pi\) on \([0,g]\) and
\(\Delta\le g^4/3\) by \(\sin g\ge g-g^3/6\). For larger \(g\),
\(J_g+k_g=(\pi s_g-k_g(g(\pi-g)+s_g^2))/\Delta>0\). This proves the
claim for \(p\le0\). For \(p>0\) substitute \(-A_g d\ge(B_g-1)p\) in
both comparisons. Dropping subscripts, the needed determinants simplify
to

\[\begin{aligned}
(L-s_g)(B-1)-A(J+k_g)&=s_g((\pi-g)^2-s_g^2)/\Delta,\\
(L+s_g)(B-1)-A(J-k_g)&=s_g(2\pi(\pi-g)-(\pi-g)^2+s_g^2)/\Delta .
\end{aligned}\]

Both are strictly positive. Consequently a negative row value forces
switches on both sides and positive neighbors. A row in \(\mathcal B\)
with two switches has no other row line in \(\mathcal B\), by (A.4) and
the neighbor bound.

Here is the counting argument. Within either sector a nonswitching pair
has a vanishing gap. In any consecutive triple within one sector such a
pair would force the third value negative by strict transformed
concavity at the middle row (its slope jumps down). This contradicts the
positive-neighbor rule. Thus the triple alternates in marks, and the
union has zero moment. Applying the convex test to \(-q\) gives negative
outer values and a positive middle value, since the two pieces are
affine after transformation. Overlapping triples are impossible. Hence
\(\mathcal A\) has at most three rows and \(\mathcal B\) at most two. If
a pair in \(\mathcal B\) switches, its outside edges cannot switch. In
detail, the middle of a triple in \(\mathcal B\) would have two switches
and a neighbor in \(\mathcal B\), as would an endpoint of such a pair
with a switching outside edge. These conclusions use \(q\le |D\cdot v|\)
on either lift of \(\mathcal B\).

Suppose there are at least three switches.

\begin{itemize}
\tightlist
\item
  With three rows in \(\mathcal A\) and any in \(\mathcal B\), the
  negative outer values force both outside edges to switch, giving four
  switches. A switching pair within \(\mathcal B\) is then impossible,
  so the count would be even. With \(\mathcal B\) empty start at the
  middle occupied row \(U\). Its positive value and (A.5) with equality
  on the side \(p\le0\) imply \(D\cdot U>0\). On the opposite gap both
  values are negative, so \(q<0\) by transformed convexity. On a lift
  starting at \(U\) the other marks are \(-,+\), hence the opposite
  moment uses \(-v(t)\) with positive dot product against \(U\) for
  \(0<t<\pi\) in this frame. This gives \(D\cdot U<0\).
\item
  With at most two in \(\mathcal A\), a switching pair in \(\mathcal B\)
  allows at most two switches in total. With a single row in
  \(\mathcal B\) there must be two in \(\mathcal A\) and all edges
  switch. Starting at the occupied \(\mathcal B\) row gives
  \(D\cdot U<0\) and both other values positive. Their connecting gap is
  a sinusoid with positive endpoints, hence positive. The opposite
  moment now gives \(D\cdot U>0\).
\item
  The remaining possibility has two rows in each sector with only the
  \(\mathcal B\) edge unchanged. Write \(a_1<a_2\le0<b_1<b_2\) with
  common \(\mathcal B\) mark \(\sigma=\pm1\). On the vanishing gap
  \(D\cdot v\ge0\) by (A.4), so \(D\cdot u(a_1)\le D\cdot u(a_2)\). For
  \(\sigma=1\) start forward at \(a_2\), for \(\sigma=-1\) backward from
  \(-u(a_1)\). The starting normal in either case is \(v(a_i)\), so
  \(p\ge0\) and (A.5) forces \(D\cdot\sigma u(a_i)<0\). By the ordering
  this holds at both. Applying the far-end bound to both outward
  switches gives positive values at \(b_1,b_2\). On their gap \(q>0\)
  and the moment uses \(-\sigma v(t)\) with positive projection on
  \(\sigma u(a_2)\), a contradiction.
\end{itemize}

Thus there is exactly one switch. List the lines starting just after
that gap on a lift of length \(\pi\). The marks are constant through the
last line before the gap. If negative, shift the whole list by \(\pi\).
This gives exactly the occupied rays on an arc of length
\(h=\pi-g<\pi\), where \(g\) is the switch length. Both extremes are
occupied.

\subsection{Endpoint equations}

Use local angles \([0,h]\) for the occupied arc. On the exterior
\(E=[h,\pi]\) every student projection on \(n=v(t)\) is nonpositive.
Write \(F_*=f^*(n)\) there. Then

\[q=2F_*-D\cdot n,\quad D=\frac2\pi\int_E qn,\quad
(I+M_E)D=\frac4\pi\int_E F_*n,\qquad M_E=\frac2\pi\int_E nn^\top .
\tag{A.6}\]

Every inner gap has zero moment. If any vanishes, all vanish by
continuity. The exterior then has zero endpoints, hence \(q\le0\) by
transformed convexity. Dotting the moment with \(D\) gives
\(|D|^2=(2/\pi)\int_E q(2F_*-q)\le0\), impossible. Thus all inner gaps
have positive endpoints and each contains an interior teacher line.
There are two or three occupied rays.

For a gap of length \(g\) and function \(f\) define its left defect by

\[g f(0)+\sin g\,f(g)-2\int_0^g f(t)\cos t\,dt.\]

The right defect uses \(f(g-t)\). A sinusoid has zero defects by direct
integration. A corner \(|\sin(t-x)|\), \(x+y=g\), has defects
\(2y\sin x,2x\sin y\). Indeed apply the sinusoid formula up to \(x\) and
subtract the rest using the sign reversal at \(x\). Equivalently, the
correction \(2\sin(x-t)\) to \(\sin(t-x)\) on \([0,x]\) contributes
\(2g\sin x-4\int_0^x\sin(x-t)\cos t\,dt=2(g-x)\sin x\) to the left
defect. Therefore a zero-moment gap has endpoint values given by summing
the following pair over interior teacher lines, with multiplicity.

\[e(x,y)=\frac{2(g y\sin x-\sin g\,x\sin y)}{g^2-\sin^2 g},\qquad e(y,x).
\tag{A.7}\]

These are the solution of \(g e(x,y)+\sin g\, e(y,x)=2y\sin x\) and its
reflection. Both are positive for interior corners by the convex test
applied after subtracting the sinusoid matching the moment.

Let \(L_e=q(0)=q(\pi), R_e=q(h)\). On \(E\), using (A.6) in the two
defect identities gives

\[kL_e+S R_e=2\pi F_*(\pi)+\text{right defect},\qquad
kR_e+S L_e=2\pi F_*(h)+\text{left defect}.
\tag{A.8}\]

Here \(F_*(t)=f^*(v(t))\), \(k=\pi+\ell\), and the defects of \(q\) on
\(E\) come only from interior teacher lines there. For example the
integral term subtracted in the right defect is
\(\pi D\cdot v(\pi)=\pi(2F_*(\pi)-L_e)\). A teacher line at a gap
endpoint contributes no defect on that gap, as its absolute sine there
is a sinusoid. Formula (A.7) extends to either endpoint by zero.
Conversely, for two rays the inner equations (A.7) and exterior
equations (A.8) suffice when the masses give the prescribed endpoint
values. Indeed the two endpoint cosine tests are independent on each
arc, so these equations restore both moments. The forces at the two rays
agree and the force at the opposite of the first differs from the second
by \(D/2\), forcing both occupied forces to vanish.

We will use the estimates, with \(U=e(x,y)\) and \(V=e(y,x)\),

\[U\le 2xy/g\le g/2,\qquad V\ge U^2/(2g),\qquad
U+V\le\frac{g}{g+\sin g}(\sin x+\sin y).
\tag{A.9}\]

The first follows from the endpoint equation. The last follows by adding
the equations and using \((y-x)(\sin x-\sin y)\le0\). For the middle
estimate write \(s_0(t)=\sin(t)/t\) with value one at zero. From (A.7),

\[V=\frac{2xy}g\,\frac{s_0(y)-s_0(g)s_0(x)}{1-s_0(g)^2}.\]

Since \(-s_0'(t)/t=\int_0^1 r^2 s_0(rt)\,dr\) decreases on \((0,\pi)\),

\[s_0(y)-s_0(g)\ge\frac{g^2-y^2}{2g^2}(s_0(g)-\cos g)
\ge\frac{xy}{g^2}(1-s_0(g)^2).\]

The last comparison uses \(s_0(g)+s_0(g)^2\ge1+\cos g\), equivalent for
\(b=g/2\) to \(\tan b/b+s_0(b)^2\ge2\). Indeed \(\tan b\ge b+b^3/3\) by
integration and \(s_0(b)\ge1-b^2/6\). This proves (A.9). In particular
the middle bound follows from \(V\ge 2x^2y^2/g^3\ge U^2/(2g)\).

We also need

\[V\le \frac{J_g}{B_g}(2\sin x-U),\qquad
J_g/B_g\le1,\quad J_g/B_g\le2/3\ \text{if }g\le\pi/2. \tag{A.10}\]

To see this, write the corner as the sinusoid \(\sin(t-x)\) plus
\(2\sin(x-t)\) on \([0,x]\) and zero correction elsewhere. The
correction has unscaled \(v\)-moment \((x\cos x-\sin x,x\sin x)\) by
integration. Subtract the matching sinusoid using \(M^{-1}\) from
Section A.2. Thus for \(b=\sin x-x\cos x>0\), \(d=x\sin x\),

\[2\sin x-U=(2/\pi)(B_g d-A_g b),\qquad V=(2/\pi)(J_g d-L_g b).\]

Now \(B_gL_g-A_gJ_g=\pi^2\sin g/\Delta>0\) by substitution. The first
ratio bound follows from \((1+\cos g)(g-\sin g)\ge0\). For the second,
\(2(g-\sin g\cos g)-3(\sin g-g\cos g)\) has derivative
\(\sin g(4\sin g-3g)\), which changes sign once from positive to
negative on \([0,\pi/2]\). Both endpoint values are nonnegative.

\subsection{Which teachers can occur inside?}

An interior teacher line has forward orientation if its teacher ray lies
on the occupied arc, reversed otherwise. A forward teacher is inactive
throughout \(E\) and a reversed one is active throughout its interior.

If both are forward, (A.6) gives \(D=0\). If both are reversed, put
\(T_*=u(a)+u(-a)\) in the physical frame. On \(E\), \(F_*=T_*\cdot n\),
so \(D=2(I+M_E)^{-1}M_ET_*\). The central normal \(n_0\) is an
eigenvector of \(M_E\) with eigenvalue \((\ell+\sin\ell)/\pi<1\) by
reflection and integration. Thus \(D\cdot n_0<T_*\cdot n_0\), whereas
every student projects strictly negatively there.

If just one teacher is strictly inside there are two rays. For a
reversed interior teacher at \(x\), adding (A.8) gives
\[L_e+R_e\ge\frac{2\pi}{k+S}(\sin x+\sin(h-x)),\] contradicting (A.9)
since \(k+S<2\pi\). This also covers a second teacher at an endpoint.

Suppose the unique interior teacher is forward. The other must be active
somewhere on \(E\) by (A.6). Reflect the arc if needed so the activation
on \(E\) in local time \(t\) is \(\sin(b-t)\) on \([0,b]\), zero
thereafter, with \(0<b\le\ell\). This describes all possibilities since
its line is on the closed exterior. In fact its projection changes sign
at an interior line, with either the initial or final segment active.
Reversing the traversal interchanges the segments. For a line at an
endpoint only the fully active choice survives, corresponding to
\(b=\ell\). Equation (A.8) gives

\[kL_e+S R_e=2b\sin(\ell-b),\qquad kR_e+S L_e=2(k-b)\sin b.\]

The second right side is larger. For \(b\le\pi/2\) use
\(b/\sin b\le\pi/2\) and \(k-b\ge\pi\). Otherwise
\(\sin(\ell-b)<\sin b\) and \(b<\pi\). Hence \(R_e>L_e\) and
\(R_e>\sin b\) by \(k+S<2\pi\). If \(b>\pi/2\), then \(h<\pi/2\) and
\(\sin b\ge\sin h>h/2\), impossible by (A.9). For \(b\le\pi/2\)
elimination gives

\[L_e=\frac{2b\sin b}{k^2-S^2}\left[k\cos h+S-kS(1/b-\cot b)\right].\]

Since \(1/b-\cot b>0\) and \(b/\sin b\le\pi/2\), the inequality
\[2\pi h(k\cos h+S)<k^2-S^2 \tag{A.11}\] proved in Section A.7 implies
\(L_e<\sin^2 b/(2h)<R_e^2/(2h)\), contradicting (A.9).

\paragraph{Exclusion of three rays}

Only mixed orientations remain. For this paragraph reflect so the
reversed teacher is on the right, at distance \(y\) from the right
extreme. Write \(Z=h-y\), and let the left and right gaps have lengths
\(g,b\) with \(g+b=h\), \(b>y\). Write \(M_0\) for the middle value.
Equation (A.8) gives

\[L_e=\frac{2\pi(k\sin Z-S\sin y)}{k^2-S^2},\qquad
R_e=\frac{2\pi(k\sin y-S\sin Z)}{k^2-S^2}.\]

If \(y\ge h/2\) then \(\sin y\ge\sin Z\) and
\(R_e\ge 2\pi\sin y/(k+S)>\sin y\). But \(bR_e\le2(b-y)\sin y\) by
(A.7), impossible. Thus \(y<h/2\). Also
\[h/2\ge L_e+R_e=\frac{2\pi(\sin Z+\sin y)}{k+S}>\sin h\] by (A.9), so
\(h>\pi/2\). Put \(u=\ell+y\), \(t=y/u\), \(A_0=L_e/(2u)\),
\(B_0=R_e/(2u)\). Then \(u<3\pi/4\), \(u(1+t)<\pi\). The second finite
inequality of Section A.7 gives

\[3\pi A_0^2>2h(1-t)(B_0+s_0(\ell)A_0). \tag{A.12}\]

On the other hand by (A.9), (A.10) and (A.8),

\[L_e^2\le2g M_0\le 2g(J_b/B_b)(2\sin y-R_e)
\le \frac{4h}{3\pi}(\ell R_e+S L_e).\]

Indeed \(gJ_b/B_b\le2h/3\) for \(b\le\pi/2\) by (A.10), and otherwise
\(g<h/2\). Here (A.10) is applied from the right, with \(U=R_e,V=M_0\),
and \(\pi(2\sin y-R_e)=\ell R_e+S L_e\) by (A.8). Substitution
contradicts (A.12).

\subsection{The two-ray equations}

For distinct teacher lines reflect about the bisector if necessary so
the reversed line comes first in increasing angle. The representatives
inside the arc must then be \(-u(a)=u(a-\pi)\) followed by \(u(-a)\),
separated by \(\pi-2a=2z\). The other assignment, \(-u(-a)\) followed by
\(u(a)\), would require a positive increment \(\pi+2a>\pi\). For
coincident lines take the common representative \(u(-\pi/2)\) up to
reflection. Thus their local angles are \(x=H+c-z\) and \(Z=H+c+z\),
with \(|c|+z<H\), and the physical extremes are as in (A.3). For
\(\alpha=\pi\) the two lines coincide and \(z=0\). There is still one
corner per teacher counted with multiplicity. On \(E\) only the reversed
teacher is active. Equation (A.8) now gives (A.3), with the mass
formulas obtained by evaluating \(q\) at the two extremes.

For clarity, the sum and right-minus-left difference of the errors (A.7)
for a corner at \(H+b\) are

\[\frac{2(h\sin H\cos b-2b\cos H\sin b)}{h+S},\qquad
\frac{2(2b\sin H\cos b-h\cos H\sin b)}{h-S}.\]

Add these for \(b=c\pm z\) and divide by \(4\sin H\cos c\cos z\). The
two expressions become

\[\frac{h-2(c\tan c+z\tan z)/T}{h+S},\qquad
\frac{2c-2z\tan c\tan z-h\tan c/T}{h-S}.\]

By (A.3) the corresponding exterior expressions are
\(\pi(1+\tan c\tan z)/p_+\) and \(\pi(\tan z-\tan c)/(T p_-)\). Equality
is exactly (A.2). All eliminations are reversible by Section A.3.

We first restrict the domain. The function \(f(b)=b\cot b\), extended by
\(f(0)=1\), decreases strictly and is strictly concave on \([0,\pi/2)\),
since \(f''=2\csc^2 b(f-1)<0\) in the interior. For \(z=0\) the second
equation would require \(c=0\) or \(2f(|c|)=(h-B)/T<2f(H)\), the latter
impossible. The first excludes \(c=0\) since \(h-A=\ell(h-S)/p_+>0\).
Thus the antipodal teacher has no nonglobal nonparallel configuration.

For \(z>0\) necessarily \(c\ne0\). Let \(d=|c|\). Dividing the second
equation by \(\tan c\) yields

\[2(f(d)-f(H))=2z\tan z+(B/T)(\tan z/\tan c-1). \tag{A.13}\]

If \(d\ge z\), concavity gives
\(f(d)-f(H)> f(d)-f(d+z)\ge f(z)-f(2z)=z\tan z\), whereas the right side
is at most \(2z\tan z\). Hence \(d<z\).

In both signs put \(w=d/(\ell z)\). We have \(0<w<7\). For
\(\ell\ge1/4\) this is immediate. Otherwise \(A>2\) and \(\ell T>1\) by
\(h>\pi-1/4\), \(S\le\ell\) and \(\ell T=2(\ell/2)\cot(\ell/2)\). For
negative \(c\), the first equation gives
\(AT\tan d\tan z<2z\tan z+2d\tan d<4z\tan z\), hence \(w<4/(A\ell T)\).
For positive \(c\), \((h-A)T<2\) since \(\ell T<2\), so \(z\tan z<1\),
\(z<1\), and \(w<2/(A\ell T z^2)\), sufficient if \(z\ge2/5\). For
smaller \(z\), (A.13) gives

\[w[2f(d)-(h-B)/T-2z\tan z]=\frac B{\ell T}\frac{\tan z/z}{\tan d/d}.\]

The bracket exceeds one since \(f(d)\ge\cos(2/5)>0.92\), \(h/T<0.4\),
\(\tan(2/5)<0.43\). These follow from the sine and cosine series (for
\(h/T\) use \(1/T=\tan(\ell/2)\)). The right side is less than \(2\pi\)
since \(B<h\), proving the bound.

\subsection{Existence, uniqueness and regularity}

To keep all calculations regular at the ends define

\[\begin{gathered}N(t)=\frac{1-s_0(t)}{t^2},\quad I(t)=\frac{1-t\cot t}{t^2},\quad
\tau(t)=\frac{\tan t}{t},\\
r=\frac{s_0(H)}{s_0(\ell/2)},\quad
U=\frac{N(h)r}{p_+},\quad G=\frac{\pi h^2(1+s_0(h))r}{p_+},\quad
J=\frac{\pi N(h)}{p_-r}.\end{gathered}\]

Use continuous extensions \(N(0)=1/6,I(0)=1/3,\tau(0)=1\). Then
\(T=hr/\ell\), \((h-A)T=h^4 U\), \(AT\ell=G\), \(B/T=\ell h^2 J\).

For \(c<0\) take \(b=z/h\), \(k_0=\ell w\), \(d=k_0z\). The equations
(A.2), (A.13), after rescaling, become

\[\begin{aligned}
P_-&=(h^2U-2b^2 k_0^2\tau(d))\cos z+b^2s_0(z)(G w\tau(d)-2)=0,\\
Q_-&=-w(I(H)/2+\ell J-2b^2 k_0^2 I(d))\cos z+
(2wb^2-J/\tau(d))s_0(z)=0 .
\end{aligned}
\tag{A.14}\]

In fact multiply the first residual (left minus right) by \(\cos z/h^2\)
and use \(2f(d)-h/T=h^2 I(H)/2-2d^2 I(d)\) in the second. Section A.7
excludes all such roots for
\(0<h<\pi,0<b<1/2,0<w<7,k_0<1,b(1+k_0)<1/2\).

For \(c>0\) take \(v=z/h^2\), \(k_0=\ell w\), \(c=k_0 z\). We have
\(v<1/4\) since \(2v^2\le U\le1/12\) by \(N\le1/6\), \(r\le\pi/2\).
Dividing the first residual by \(h^4\) and using (A.13) gives

\[\begin{aligned}
P_0&=U-v^2(2\tau(z)+2k_0^2\tau(c)+Gw\tau(c)\tau(z)),\\
Q_0&=w[I(H)/2+\ell J-2h^2v^2(k_0^2 I(c)+\tau(z))]-J\tau(z)/\tau(c).
\end{aligned}
\tag{A.15}\]

At every admissible common zero Section A.7 proves

\[\det\begin{pmatrix}
(h\partial_h-2v\partial_v)P_0 & \partial_w P_0\\
(h\partial_h-2v\partial_v)Q_0 & \partial_w Q_0
\end{pmatrix}>0,\qquad r_L>0 .
\tag{A.16}\]

Indeed substitution into (A.3) gives

\[\frac{r_L}{2}=
\frac{\cos c\cos z(1+s_0(\ell))-\pi w z s_0(c)\sin z}{s_0(\ell/2)p_+}
-\frac{hv}{s_0(H)}\left(k_0s_0(c)\cos z+
\frac{\pi(1-k_0)s_0(z-c)}{p_-}\right).
\tag{A.17}\]

For \(r_R/2\) the subtraction becomes addition, so \(r_R>r_L\). In
particular the masses are positive. The first column in (A.16)
differentiates in \(\log h\) at fixed \(z,w\). Thus each solution is
locally a smooth graph over \(z\). More explicitly, let \(E_1,E_2\) be
the two left sides minus right sides of (A.2). For \(c>0\) they equal
\(h^4 P_0,\ell z\tau(c)h^2 Q_0\). For \(c<0\) they equal
\(h^2P_-/\cos z,\ell z\tau(d)h^2 Q_-/\cos z\). None of these factors
vanishes in its open domain.

We justify the global count. At \(h=0\) equations (A.15) reduce to

\[1/24-2v^2(1+\pi^2 w^2)=0,\qquad w/3-1/(6\pi)=0.\]

They have the unique nonnegative solution \(w=1/(2\pi)\),
\(v=1/\sqrt{60}\), regular in \((v,w)\). Indeed the determinant is
\(-4v(1+\pi^2w^2)/3\) and \(k_0=1/2\) there. The implicit function
theorem gives one admissible branch for small positive \(h\), with
\(z=h^2v(h)\) strictly increasing there by differentiation. Any sequence
of roots with \(z\to0\) must tend to this end. Indeed for any limiting
\(h>0\) one has \(v\to0\) and \(P_0\to U>0\), even for \(h=\pi\).

At \(h=\pi\) and fixed positive limiting \(z\), (A.15) reduces after
multiplying by \(\pi^4,\pi^2\) respectively to

\[2(1-z\tan z)=2\pi w z\tan z,\qquad
2w(1-z\tan z)=(\pi/2)\tau(z).\]

The second equation forces \(w>0\) and \(1-z\tan z>0\). Eliminating
\(w\) gives \((1-z\tan z)^2=(\pi^2/4)\tan^2 z\). Thus
\(1-z\tan z=(\pi/2)\tan z\), whose unique positive solution in \((0,1)\)
is \(z_c=\pi/2-a_c\). Indeed \(\cot z=\pi/2+z\) and the two sides cross
once before \(z=1\).

There is no other boundary through which solutions can enter or leave at
positive \(z\). In fact the parameters \(h,v,w\) lie in a bounded box.
At a limit with \(0<h<\pi\) and \(z>0\), \(w=0\) is excluded by \(Q_0\),
and \(c=z\) by (A.13) when \(c+z<H\). If \(c+z=H\) the forward teacher
is at the right endpoint and the reversed one is interior, already
excluded by the endpoint sum in Section A.4. Here \(x=h-2z\) could equal
zero only if \(c=0\), already excluded. This exclusion requires no
assumption about the limiting masses. The inner and exterior endpoint
formulas still agree by continuity for \(0<h<\pi\). The corner at
\(Z=h\) contributes zero, so (A.9) gives a sum at most
\(h(\sin x+\sin(h-x))/(h+S)\) while (A.8) gives
\(2\pi(\sin x+\sin(h-x))/(k+S)\), strictly larger. All other bounds
above are strict consequences of the equations, including \(z<1\).

Consequently on compact subintervals of \((0,z_c)\) or \((z_c,\pi/2)\)
the solution set is compact and locally a graph by (A.16). Each fiber is
finite by compactness and isolation, and its size is locally constant by
the implicit function theorem and compactness (an additional sequence
would have a limit on an existing graph). Near zero the count is one,
and above \(1\) it is zero. At \(z_c\) any interior root would persist
above \(z_c\), so there is none. This proves the claimed range,
uniqueness, and convergence to \(h=\pi\) at \(z_c\). Formulas (A.3),
(A.17) give bounded masses there, and the limiting forces at the
opposite rays fix the masses to \(P(\pi),P(0)\) by the kernel formula.
At \(h\to0\) formula (A.17) and its companion give \(r_L,r_R\to1/2\).

\subsection{Finite inequalities}

This section specifies the finite part of the proof. The accompanying
\texttt{sim/angle\_certify.py} is executable verification using only
integer and rational operations for decisions. The following are the
complete tests, including their domains. A box passes if its exclusion
or its required strict inequality holds throughout by the enclosure
rules below. Otherwise bisect the coordinate of largest relative width,
covering both closed halves. The initial boxes have lower endpoints
zero.

\begin{longtable}[]{@{}llr@{}}
\toprule\noalign{}
Test & Upper endpoints & Boxes examined, including subdivisions \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\texttt{exterior} & \(\pi\) & 27 \\
\texttt{three} & \(3\pi/4,1\) & 233 \\
\texttt{equations} & \(\pi,1/4,7\) & 2625 \\
\texttt{negative} & \(\pi,1/2,7\) & 2327 \\
\end{longtable}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  For (A.11) test the positive difference of the right and left sides.
\item
  For (A.12) substitute \(\ell=u(1-t)\), \(h=\pi-\ell\), \(S=\sin\ell\),
  \(k=\pi+\ell\) and
  \[A_0=\frac{\pi(k s_0(u)-St s_0(ut))}{k^2-S^2},\qquad B_0=\frac{\pi(kt s_0(ut)-S s_0(u))}{k^2-S^2}.\]
  Exclude \(\ell>\pi/2\), \(u(1+t)>\pi\), \(4u(A_0+B_0)>h\), or
  \(B_0<0\). These exclusions are valid by Section A.4. On remaining
  boxes check \(A_0>0\) and (A.12).
\item
  For (A.16) use variables \((h,v,w)\) in (A.15). Exclude \(k_0\ge1\),
  \(z>1\), \(hv(1+k_0)\ge1/2\), or either residual separated from zero.
  On remaining boxes certify \(k_0<1\), \(hv(1+k_0)<1/2\), positivity of
  (A.17) and the determinant in (A.16).
\item
  For (A.14) use \((h,b,w)\). Exclude \(k_0\ge1\), \(b(1+k_0)\ge1/2\),
  or either residual separated from zero. The remaining boxes are near
  the boundary zero \(X_*=(\pi,1/2,1/\pi)\) of (A.14), verified by
  substitution. At \(X_*\), \(d=0\), \(z=\pi/2\), \(G=2\pi\),
  \(J=1/(2\pi)\), so both coefficients of \(s_0(z)\) vanish and
  \(\cos z=0\). They lie in \(h\ge3\), \(b\ge0.45\),
  \(0.25\le w\le0.4\). Enlarge each to include \(X_*\). With
  \(Y=(P_-,Q_-)\) form the interval columns \(Y_h,Y_b,Y_w\) on the
  enlarged box. Certify the strict upper bounds
\end{enumerate}

\[\det(Y_b,Y_w)<0,\qquad
\det(Y_h,Y_w)+\det(Y_b,Y_w)/10<0 .\]

To justify the last test, if \(Y(X)=0\), integrate the Jacobian on the
segment from \(X_*\) to \(X\). Each averaged column lies in the same
interval enclosure. Taking determinants against the averaged third
column gives \(0=D_h(h-\pi)+D_b(b-1/2)\) with \(D_b<0\),
\(D_h+D_b/10<0\). But \(b-1/2<-b\ell w\le-\ell/10\) by the box bounds
and the domain. The combination is strictly positive, a contradiction.

\paragraph{Verification details}

The mesh is \(1/M\) for \(M=10^{48}\). Each operation rounds lower and
upper endpoints outward. For multiplication take the minimum and maximum
of the four integer products divided by \(M\), with floor and ceiling.
Reciprocals of strictly positive intervals use \(M^2\) divided by the
endpoints in reverse order. Midpoints round down with the shared cut
included in both children. The relative widths for the split are the
integer parts of \(M\) times width divided by initial upper endpoint,
ties going to the first coordinate. Use

\[3.141592653589793238<\pi<3.141592653589793239,\]

checked by the alternating arctangent series through 16 terms with the
next term bounding the error in \(\pi=16\arctan(1/5)-4\arctan(1/239)\).
The identity follows by the tangent addition formula with
\(4\arctan(1/5)-\arctan(1/239)\in(0,\pi/2)\) and tangent one.

For the four functions \(\cos t,s_0(t),N(t),I(t)s_0(t)\) the
coefficients of \(t^{2i}\) are \((-1)^i\) times

\[\frac1{(2i)!},\quad\frac1{(2i+1)!},\quad\frac1{(2i+3)!},\quad\frac{2i+2}{(2i+3)!}.\]

Evaluate through \(i=32\) by interval Horner evaluation and add
\([-1/M,1/M]\). This also works for the termwise derivative, evaluated
as \(t\) times a polynomial in \(t^2\). The alternating tails for
\(0\le t\le4\) are bounded by \(70\cdot4^{66}/66!<1/M\) by the first
omitted term. For function values evaluate at the two endpoints using
decrease on \([0,\pi]\). Indeed \(s_0\) decreases there,
\(I(t)s_0(t)=\int_0^1 r^2s_0(rt)\,dr\), and
\(N(t)=\int_0^1\int_0^1 r^2(1-y)\cos(try)\,dy\,dr\) by integrating
twice. Here \(I(t)s_0(t)\) always denotes the continuous product
\((s_0(t)-\cos t)/t^2\), even at \(\pi\). The latter three functions
also decrease up to \(4\) since \(\sin t-t\cos t>0\) through \(4\) (it
decreases from \(\pi\) to a positive value on \([\pi,4]\) since
\(4-\pi<1\) and \(4\cos(4-\pi)>2\)), and \(N\) is the integral of
\(r I(rt)s_0(rt)\) from \(r=0\) to \(1\) by integrating \(-s_0'\). For
cosine use lower bound \(-1\) if the upper endpoint reaches the lower
bound for \(\pi\). For the upper bound use the cosine at the lower
endpoint. This encloses the values on the intersection with \([0,\pi]\),
which contains every actual cosine argument, even when the rounded box
extends past \(\pi\).

Use \(\sin t=t s_0(t)\), \(\tau(t)=s_0(t)/\cos t\) and
\(I(t)=(I(t)s_0(t))/s_0(t)\). Derivatives use the chain, product and
quotient rules with the derivative polynomial evaluated on the whole
argument interval. In the last two tests intersect \(\pi-h\) with the
nonnegative half-line, retaining its ordinary derivative. Subdivide
before evaluating (A.15) if the upper bound of \(z\) or \(c\) exceeds
\(1.3\), or (A.14) if the upper bound of \(d\) reaches \(1\). This
avoids divisions across a pole. In (A.14) only \(\tau(d)\) is needed.
Even on the segment to \(X_*\) one has \(d\le (\pi-3)(2/5)\pi/2<1\), and
\(\cos z\) is never a denominator there. Thus the finite tests enclose
the entire specified regions, including points arbitrarily close to the
open boundaries.

\subsection{Collinear points and curvature}

For a ray at \(t\) of total mass \(r\) the opposite contributes zero to
its force. Its radial and tangential force components are \((P(t)-r)/2\)
and \(P'(t)/2\). For \(0<t<a\),

\[\pi P'(t)=2(t\sin a\cos t-(\pi-a)\cos a\sin t).\]

For \(a<\pi/2\) the function \(\tan t/t\) increases strictly from one to
\(\tan a/a\) by differentiation, and \(\tan a/a>\tan a/(\pi-a)\). This
gives exactly the off-axis roots in the theorem since \(\tan a+a\)
increases from zero to infinity. On \([a,\pi-a]\) both kernel
derivatives are nonpositive and their sum is negative for \(a<\pi/2\).
For \(t=\pi-b\), \(0<b<a\),

\[\pi P'(t)=(a-b)\sin(a-b)-(a+b)\sin(a+b)
=-2b\sin a\cos b-2a\cos a\sin b<0.\]

Evenness gives the other half. When \(a=\pi/2\), the first derivative
formula is positive on \((0,a)\), \(P'(a)=0\), and the last formula is
negative beyond \(a\). Thus the only opposite stationary pairs are the
bisector line and, at \(\alpha=\pi\), the teacher line. The stated
masses and losses follow. In particular
\(P(0)=2(\sin a+(\pi-a)\cos a)/\pi\),
\(P(\pi)=2(\sin a-a\cos a)/\pi>0\).

For collinear rows perturb each by \(\eta_i\) times a fixed unit vector
perpendicular to their line. If \(q_*\) is the value of \(q\) there, the
second derivative is

\[-\frac{q_*}{\pi}\sum_i\frac{\eta_i^2}{r_i}
+\frac12\sum_{\text{occupied rays }J}\left(\sum_{i\in J}\eta_i\right)^2 . \tag{A.18}\]

Indeed the test direction variation in the force contributes
\(q_*/(\pi r_i)\) times the transverse perturbation by Section A.1. The
residual variation uses the second moment on the common active region,
\(I/2\) for the same ray and zero for opposite rays. Differentiation
follows by the ReLU Lipschitz bound and the finite second moment. With a
single occupied ray and \(q_*>0\) choose two entries \(1,-1\). Here
\(q_*=|\sin(t-a)|+|\sin(t+a)|\) for any collinear configuration on that
line. It vanishes only on the teacher line at \(\alpha=\pi\). With both
bisector rays occupied, \(q_*=2\sin a\) and
\(P(\pi)\le 2\sin a/\pi<2q_*/\pi\), so perturb just one row on the
negative ray. All these points also have positive curvature under common
rescaling by radial stationarity.

\paragraph{Curvature on the asymmetric branch}

For two rays the full four-dimensional Hessian is nonsingular along this
branch. Here are details relating the force Jacobian to (A.16). In
smooth polar coordinates take the four scalar force components at the
two occupied directions. The inner and exterior vector moment residuals
are invertible linear combinations of them, since they are proportional
to \(F_R-F_L\) and \(-F_L-F_R\) by Section A.1. Testing each against its
two endpoint normals is invertible since \(S>0\). The defect formulas
then replace the moment residuals by the two differences between actual
endpoint values and prescribed inner values, and the two differences
from prescribed exterior values. Indeed the multiplying matrices have
diagonals \(h,h\) or \(k,k\) and off-diagonals \(S\), both invertible.
The actual endpoint values depend on the masses by the invertible map
with off-diagonal entries \(-S\) and diagonal zero. Subtract the
exterior pair from the inner pair. This leaves an angular system
independent of the masses, equivalent by the sum and difference, scaling
and elimination in Sections A.5 and A.6 to (A.15). All changes of
equations are smooth invertible row operations near a root, so their
derivatives preserve rank there. The change from the two angles to
\((h,w)\) at fixed \(z\) is nonsingular since \(c=\ell zw\),
\(\ell z>0\). By (A.16) the angular block has rank two. The force is the
negative Cartesian gradient and the polar coordinate change is
nonsingular, proving the Hessian assertion.

The unique graph over \((0,z_c)\) is continuous by local smoothness. At
the limit \(z_c\) the two rows have strictly negative curvature in the
negative-ray variation of (A.18). The other transverse coefficient
\(1/2-2\sin a_c/(\pi P(0))\) vanishes because
\((\pi-a_c)\cos a_c=\sin a_c\). Only the strictly negative direction is
needed at the limit. By continuity this persists nearby. A continuous
nonsingular symmetric matrix on a connected interval cannot change the
number of negative eigenvalues, so a negative direction exists
everywhere on the branch. For a splitting, distribute the perturbation
of each merged row in the same positive proportions as its masses. The
loss along the resulting straight line is identical by homogeneity. At
the other end the two limiting rows are nonzero and the limiting Hessian
is positive semidefinite as proved next. By continuity its least
eigenvalue must be zero.

\paragraph{Single teacher ray at the antipodal endpoint}

Rotate so the teacher is \(|x_1|\) and the occupied ray is \(e_1\) with
mass one. Since \(q_*=0\), the full Hessian is positive semidefinite. In
fact for arbitrary variations \(\delta w_i\) the second derivative is
\(\frac12|\sum_i\delta w_i|^2\) by the same force differentiation as
(A.18). Radial variations increase the loss in some directions.

Partition the rows into two nonempty groups of masses \(p,q=1-p\). If
necessary perturb the masses arbitrarily little along the stationary set
so \(p\ne q\). Within the groups split the perturbed aggregate vectors
\((p,\epsilon),(q,-\epsilon)\) proportionally. Write \(g\) for the
change in the student. The identity \(s(t)-s(-t)=t\) shows \(g\) is even
under simultaneous input reversal. On \(x_1\ge0\) it equals
\((\epsilon x_2-q x_1)_++(-\epsilon x_2-p x_1)_+\) for \(\epsilon>0\).
Thus the loss change is \(\tfrac12\mathbb E[g^2-|x_1|g]\). On the right
semicircle set \(t=x_1/|x_2|\) separately in each quadrant. The change
becomes

\[\frac1\pi\sum_{b\in\{p,q\}}\int_0^{\epsilon/b}
\frac{(\epsilon-bt)^2-t(\epsilon-bt)}{(1+t^2)^2}\,dt
=\frac{\epsilon^3}{6\pi}\left(\frac2p+\frac2q-\frac1{p^2}-\frac1{q^2}\right)+O(\epsilon^5).\]

This expansion follows by rescaling \(t=\epsilon y\) on fixed bounded
intervals. The parenthesis is \(-(p-q)^2/(p^2q^2)<0\). Even if the
original masses were equal there are therefore points of lower loss
arbitrarily close, by first varying the masses at constant loss. This
proves the saddle assertion. Since local minima must pass the nonzero
gradient and zero-row directional tests, the classification proves the
local minimum claim.

\subsection*{Numerical evidence}

Bisection gives \(\alpha_c\simeq127.521476444374^\circ\). The following
values use the reflected representative with positive angles measured
from the bisector, sorted increasingly. The last column is the least
Cartesian Hessian eigenvalue for two rows.

\begin{longtable}[]{@{}
  >{\raggedleft\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.2000}}
  >{\raggedleft\arraybackslash}p{(\linewidth - 8\tabcolsep) * \real{0.2000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedleft
\(\alpha\) in degrees
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Angles in degrees
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Masses
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
\(L/C\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedleft
Least eigenvalue
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
127.53 & 0.08895, 179.99994 & 1.141953, 0.257845 & 0.3624533 &
-1.71247 \\
130 & 13.76346, 178.34735 & 1.117334, 0.269824 & 0.3792863 & -1.29246 \\
140 & 34.52897, 165.90614 & 1.023712, 0.296321 & 0.4332938 & -0.69768 \\
150 & 46.11975, 151.44696 & 0.930444, 0.313554 & 0.4682874 & -0.43856 \\
160 & 55.90844, 136.08984 & 0.829390, 0.335128 & 0.4887169 & -0.23940 \\
175 & 73.48713, 109.28896 & 0.638701, 0.403043 & 0.4996542 & -0.02134 \\
179 & 82.60181, 97.92111 & 0.555498, 0.452906 & 0.4999938 & -0.00142 \\
\end{longtable}

The floating-point checks in \texttt{sim/angle\_check.py} solve (A.2),
test the closed-form forces before and after splitting, compare loss
ratios to a direct root search, and use centered differences of the
Cartesian gradient with step \(10^{-6}\) followed by Jacobi
diagonalization. They also test the additional single-ray roots and
compare the normalized equations with the endpoint formulas at 250
parameter triples away from the solution branch. Only the rational
enclosures in Section A.7 enter the proof.

%% file: appB.tex
\section{Proof of Theorem~\ref{thm:lengths}: two teachers of any lengths}
\subsection*{Results}

Use \(u(t)=(\cos t,\sin t)\), \(v(t)=u'(t)\), teachers \(e=u(0)\) and
\(\rho u(\alpha)\), \(0<\rho\le1\), and \(0<\alpha\le\pi\). For a
rotation-invariant planar input with \(\mathbb E|x|^2=2\), put

\[s(t)=\max(t,0),\quad f^*(x)=s(e\cdot x)+\rho s(u(\alpha)\cdot x),\quad
f_W(x)=\sum_{i=1}^m s(w_i\cdot x),\qquad L=\tfrac12\mathbb E(f^*-f_W)^2.\]

We take integer \(m\ge1\). A stationary configuration here has all rows
nonzero and vanishing Cartesian gradient. Spurious means locally
minimizing with loss above the global minimum. Local minima include
non-strict ones. For \(m\ge2\) the global minima have total mass (sum of
lengths) \(1,\rho\) on the two respective teacher rays, with any
remaining rows zero.

\begin{itemize}
\item
  \textbf{A.} For each fixed \(0<\alpha<\pi\), width two has a
  positive-loss strict local minimum with positive definite Hessian for
  all sufficiently small positive \(\rho\). Its rows are
  \(e+\rho a_*+o(\rho)\) and \(\rho r_*u(-t_*)+o(\rho)\), where
  \(0<t_*<\pi-\alpha\) and

  \[\cot t_*+\frac1{2\pi-t_*}=\frac1\alpha-\cot\alpha.\]

  Formulas for \(a_*,r_*\) are below. The same point remains a strict
  local minimum in every ambient dimension with rotationally invariant
  input normalized by \(\mathbb E|x|^2=d\). At \(\alpha=\pi/2\) the
  conclusion holds for \(0<\rho\le 10^{-16}\). The smallness condition
  in general can depend on \(\alpha\).
\item
  \textbf{B for distinct lines.} For all \(0<\alpha<\pi\),
  \(0<\rho\le1\) and \(m\ge3\), every local minimum is global. Every
  nonglobal stationary point with nonzero rows has at most three rays,
  and for \(m\ge3\) has strictly negative curvature. Three rays already
  give negative curvature at width three.
\item
  \textbf{C for \(\alpha=\pi\).} For each \(m\ge2\), spurious local
  minima exist at the antipodal angle \textbf{if and only if
  \(\rho<2/m\)}. They use the strong ray alone, with positive masses
  summing to one. Equal masses always work in that range. For example
  \(m=3,\rho=1/2,w_i=e/3\) is such a minimum. These minima have flat
  directions and a positive semidefinite Hessian. The test below
  classifies every split, including equality cases. At width one the two
  teacher rays with their own masses are the only local minima. Both are
  strict, and the ray at \(\pi\) is spurious exactly when \(\rho<1\).
\end{itemize}

Here is the exact single-ray split test at \(\pi\) for \(m\ge2\).
Normalize the occupied teacher's mass to one and call the other mass
\(\beta\) (thus \(\rho\) or \(1/\rho\)). For positive fractions \(p_i\)
summing to one take vectors \(z\) with
\(\sum p_i z_i=0,\ \max |z_i|=1\). Define

\[G_\pm(t)=\sum_i p_i(\pm z_i-t)_+,\qquad
\Theta(p)=\min_z\frac{\sum_\pm\int_0^\infty G_\pm^2\,dt}
{\sum_\pm\int_0^\infty tG_\pm\,dt}.\]

The corresponding rows are \(p_i\) times the occupied teacher vector.
The split is a local minimum exactly for \(\beta<\Theta(p)\). Otherwise
it is a saddle, including at equality. This is a compact test with
piecewise cubic integrals. In particular for two masses \(p,q\) it gives
\(2(1/p+1/q)/(1/p^2+1/q^2)\).

\textbf{Higher dimensions.} Under the same rotational symmetry and
\(\mathbb E|x|^2=d\), the global description and the local-minimum
classifications in B and C hold for \(d\ge3\), using the span lemma of
Section B.7. The planar curvature statements concern planar stationary
configurations. In C the scalar test above suffices in all dimensions.

\subsection{Basic facts}

For a degree-two positively homogeneous integrand the expectation is
\(1/\pi\) times its unit-circle integral, by averaging rotations. In
higher dimension the same averaging makes these expectations identical
to the standard Gaussian ones. Nonzero rows admit differentiation by
domination by a constant times \(|x|^2\) (any atom at the origin
contributes zero). With \(R=f^*-f_W\), \(D=e+\rho u(\alpha)-\sum w_i\),
\(w_i=r_i u(t_i)\), we get

\[F(t)=\frac1\pi\int_{t-\pi/2}^{t+\pi/2}R(u(y))u(y)\,dy,\quad
F(t)+F(t+\pi)=D/2,\qquad F'(t)=q(t)v(t)/\pi,\]

\[q(t)=R(v(t))+R(-v(t))=|\sin t|+\rho|\sin(t-\alpha)|-\sum_i r_i|\sin(t-t_i)|.\]

The sum identity follows from \(R(x)-R(-x)=D\cdot x\), and
differentiation uses the endpoints. On the circle modulo \(\pi\),
\(q''+q=2(\delta_0+\rho\delta_\alpha-\sum r_i\delta_{t_i})\) by the
derivative jumps.

For nonzero \(d,b\) let \(g\) be their unsigned angle. Integrating
\(2|d|\cos(y-g)u(y)\) from \(g-\pi/2\) to \(\pi/2\) in a frame with
\(b\) first and \(d\) at angle \(g\) gives

\[2\pi\mathbb E[s(d\cdot x)\mathbf1_{b\cdot x>0}x]=|d|\sin g\, b/|b|+(\pi-g)d.\]

This also holds in higher dimension by the Gaussian reduction. Twice the
unit feature inner product is

\[K(g)=(\sin g+(\pi-g)\cos g)/\pi,\qquad K'(g)=-(\pi-g)\sin g/\pi.\]

The even periodic extension is \(C^2\) by matching derivatives. In
higher dimensions the same regularity away from zero vectors follows
also from the expansion near parallel or antiparallel unit vectors,
where after removing the smooth linear inner product term at parallelism
the remainder is \(\sin g-g\cos g\) divided by \(\pi\) in the small
angle to the nearer line. This is the cube of the chord length times a
smooth function of its square (use \(g=2\arcsin(\mathrm{chord}/2)\)).

Radial stationarity gives \(\mathbb E[R f_W]=0\). At a zero row the
one-sided derivative along \(b\) is \(-\mathbb E[R s(b\cdot x)]\), so
the teacher directions force \(\mathbb E[R f^*]\le0\) at a minimum and
hence \(R=0\). Zero loss gives pointwise equality by continuity on the
circle. The jumps of \(q'\) then fix the unsigned masses, and \(D=0\)
fixes the orientations, also for antipodal teachers by total and signed
mass.

For later use the planar Cartesian Hessian on variations \(h_i\) at
nonzero rows is

\[\mathbb E\left(\sum_i\mathbf1_{w_i\cdot x>0}h_i\cdot x\right)^2-
\sum_i\frac{q(t_i)}{\pi r_i}(h_i\cdot v(t_i))^2. \tag{B.1}\]

Indeed \(\nabla_{w_i}L=-F(t_i)\), so the residual variation gives the
square, and the test-direction variation uses \(F'\). Opposite
transverse variations of two rows on a common ray give negative
curvature whenever \(q>0\) there. For a group of rows on one ray with
fractions \(\lambda_i>0\) of its mass, replace the merged row \(w\) by
\(\lambda_i w\). This linear embedding preserves the loss identically by
homogeneity. It takes variations \(h\) to \(\lambda_i h\) and hence
preserves their second variations. The gradient for each member equals
the merged gradient because the gates coincide.

\subsection{Small second teacher}

Write \(S_b=s(b\cdot x)\), \(V=u(\alpha)\),
\(A_a=\mathbf1_{e\cdot x>0}a\cdot x\). In the coordinates
\(w_1=e+\rho a,w_2=\rho b\), the loss divided by \(\rho^2\) is

\[J_\rho=\tfrac12\|(S_{e+\rho a}-S_e)/\rho+S_b-S_V\|_2^2
\longrightarrow J_0=\tfrac12\|A_a+S_b-S_V\|_2^2.\]

This convergence is locally \(C^2\) in \((a,b)\) for \(b\) off the line
of \(e\). Indeed the first difference quotient converges in \(L^2\) by
dominated convergence, uniformly for bounded \(a\) since the error is
bounded by \(2|a||x|\) on \(|e\cdot x|\le \rho |a||x|\) and zero
elsewhere. The same strip estimate applies to the change of gate in the
first derivatives. In (B.1) the scaling cancels. The gate blocks
converge uniformly on compact sets by the same estimate, the first
diagonal correction tends to zero since \(|q(t_1)|\le \rho(|a|+1+|b|)\),
and

\[q(t_b)/\rho=
|V\cdot v(t_b)|+
\big(|e\cdot v(t_b)|-|(e+\rho a)\cdot v(t_b)|\big)/\rho.\]

On a compact set off the line of \(e\), \(|e\cdot v(t_b)|\) has a
positive lower bound. The second term is then exactly
\(-\operatorname{sgn}(e\cdot v(t_b))a\cdot v(t_b)\) for small \(\rho\),
proving the needed convergence. The domain restriction matters. At
\(a=u(\pi/2)\) the limiting correction has different one-sided limits as
\(t_b\) crosses zero.

\paragraph{Projection and angular maximization}

Use twice the expectation as inner product in the following projection.
The columns of \(a\mapsto A_a\) are orthonormal. The projection
coefficients of \(S_{u(t)}\) are

\[p(t)=\big(\sin |t|\,e+(\pi-|t|)u(t)\big)/\pi,\qquad |t|\le\pi.\]

Take \(b=r u(-t)\) with \(0<t<\pi-\alpha\). Completing the square gives
the optimizer \(a=p(\alpha)-rp(-t)\) and the minimized loss

\[\frac{N(\alpha)-2rM+r^2N(t)}{4\pi^2},\]

where, with \(A(t)=t\sin t\), \(B(t)=\sin t-t\cos t\),

\[\begin{aligned}
N(t)&=\pi^2(1-|p(t)|^2)=\pi^2-(\pi-t)^2-\sin^2 t-2(\pi-t)\sin t\cos t,\\
M&=\pi^2(K(\alpha+t)-p(\alpha)\cdot p(-t))=A(\alpha)A(t)-B(\alpha)B(t).
\end{aligned}\]

For example \(\pi^2 p(\alpha)\cdot p(-t)\) expands to

\[\sin\alpha\sin t+(\pi-t)\sin\alpha\cos t+(\pi-\alpha)\sin t\cos\alpha+
(\pi-\alpha)(\pi-t)\cos(\alpha+t).\]

Subtract this from \(\pi^2 K(\alpha+t)\) and use the addition formulas.
\(N(t)>0\) for \(0<t<\pi\) by \(N(0)=0,\ N'=4(\pi-t)\sin^2 t\). Put
\(\Delta=t^2-\sin^2t,\ k=2\pi-t\). Multiplying out with
\(N=\Delta+2(\pi-t)(t-\sin t\cos t)\) gives

\[NB'-N'B/2=k\sin t\,\Delta,\qquad NA'-N'A/2=(\sin t+k\cos t)\Delta.\]

Consequently

\[\left(\frac M{\sqrt N}\right)'=
\frac{A(\alpha)k\sin t\,\Delta}{N^{3/2}}\left(H(t)-B(\alpha)/A(\alpha)\right),
\quad H(t)=\cot t+1/k.\]

\(H'=1/k^2-\csc^2t<0\). It starts at infinity and at \(\pi-\alpha\) is
\(-\cot\alpha+1/(\pi+\alpha)<B(\alpha)/A(\alpha)\). At the unique root
\(t_*\) the quotient has strictly negative second derivative and
positive value, since \(M>0\) for small \(t>0\) by its expansion
\(A(\alpha)t^2+O(t^3)\). Set \(r_*=M/N\) there, \(b_*=r_*u(-t_*)\) and
\(a_*=p(\alpha)-r_*p(-t_*)\).

Minimizing over \(r\) subtracts \((M/\sqrt N)^2/(4\pi^2)\) from a
constant. The remaining second derivative is strictly positive, and the
two eliminated blocks are positive definite (\(I/2\) and
\(N/(2\pi^2)\)). This proves positive definiteness in Cartesian
coordinates too. The limiting loss is positive since on \(x_1<0,x_2>0\)
near the vertical axis only the target term is active. The implicit
function theorem applied to the gradient gives a nearby minimum for
small positive \(\rho\). Only continuity in the parameter and continuity
of the unknown-variable Jacobian are needed, as follows also by
contracting with the inverse limiting Hessian on a small ball. Positive
loss persists, and width two realizes zero loss.

\paragraph{Transverse directions}

Each extra coordinate gives the same block, with no mixed terms by
reflection. For \(g_{ij}\) the angle between students, \(g_{ij}^*\) that
between student \(i\) and teacher \(j\), the block and its stationary
identity are

\[C_{ij}=\frac{\pi-g_{ij}}{2\pi}-\delta_{ij}\frac{q(t_i)}{2\pi r_i},
\qquad C W=B_* V_*,\quad (B_*)_{ij}=\frac{\pi-g_{ij}^*}{2\pi}.\]

Here \(W,V_*\) are the two-by-two planar row matrices of students and
teachers. The Hessian in \((a,b)\) of \(J_\rho\) equals that in
\((w_1,w_2)\) of \(L\), also for these variations. The gate intersection
gives the first term by Gaussian independence. For the test-direction
derivative the vector kernel above gives the second term, since
differentiating in a normal direction changes the direction vector and
has zero first variation of the angle for nonparallel pairs. At parallel
pairs the sine coefficient is zero and the same transverse formula
follows by continuity. The identity follows by setting the two planar
forces to zero.

Order students by angles near \(-t_*,0\) and teachers by \(0,\alpha\).
Both row matrices have positive determinant. In the limit
\((2\pi)^2\det B_*\to(\pi-t_*)(\pi-\alpha)-\pi(\pi-\alpha-t_*)=\alpha t_*>0\).
Thus \(\det C>0\), and its large-row diagonal tends to \(1/2\). This
proves the assertion for all dimensions.

\paragraph{\texorpdfstring{A conservative explicit radius for
\(\alpha=\pi/2\)}{A conservative explicit radius for \textbackslash alpha=\textbackslash pi/2}}

Section B.5 gives \(1.15<t_*<1.16\) and \(.3<r_*<.4\). At \(t=t_*\) it
also yields

\[\det J_0''=\frac{A(\alpha)k\sin t\,\Delta(-H')}{16\pi^4 r_*}>1/200.\]

Indeed multiply the eliminated determinants by the reduced second
derivative above and divide by \(r_*^2\) for the polar Jacobian. Also
\(|a_*|\le1+r_*\). The trace is at most \(2+(1+1.4)/(.3\pi)<5\) by the
limit of (B.1). The other three eigenvalues each lie below 5, so the
least eigenvalue exceeds \(1/(200\cdot5^3)=1/25000\).

On the closed Euclidean ball of radius \(\epsilon=10^{-8}\) about
\((a_*,b_*)\), and \(0\le\rho\le10^{-16}\), the Hessian differs from the
central limiting one by at most \(1000(\epsilon+\rho)\) in operator
norm. We have \(|a|\le2\), \(.29<|b|<.41\). The angle changes from
\(0,-t_*\) are at most \(4\rho,4\epsilon\) by integrating the angular
derivative on the segments. The first correction has norm at most
\(4\rho\) and the cross gate block changes by at most
\(8(\rho+\epsilon)\) by the angular measure of the changed gates
(unit-circle integral). In the second correction the numerator after
division by \(\rho\) has magnitude at most 3 and changes by at most
\(13\epsilon\) by the displayed formula with fixed sign. The normal
projector changes by at most \(8\epsilon\), and the reciprocal length by
at most \(13\epsilon\). Indeed \(|e\cdot v(t_b)|\) stays above \(2\rho\)
since the angle remains between \(-\pi/2\) and \(-1\). The numerator
bound on its change is \((1+2)4\epsilon+\epsilon\), and \(1/.29^2<13\).
Summing the block estimates costs at most

\[\left[4+8+\frac{(13+3\cdot8)/.29+3\cdot13}{\pi}\right](\epsilon+\rho)<1000(\epsilon+\rho),\]

where a symmetric off-diagonal pair has the norm of its cross block.
Thus \(J_\rho''\succeq I/50000\). At the center the gradient norm is at
most \(100\rho\), since at \(a=0\) both gradients agree exactly and
integrating the first block column difference along the \(a\) segment
costs at most \((4+8)|a_*|\rho\). As \(100\rho<\epsilon/50000\), the
gradient points outward on the boundary, so minimization on the ball
gives an interior strict minimum. Its negative-angle row precludes zero
loss. The transverse test also holds throughout this range at the
minimum, since the four unscaled angle entries change by at most
\(4(\rho+\epsilon)\) from their limiting values (determinant change at
most \(16\pi(\rho+\epsilon)\)), which is smaller than \(\alpha t_*\),
and the large-row diagonal differs from \(1/2\) by at most \(4\rho\).

\subsection{Geometry of stationary rows}

Assume stationarity, at least two distinct lines, and positive loss.
Merge equal rays. Work modulo \(\pi\). On intervals shorter than \(\pi\)
centered at \(c\), plot \(q(t)/\cos(t-c)\) against \(\tan(t-c)\).
Sinusoids become affine, and the jumps have their original signs. Thus
the plot is convex between consecutive row lines (a gap), concave
between teacher lines. If \(\int qv=0\) on an interval, either \(q=0\)
there or there are at least two sign alternations. A centered cosine
rules out one sign and a sine vanishing between the signs rules out one
change. Hence a zero-moment gap either vanishes or has positive
endpoints with an interior teacher line.

Use sectors \(\mathcal B=[\alpha-\pi,0]\), \(\mathcal A=(0,\alpha)\),
assigning all teacher lines to the closed sector. At \(\alpha=\pi\) the
closed sector consists of just the teacher line. On the displayed lift
of \(\mathcal B\) both teacher projections on \(v(t)\) are nonnegative,
so

\[q(t)\le D\cdot v(t). \tag{B.2}\]

If \(D=0\), both lifts of every row line have zero force, hence all gaps
have zero moment. One vanishing gap propagates by continuity and yields
zero loss since \(2R(v)=q+D\cdot v\). Otherwise two gaps would need
distinct interior teacher lines, forcing a row line in \(\mathcal B\),
impossible by (B.2). Thus \(D\ne0\), and opposite rows cannot coexist.

Mark the lifted lines \(+\) when occupied on that lift and \(-\)
otherwise. The respective forces are \(0,D/2\). Marks reverse after
\(\pi\), so the number of changes (switches) per period is odd. Equal
marks give equal forces and zero moment. On a switch of length \(g\)
start at the occupied end and choose coordinates \(U,V\) with \(U\) that
ray and \(V\) pointing into the gap. Then \(D=(2/\pi)\int_0^g qv\) in
these coordinates. Either endpoint works by reversing and negating the
traversal, since \(-u(g-t)\) has derivative \(v(g-t)\) in the local
frame. Put \(s=\sin g,c=\cos g,\Delta=g^2-s^2\), and

\[(A,B,L,J)=\pi(s^2,g-sc,gs,s-gc)/\Delta,\qquad d=D\cdot U,\quad p=D\cdot V.\]

The endpoint inequalities are

\[q(0)\ge Ad+Bp,\qquad q(g)\ge-Ld-Jp. \tag{B.3}\]

Indeed subtract the sinusoid \(v^\top M^{-1}D\) with
\(\pi M=2\int_0^g vv^\top=\left(\begin{smallmatrix}g-sc&-s^2\\-s^2&g+sc\end{smallmatrix}\right)\).
The remainder has zero moment and is still convex in the plot. This
gives (B.3) by inversion, with equality if the gap has no interior
teacher line.

All four coefficients are positive, \(B>1\) by the eigenvalues
\((g\pm s)/\pi\) of \(M\), \(L>s\), and \(J>|c|\). For \(g\le\pi/2\),
\(s-gc=\int_0^g t\sin t\,dt\ge2g^3/(3\pi)\) and \(\Delta\le g^4/3\) by
\(\sin g\ge g-g^3/6\). Hence \(J\ge2/g>1\). For larger \(g\),
\(\Delta(J+c)=\pi s-c(g(\pi-g)+s^2)>0\).

At a row between two switches with \(q(0)\le |p|\), first choose the
side with \(p\ge0\). Then \(Ad\le -(B-1)p\) by (B.3), so \(d<0\) since
\(D\ne0\). On either side the far value exceeds \(|cp-sd|\). For
\(p\le0\) this follows directly from \(L>s,J>|c|\). For \(p>0\) use
\(-Ad\ge(B-1)p\) in (B.3) and the two positive expressions obtained by
expansion

\[\begin{aligned}
(L-s)(B-1)-A(J+c)&=s((\pi-g)^2-s^2)/\Delta,\\
(L+s)(B-1)-A(J-c)&=s(2\pi(\pi-g)-(\pi-g)^2+s^2)/\Delta .
\end{aligned}\]

In particular negative values force two switches and positive neighbors.
A row in \(\mathcal B\) between two switches cannot have another row in
that sector. Otherwise at least one of its neighbors is in the sector,
where (B.2) gives \(q\le |D\cdot v|\) on either lift.

Within one sector a nonswitch gap vanishes. In a consecutive triple
there, such a gap forces the third value negative by the downward slope
jump at the middle (strictly inside the sector), violating the
positive-neighbor conclusion. Hence the triple alternates. Its outer
marks agree, so the concave plot on their interval has negative outer
and positive middle values by the moment test applied to \(-q\) and the
single downward corner. Overlapping triples are impossible. There are at
most three lines in \(\mathcal A\), at most two in \(\mathcal B\), and a
switching pair within \(\mathcal B\) has nonswitching outside edges.

Suppose there are at least three switches.

\begin{itemize}
\tightlist
\item
  For three lines in \(\mathcal A\) and any in \(\mathcal B\),
  negativity at both outer lines forces both outside edges to switch,
  giving four switches with no possible fifth because the outside edges
  of a switching pair in \(\mathcal B\) cannot switch. This violates odd
  parity. If \(\mathcal B\) is empty, start at the middle occupied ray
  \(U\). Its positive value and (B.3) with equality on the side
  \(p\le0\) imply \(D\cdot U>0\). The gap opposite \(U\) has negative
  endpoints and convex plot, so \(q<0\). On a lift starting at \(U\) the
  opposite gap has marks \(-,+\), so its switch integral for \(D\) uses
  \(-v(t)\) whose projection on \(U\) is positive, a contradiction.
\item
  With at most two lines in \(\mathcal A\), a switching pair in
  \(\mathcal B\) allows at most two switches in total. With just one in
  \(\mathcal B\) there must be two in \(\mathcal A\) and all edges
  switch. Start at the occupied \(\mathcal B\) ray \(U\). Now
  \(D\cdot U<0\) and the other values are positive. Their gap is a
  sinusoid with positive endpoints, and the same opposite integral gives
  \(D\cdot U>0\).
\item
  With no \(\mathcal B\) lines and at most two \(\mathcal A\) lines
  there are too few edges. With a nonswitching \(\mathcal B\) pair,
  three switches require two further lines. This leaves
  \(a_1<a_2\le0<b_1<b_2\) with the \(a_i\) in \(\mathcal B\) bearing
  common mark \(\sigma=\pm1\) and all other edges switching. On their
  vanishing gap \(D\cdot v\ge0\) by (B.2), so
  \(D\cdot u(a_1)\le D\cdot u(a_2)\). For \(\sigma=1\) start forward at
  \(a_2\), for \(\sigma=-1\) backward at \(-u(a_1)\). In both cases
  \(p=D\cdot v(a_i)\ge0\), so (B.3) at the zero value gives
  \(D\cdot\sigma u(a_i)<0\), hence this holds at both by the ordering.
  The far-end comparison above on each outward switch (using
  \(q=0,d<0\)) gives positive values at both \(b_i\). Their gap is
  positive and its switch integral uses \(-\sigma v(t)\) with positive
  projection on \(\sigma u(a_2)\), impossible.
\end{itemize}

Thus there is one switch. Cutting there and choosing the occupied lift
puts all rays on \([0,h]\) in local angles, with both endpoints occupied
and \(h<\pi\). Write \(E=[h,\pi]\), \(n=v(t)\) and \(F_*(t)=f^*(n)\).
Every student projection is nonpositive on \(E\), so

\[q=2F_*-D\cdot n,\quad D=\frac2\pi\int_E qn,\quad
(I+M_E)D=\frac4\pi\int_E F_*n,\qquad M_E=\frac2\pi\int_E nn^\top. \tag{B.4}\]

Every inner gap has zero moment. If any vanishes all inner gaps vanish.
Then \(q\le0\) on \(E\) by the convex plot and zero endpoints, giving
\(|D|^2=(2/\pi)\int_E q(2F_*-q)\le0\), impossible. \textbf{Every
occupied value is positive and there are at most three rays}, since each
inner gap needs an interior teacher line.

\subsection{A curvature test with independent intervals}

We treat configurations where all teacher lines are strictly inside the
occupied arc. This covers three rays and also the antipodal nonparallel
case. A teacher is forward if its ray is inside, reversed if the
opposite ray is inside. Both forward would give \(D=0\) by (B.4). Both
reversed would give \(D=2(I+M_E)^{-1}M_E T\) for teacher sum \(T\). The
central normal \(n_0=v((h+\pi)/2)\) is an eigenvector of \(M_E\) with
eigenvalue \((\pi-h+\sin h)/\pi<1\) by integration. Since
\(T\cdot n_0>0\) this gives \(D\cdot n_0<T\cdot n_0\), whereas every
student projects strictly negatively. Thus exactly one teacher is
reversed.

Order the \(N\) distinct rays by angles \(\theta_1<\cdots<\theta_N\) in
a fixed frame. In this paragraph the endpoints can move near their
initial values \(0,h\). On gap \(j\) the even residual is

\[q_j(t)=\sum_{\rm teachers}|v_k\cdot v(t)|-c_j\cdot v(t),\qquad
c_j=\sum_{i>j}w_i-\sum_{i\le j}w_i,\]

where \(v_k\) denotes the teacher vector. On
\(E=[\theta_N,\theta_1+\pi]\) use \(q_E=2F_*-D\cdot v\). Treat all
\(c_j,D\) as independent variables \(C\) and the endpoints as
independent variables \(\theta\). Define

\[\Phi(C,\theta)=\frac{|D|^2}{8}+\frac1{4\pi}\left(\sum_j\int_{\theta_j}^{\theta_{j+1}}q_j^2+\int_E q_E^2\right). \tag{B.5}\]

On actual weights this equals the loss by pairing antipodes. The two
residuals at \(\pm v\) are \((q\pm D\cdot v)/2\), and
\(\int_0^\pi vv^\top=\pi I/2\). The affine map from the \(N\) Cartesian
rows to \(C\) is invertible, since their sum is \(T-D\) and the \(c_j\)
recover the partial sums.

At a stationary configuration \(\Phi_C=0\) by the inner moments and
(B.4). Also \(4\pi\Phi_{\theta_i}=q_{\rm left}^2-q_{\rm right}^2\) at
the moving boundary, evaluating the exterior at \(\theta_1+\pi\) for the
first left value. Hence \(\Phi_\theta=0\) by continuity. The \(CC\)
Hessian block is positive definite since a nonzero sinusoid has positive
square integral on any open gap, and the \(D\) term controls \(D\). The
\(\theta\theta\) block is diagonal with entries
\(r_i q(\theta_i)/\pi>0\) by the slope jump \(-2r_i\). All functions
here are smooth locally because no endpoint crosses a teacher line.

It follows that \textbf{negative curvature of
\(\Psi(\theta)=\min_C\Phi(C,\theta)\) implies negative curvature of the
actual loss}. In detail the Hessian of \(\Psi\) is the Schur complement
of the \(CC\) block by implicit differentiation. A negative direction
gives one for the full Hessian. Completing the square in the positive
\(\theta\theta\) block then gives a negative direction for its Schur
complement too. The latter is exactly the Hessian of the actual loss in
\(C\) coordinates, since the actual row angles always give
\(\Phi_\theta=0\) by continuity and are the unique nearby solution for
fixed \(C\). This last step is essential because the independently
optimized pieces need not meet away from stationarity.

For use in \(\Psi\), a unit teacher line with distances \(x,y\) to the
left and right ends of an inner gap of length \(g=x+y\) contributes the
following optimized endpoint values, by linearity of the zero-moment
fit,

\[e(x,y)=\frac{2(g y\sin x-\sin g\,x\sin y)}{g^2-\sin^2g},\qquad e(y,x). \tag{B.6}\]

Indeed the functional \(g f(0)+\sin g\,f(g)-2\int_0^g f(t)\cos t\,dt\)
annihilates sinusoids and equals \(2y\sin x\) for \(|\sin(t-x)|\), by
integrating the correction \(2\sin(x-t)\) on \([0,x]\). Thus the
optimized endpoints \(l,r\) obey \(gl+\sin(g)r=2y\sin x\) and, by
reflection, \(gr+\sin(g)l=2x\sin y\). Both cosine tests vanish for the
optimized gap by its two moments. For \(x,y>0\) the two values are
positive by the convex plot, and in particular \(g e(x,y)\le 2y\sin x\).

If the reversed teacher has unit mass and its line is at distances
\(z,y\) from the extremes, \(h=z+y\), write \(S=\sin h\), \(k=2\pi-h\).
The optimized exterior values at the right and left extremes
respectively are

\[E(z,y)=\frac{2\pi(k\sin y-S\sin z)}{k^2-S^2},\qquad E(y,z). \tag{B.7}\]

Indeed \(q_E\) is sinusoidal. Its endpoint equations from the same
functional and (B.4) are \(kR+SL=2\pi\sin y\), \(kL+SR=2\pi\sin z\),
since \(2\int_E q_E v=\pi D\) and \(D\cdot v=2F_*-q_E\). These equations
concern the independently fitted exterior and use only its own
minimizing equation. For each inner gap sum (B.6) over its interior
teacher lines with coefficients \(1\) or \(\rho\) as appropriate.
Teachers outside the gap contribute only sinusoids and fit exactly.
Multiply (B.7) by the reversed mass alone because the forward teacher is
inactive on \(E\).

\subsection{Three rays have negative curvature}

Reflect if needed so the reversed teacher line is in the right gap.
Normalize all masses by the reversed mass and \(\Phi,\Psi\) by its
square. This preserves the curvature sign. Let \(a,y\) be its distances
from the middle and right rays, \(b=a+y\), and \(z\) its distance from
the left ray. Thus \(b<h=z+y<\pi\). Continuity gives

\[e(y,a)=E(z,y)>0.\]

We have \(y<h/2\). Otherwise \(\sin y\ge\sin z\), whence
\(E(z,y)\ge2\pi\sin y/(k+S)>\sin y\), contradicting
\(e(y,a)\le2(1-y/b)\sin y\).

Move the right endpoint alone, increasing \(y\) with \(a,z\) fixed. At
this matching point the derivative of \(E(z,y)/\sin y\) is positive. Its
numerator \(k-S\sin z/\sin y\) after removing \(2\pi\) is positive with
derivative \(-1+\sin^2 z/\sin^2 y>0\), and the denominator has
derivative \(-2(k+S\cos h)<0\). We prove just below that

\[\partial_y\big(e(y,a)/\sin y\big)<0. \tag{B.8}\]

Consequently the inner value has strictly smaller derivative than the
exterior one at equality. Differentiating
\(4\pi\Psi_{\theta_N}=q_{\rm left}^2-q_{\rm right}^2\) gives
\(\Psi_{\theta_N\theta_N}=q(\theta_N)(\partial_y e-\partial_y E)/(2\pi)<0\)
since the common value is positive. Section B.4 transfers this to the
actual loss.

\paragraph{Exact check of (B.8)}

Put \(f=y/b\), \(d=1-f\). Two rectangles can be discarded,

\[\{b\ge2,\ f\ge49/100\},\qquad \{b\ge3/2,\ f\ge3/4\}.\]

There \(49/50\le y<\pi/2\), so \(\sin y>4/5\) by \(y_0-y_0^3/6>4/5\) at
\(y_0=49/50\). Then \(E(z,y)/\sin y\ge 2\pi(k-5/4)/k^2\). This bound
decreases for \(k\ge\pi\). At \(k=2\pi-2,2\pi-3/2\) respectively it
exceeds \(51/50,1/2\) by the rational bounds below, contradicting the
inner upper bound \(2(1-f)\).

Use continuous extensions and write

\[s(t)=\sin t/t,\quad j(t)=(s(t)-\cos t)/t^2,\quad
U(t)=(t-\sin t\cos t)/t^3,\quad D_0(t)=(t^2-\sin^2 t)/t^4.\]

For \(n=ba\sin y-y\sin a\sin b\) one has

\[\begin{aligned}
N_0&=n/(a^2 y b^2)=f^2 j(y)+d^2D_0(a)\cos y+df U(a)s(y),\\
P_0&=(n'\sin y-n\cos y)/(a^2y^2 b)
=dU(a)s(y)^2+f s(a)^2 U(y).
\end{aligned}\]

Indeed expand \(\sin b\) by addition. The second numerator is
\((a-\sin a\cos a)\sin^2 y+\sin^2a(y-\sin y\cos y)\) with the derivative
at fixed \(a\). Differentiating \(2n/((b^2-\sin^2 b)\sin y)\) using
\((b^2-\sin^2b)'=2b^3 U(b)\) now reduces (B.8) to

\[2U(b)N_0 s(y)-P_0D_0(b)>0.\]

\paragraph{Rational verification}

Here are the full enclosure rules for (B.8) and Section B.2. They
specify the finite computation reproduced by \texttt{triple} and
\texttt{unequal\_constants} in sim/angle\_certify.py.

Use closed intervals of integers divided by \(M=10^{48}\). Round each
operation outward. For products take the minimum and maximum of the four
endpoint products and divide by \(M\) with floor and ceiling. For
reciprocals of positive intervals divide \(M^2\) by the integer
endpoints in reverse order with floor and ceiling. Use repeated
multiplication for powers.

Use \(3.141592653589793238<\pi<3.141592653589793239\). Indeed the
tangent addition formula gives \(\pi=16\arctan(1/5)-4\arctan(1/239)\)
since the quarter expression has tangent one and lies in \((0,\pi/2)\).
Substituting

\[a_n=\sum_{i=0}^{15}\frac{(-1)^i}{(2i+1)n^{2i+1}},\qquad
a_n<\arctan(1/n)<a_n+\frac{1}{33n^{33}}\]

gives the stated rational bounds.

For \(\cos t,s(t),C(t)=(1-s(t))/t^2,j(t)\) the coefficients of
\(t^{2i}\) are \((-1)^i\) times

\[1/(2i)!,\quad 1/(2i+1)!,\quad 1/(2i+3)!,\quad (2i+2)/(2i+3)!.\]

At an endpoint evaluate by Horner in \(t^2\) from \(i=32\) down to zero,
then add \([-1/M,1/M]\). The alternating tails on \([0,4]\) are bounded
by \(70\cdot4^{66}/66!<1/M\). Use the upper argument endpoint for the
lower bound and vice versa. For cosine use lower bound \(-1\) whenever
the upper endpoint reaches the lower bound for \(\pi\). All true
arguments lie in \([0,\pi]\). The other three functions decrease through
4 by

\[s'=-tj,\qquad j(t)=\int_0^1 r^2s(rt)\,dr,\qquad C(t)=\int_0^1 rj(rt)\,dr.\]

Indeed \(\sin t-t\cos t\) increases from zero through \(\pi\), then
decreases to a positive value at 4 since \(4-\pi<1\) and
\(4\cos(4-\pi)>2\). Compute \(\sin t=t s(t)\), \(U=C+s(t)s(t/2)^2/2\),
\(D_0=C(1+s)\).

For the two discarded regions, evaluation of \(2\pi(k-5/4)/k^2\) at the
indicated \(k\) gives lower bounds \(51/50\) and \(1/2\), strictly. For
Section B.2 the interval for \(H(t)-2/\pi\) is positive at \(1.15\) and
negative at \(1.16\). On \([1.15,1.16]\) evaluate \(N\) in its first
expanded form and \(M_{\rm cross}=(\pi/2)t\sin t-\sin t+t\cos t\) for
the cross term of Section B.2. The quotient \(M_{\rm cross}/N\) lies in
\((.320,.350)\) and substitution in the determinant formula with
\(-H'=1/\sin^2t-1/k^2\) gives \((.0072,.0091)\) as an enclosing
interval.

For (B.8) start with \([0,\pi_{\rm upper}]\times[0,1]\) in \((b,f)\).
The following algorithm accepts the domain after \textbf{1269} box
visits including subdivisions. Here constants in box tests denote exact
rationals, and expressions use the preceding interval rules.

{\footnotesize
\begin{verbatim}
visit(b,f):
    if lower(b)>=2 and lower(f)>=49/100: return
    if lower(b)>=3/2 and lower(f)>=3/4: return
    d=1-f, a=b*d, y=b*f
    N=f*f*j(y)+d*d*D0(a)*cos(y)+d*f*U(a)*s(y)
    P=d*U(a)*s(y)*s(y)+f*s(a)*s(a)*U(y)
    if lower(2*U(b)*N*s(y)-P*D0(b))>0: return
    choose the coordinate maximizing floor(M*width/initial_width), ties to b
    split it at the floor of its integer midpoint, retaining the cut on both sides
    require a strictly interior cut and visit both children
\end{verbatim}
}

The two closed children cover their parent. Thus the strict sign holds
at every required point, including arbitrarily near a vanishing gap or a
vanishing fraction.

\paragraph{Conclusion for distinct lines}

Consider positive loss at a stationary point. On a single student line,
\(q\) there equals \(|\sin t|+\rho|\sin(t-\alpha)|>0\), including when
the line coincides with one teacher line. There can be one occupied ray
or both opposite rays. For two distinct student lines Section B.3
instead gives \(q>0\) at \textbf{each} occupied ray and excludes
opposite pairs. Thus with one or two rays and \(m\ge3\) some ray
contains two rows, say \(i,j\), whatever the distribution. Take
\(h_i=v(t)\), \(h_j=-v(t)\), and all other variations zero. The gates
coincide, and (B.1) gives

\[-\frac{q(t)}{\pi}\left(\frac1{r_i}+\frac1{r_j}\right)<0.\]

In general this direction has zero curvature for \(q=0\) and positive
curvature for \(q<0\). The preceding sign proof excludes both cases
here. Three rays have negative curvature after merging by Sections
B.4--5, and the proportional lift in Section B.1 gives that same
negative value at every split. Together with the zero-row argument this
proves B, including non-strict local minima.

\subsection{Antipodal teachers}

\paragraph{Excluding other minima}

Assume stationarity. For nonparallel rows the single teacher line must
be strictly inside by Section B.3, and there are two rays after merging.
With forward and reversed masses \(P,Q\), let the line be at \(x=H+c\),
\(H=h/2\), and \(y=H-c\). From (B.6),(B.7) the inner and exterior
right-minus-left differences are respectively

\[(P+Q)\frac{2(2c\sin H\cos c-h\cos H\sin c)}{h-\sin h},
\qquad -Q\frac{4\pi\cos H\sin c}{2\pi-h-\sin h}.\]

For \(c>0\) the first is positive since \(\tan c/c<\tan H/H\) by
differentiation, and the second negative. Both are odd. Their respective
slopes at zero are

\[\frac{4(P+Q)(\sin H-H\cos H)}{h-\sin h}>0,\qquad
-\frac{4\pi Q\cos H}{2\pi-h-\sin h}<0.\]

Endpoint matching therefore forces \(c=0\). A common increase of both
endpoint angles decreases \(c\) at unit speed with \(h\) fixed. The
derivative of \(4\pi\Psi\) along this motion is the inner right square
minus left square, less the analogous exterior difference. Writing
\(s_1,s_2\) for the two slopes, at \(c=0\) the second derivative of
\(4\pi\Psi\) in the motion parameter is \(-2q(0)(s_1-s_2)\), hence
strictly negative. Section B.4 proves negative curvature.

The nonparallel stationary set is parametrized by \(0<h<\pi\) satisfying

\[\frac QP=\frac{h(2\pi-h+\sin h)}{2\pi(h+\sin h)-h(2\pi-h+\sin h)},\qquad
r_L=r_R=\frac{(P+Q)\sin H}{h+\sin h}.\]

Equate \((P+Q)h\sin H/(h+\sin h)\) and \(2\pi Q\sin H/(2\pi-h+\sin h)\),
then evaluate the actual endpoint values to obtain the masses.
Conversely matching endpoint values matches each fitted piece since
differences are sinusoids on intervals shorter than \(\pi\). The two
moments then give equal occupied forces whose sum vanishes by the force
sum identity. The denominator equals \(h^2+(2\pi-h)\sin h>0\) and the
ratio exceeds one because numerator minus denominator is
\(2(\pi-h)(h-\sin h)>0\), so only the weaker ray can be forward.
Splittings and permutations are allowed.

For collinear rows put \(P(t)=K(t)+\rho K(\pi-t)\) for \(0\le t\le\pi\).
Each occupied ray has mass \(P(t)\) and requires \(P'(t)=0\), since
opposite rows give zero force there. Here

\[\pi P'(t)=((1+\rho)t-\pi)\sin t.\]

The interior root is a strict angular minimum of the correlation. For a
single occupied ray of mass \(r\), the loss is a constant plus
\(r^2/4-rP(t)/2\), hence this interior root has negative curvature. Two
opposite interior roots are possible only at \(\rho=1,t=\pi/2\). Then
both ray masses are \(2/\pi\) and \(q=2\), so a single unit transverse
variation gives \(1/2-2/(\pi r_i)\le-1/2\) by (B.1). Both teacher rays
occupied gives a global minimum. At width one the origin admits descent
along \(e\), and the endpoint maxima of \(P\) are strict and their
values are \(1,\rho\), giving exactly the width-one conclusions.

\paragraph{The cubic test for a single teacher ray}

Rescale by the occupied teacher mass and rotate to make the teacher
\(S_e+\beta S_{-e}\). Scaling all weights and teachers scales the loss
by the squared factor. At the single-ray stationary split \(w_i=p_i e\),
(B.1) is \(\tfrac12|\sum h_i|^2\). First hold the vector sum at \(e\)
and write perturbed rows as \(p_i(1,\epsilon z_i)\) with the normalized
\(z\) of the statement, allowing the positive \(p_i\) also to vary with
sum one. For \(\epsilon>0\) the student change \(g\) from \(S_e\) is
even by the sum constraint. On \(x_1\ge0\) it equals
\(|x_2|\sum_i p_i(-\operatorname{sgn}(x_2)\epsilon z_i-x_1/|x_2|)_+\) by
the ReLU identity. Thus the loss change is
\(\tfrac12\mathbb E[g^2-\beta |x_1|g]\). Substituting
\(x_1/|x_2|=\epsilon t\) on the two right quadrants gives exactly

\[\frac{\epsilon^3}{\pi}\sum_\pm\int_0^1
\frac{G_\pm(t)^2-\beta tG_\pm(t)}{(1+\epsilon^2t^2)^2}\,dt. \tag{B.9}\]

Replacing the denominator by one costs \(O(\epsilon^5)\) uniformly
because \(0\le G_\pm\le1\). The quotient defining \(\Theta\) is
continuous on a nonempty compact set with positive denominator
\(\sum p_i|z_i|^3/6\). A negative leading coefficient proves descent.

For \(\beta<\Theta(p)\) the leading coefficient stays uniformly positive
for nearby normalized masses and all admissible \(z\) by compactness,
taking subsequences otherwise. To allow arbitrary nearby rows, subtract
their total error \(\delta=\sum w_i-e\) equally from all rows. The
corrected configuration has sum \(e\), positive first coordinates and
the above form with \(\epsilon\) the maximum absolute slope, possibly
zero. Its gradient is \(O(\epsilon^2)\) uniformly. Indeed its residual
is \(\beta S_{-e}-g\). Each gate sees \(S_{-e}\) only in an angular
strip of width \(O(\epsilon)\) near the vertical, where
\(S_{-e}=O(\epsilon)\) on the circle. The same support and size bounds
hold for \(g\). Along the direction adding \(\delta/m\) to every row the
Hessian is at least \(|\delta|^2/4\) nearby by continuity and its value
at the original split. Taylor's inequality thus bounds the change from
the original split below by

\[c\epsilon^3-C\epsilon^2|\delta|+|\delta|^2/8\ \ge\ c\epsilon^3-2C^2\epsilon^4\]

for some \(c>0\). This proves genuine local minimality.

Suppose \(\beta=\Theta(p)\) and fix a minimizing \(z\). Keep the
products \(p_i z_i\) fixed while varying the masses. Normalization of
\(\max |z_i|\) is immaterial by cubic homogeneity, using the integrals
to infinity. Let the positive and negative velocity groups have total
masses \(a,b>0\), holding the masses of zero-velocity entries fixed.
Vary \(a,b\) with fixed sum, scaling masses proportionally within each
group. In the positive group each summand becomes
\((p_i z_i-\lambda p_i t)_+\) for the common mass multiplier
\(\lambda\), and likewise with the sign reversed for the negative group.
Thus each \(G\) is horizontally rescaled, so the signed leading integral
takes the form

\[F(a,b)=C_1/a+C_2/b-B_1/a^2-B_2/b^2\]

with all constants positive. At the original point \(F=0\). A nonzero
constrained derivative gives nearby negative values. Otherwise
\(F_a=F_b=\mu\), and \((a+b)\mu=aF_a+bF_b=C_1/a+C_2/b>0\). Thus
\(2B_1>C_1a\) and \(2B_2>C_2b\), giving \(F_{aa}=2(C_1a-3B_1)/a^4<0\)
and likewise \(F_{bb}<0\), with \(F_{ab}=0\). Again there are
arbitrarily close negative values. Varying the masses at constant loss
first and then using (B.9) gives descent arbitrarily close to the
original split. Radial changes give ascent in all saddle cases.

Finally \(\Theta(p)\ge2\min p_i\) by keeping just the diagonal squares
in \(G_\pm^2\) and integrating. For two smallest masses \(p,q\) take the
only nonzero velocities proportional to \(1/p,-1/q\). This gives

\[\Theta(p_1,\ldots,p_m)\le\frac{2(1/p+1/q)}{1/p^2+1/q^2}\le p+q\le 2/m.\]

The middle bound uses \(2pq\le p^2+q^2\). At width two the first bound
here is exact by centering. Equal masses attain \(2/m\) for every
\(m\ge2\). Conversely equality requires \(p=q\) and \(p+q=2/m\), hence
all masses equal. In particular \(\beta\ge1\) always gives a saddle.
Thus spurious minima exist precisely for \(\rho<2/m\). At \(\rho=2/m\)
every stationary split on just one teacher ray is a saddle.

\subsection{Higher dimensions}

\textbf{Span lemma.} For rotationally invariant inputs with the
specified normalization in dimension \(d\ge2\), any teacher \(f^*\) that
is a finite sum of ReLU units, and any width, every nonzero student row
at a local minimum belongs to the linear span of the teachers.

This is contained in Proposition 8 of \cite{skip}.
Here is a short proof for output weights 1. It concerns local minima,
not all stationary points.

Take a unit normal to the teacher span and write the Gaussian input as
\((Y,X)\) with \(X\) along that normal. Write the student rows as
\((v_i,z_i)\). Let

\[H(y,s)=\tfrac12\left(f^*(y)-\sum_i(v_i\cdot y+z_i s)_+\right)^2,\qquad
U(b,a)=\mathbb E H(Y,b\cdot Y+aX),\quad a>0.\]

This varies the rows to \((v_i+z_i b,az_i)\). A local minimum in the
weights gives a local minimum of \(U\) at \((0,1)\), including at zero
or coincident rows.

Set \(Y=r\omega\), \(X=rt\). The volume element contributes \(r^{d-1}\),
and homogeneity adds \(r^2\). Integrating \(r\) against
\(\exp(-r^2(1+t^2)/2)\) gives a constant times \((1+t^2)^{-(d+2)/2}\).
Changing from \(t\) to \(s=b\cdot\omega+at\) therefore gives

\[U(b,a)=c_d\int_{S^{d-2}}\int_{\mathbb R}
 H(\omega,s)K(a,s-b\cdot\omega)\,ds\,d\omega,\quad
 K(a,u)=\frac{a^{d+1}}{(a^2+u^2)^{(d+2)/2}} .\]

On compact parameter sets with \(a>0\), the kernel and its first two
derivatives are \(O((1+|s|)^{-d-2})\) at infinity, while \(H=O(1+s^2)\).
Differentiating the kernel is legitimate even at student degeneracies.
With \(u=s-b\cdot\omega\) direct differentiation gives

\[K_{aa}+K_{uu}=(d/a)K_a,\qquad
\Delta_b U+U_{aa}-(d/a)U_a=0\]

since \(|\omega|=1\). The strong minimum principle on a small ball about
\((0,1)\) forces constancy there. Moreover \(a\mapsto U(0,a)\) is real
analytic for \(a>0\). Around each \(a_0>0\) expand the denominator by
the binomial series in \((a^2-a_0^2)/(a_0^2+s^2)\), uniformly bounded in
absolute value by a number below one for \(a\) close enough. The same
integrable majorant permits termwise integration. Thus \(U(0,a)\) is
constant for all positive \(a\).

But dominated convergence after division by \(a^2\) gives

\[\lim_{a\to\infty} U(0,a)/a^2
=\tfrac12\mathbb E\left(\sum_i(z_iX)_+\right)^2 ,\]

strictly positive if any \(z_i\ne0\). The bound for \(a\ge1\) is a
constant times \(|Y|^2+X^2\). This contradiction shows that every
\(z_i\) is zero. \(\square\) Restriction to any two-plane containing the
teachers gives exactly the planar loss by Gaussian reduction. Hence the
planar classification is necessary for every local minimum, and every
listed zero-loss configuration remains global. In particular B holds for
\(m\ge3\) and \(0<\alpha<\pi\). Section B.2 proves the
higher-dimensional assertion of A directly.

For C, width one follows by rotation around the teacher axis. At greater
width, planar descent still gives descent. It remains to show
sufficiency when \(\beta<\Theta(p)\). Use independent standard Gaussians
\(X\in\mathbb R\), \(Y\in\mathbb R^{d-1}\), with density \(\phi\) for
\(X\). For corrected rows of sum \(e\) write

\[w_i=p_i(1,\epsilon Z_i),\qquad \sum p_i Z_i=0,\qquad \max_i |Z_i|=1\]

when \(\epsilon>0\). As in Section B.6 allow nearby masses. Put
\(G_Y(t)=\sum p_i(-Z_i\cdot Y-t)_+\). The change \(g\) of the student
output is even under simultaneous negation, and at \(X=\epsilon t\ge0\)
is \(\epsilon G_Y(t)\). Pairing the two half-spaces gives the exact
fixed-sum loss change

\[\epsilon^3\mathbb E_Y\int_0^\infty \phi(\epsilon t)
\big(G_Y(t)^2-\beta t G_Y(t)\big)\,dt.\]

Replacing \(\phi(\epsilon t)\) by \(\phi(0)\) costs \(O(\epsilon^5)\)
uniformly since \(G_Y\le |Y|\), its support lies in \([0,|Y|]\), and
\(\mathbb E|Y|^5<\infty\). Average \(Y\) with \(-Y\). By the scalar test
and cubic homogeneity the resulting leading coefficient is bounded below
by

\[\frac{\phi(0)\eta}{2}\,\mathbb E \max_i |Z_i\cdot Y|^3
\ \ge\ \frac{\phi(0)\eta}{2}\,\mathbb E |X|^3>0,\]

where \(\eta\) is a uniform positive lower bound for the signed sum of
the two scalar integrals at normalized velocities and nearby masses. The
last inequality uses an index with \(|Z_i|=1\).

The full gradient at corrected rows is \(O(\epsilon^2)\). On a student
gate the residual terms are bounded by \((1+\beta)\epsilon |Y|\) and
supported on \(|X|\le\epsilon |Y|\), so integrating against \(|(X,Y)|\)
costs \(O(\epsilon^2\mathbb E|Y|^3)\). At the split the Hessian is again
\(\tfrac12|\sum h_i|^2\) by the gate contribution and the cubic kernel
remainder at parallelism and antiparallelism. Continuity and the common
correction \(\delta/m\) now give exactly the lower bound of Section B.6.
This proves sufficiency for arbitrary nearby rows.

%% file: appC.tex
\section{Proof of Theorem~\ref{thm:three}: three teachers}
\subsection*{Statements}

Write \(u(t)=(\cos t,\sin t)\) and \(v(t)=u'(t)\). Let the input in
\(\mathbb R^d\), \(d\ge2\), be rotation invariant with
\(\mathbb E|x|^2=d\). Put \(\sigma(y)=\max(y,0)\) and

\[f_T(x)=\sum_{y\in T}\sigma(y\cdot x),\qquad
 f_W(x)=\sum_{i=1}^m\sigma(w_i\cdot x),\qquad
 L(W)=\tfrac12\mathbb E(f_T-f_W)^2 .\]

Teachers are a list, so multiplicities count. Embed the displayed plane
isometrically in the input space. All angles below are in radians.

\textbf{Theorem.} Put \(A=2\pi/3\). For every \(0<a<A\) and
\(T=(u(-a),u(0),u(a))\) the following hold.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Stationarity.} There is a smooth branch of width-three
  critical points \(W=(s u(b),s u(-b),r u(\pi))\) with
  \(0<b<\min(a,\pi-a,\pi/2)\), \(s>0\), \(0<r<1\), and
  \(s\sin b>\sin a\). Its loss is positive. As \(a\downarrow0\),
  \(b/a\to4/5\), \(s\to3/2\), and \(r\sim 58a^3/(375\pi)\). At \(a=A\)
  the branch extends from the left to \(b=\pi/3\), \(s=r=1\), an exact
  fit.
\item
  \textbf{Stability.} The Cartesian Hessian at width three is positive
  definite. The point is a strict spurious local minimum.
\item
  \textbf{All widths.} Distribute the third length in any positive
  proportions among \(m-2\) rows on its ray. For every \(m\ge3\) this
  gives a spurious local minimum with the same loss. For \(m>3\) the
  Hessian kernel consists precisely of the \(m-3\) radial
  redistributions with fixed sum. Locally these redistributions give the
  entire set of points of equal minimum value.
\item
  \textbf{Dimension.} The same statements hold in every \(d\ge3\),
  including strictness at width three and the precise kernel after
  splitting.
\item
  \textbf{Openness.} For each fixed \(a,d\) there is a single open
  neighbourhood of the teacher triple in \((\mathbb R^d)^3\) on which
  the strict width-three minimum continues as a \(C^1\) function of the
  teachers. Every positive split of its continued third row has the
  properties in assertion 3 simultaneously for every \(m\ge3\). The
  teachers can vary in length and direction, including out of the plane.
\item
  \textbf{More teachers.} For each \(k>3\) there are open sets of \(k\)
  distinct teacher directions with positive lengths inside any
  prescribed open cone of positive aperture, giving spurious local
  minima for every \(m\ge k\). The examples allow the additional
  teachers to be arbitrarily short. For each fixed \(k,d\) and cone, a
  single open set of teacher vectors works for all those widths. Each
  split has its own neighbourhood of local minimality in student space.
\end{enumerate}

Here spurious means that the loss is above the global minimum. In every
assertion about spurious minima the global minimum is zero, since there
are at least as many student rows as teachers. One can copy the teachers
and use zero rows or positive splits.

\subsection{Kernel, force and curvature}

Expectations of degree-two positively homogeneous integrands agree with
those for a standard Gaussian. Indeed angular averaging leaves the
second radial moment as the only distributional factor. For integrands
depending only on the projection to a plane, the projected Gaussian has
second radial moment two. Thus the expectation is \(1/\pi\) times the
unit-circle integral. These observations also handle an atom at zero.

For two nonzero vectors \(w,y\) let \(g\in[0,\pi]\) be their angle and
\(e=w/|w|\). Integration in their plane gives

\[2\pi\,\mathbb E[\mathbf1_{w\cdot x>0}x\,\sigma(y\cdot x)]
 = |y|\sin g\,e+(\pi-g)y,\qquad
 \mathbb E[\sigma(w\cdot x)\sigma(y\cdot x)]=\frac{|w||y|}{2}K(g),\]

\[K(g)=\frac{\sin g+(\pi-g)\cos g}{\pi}.\]

For the first identity take \(e=u(0)\) and \(y=|y|u(g)\) and integrate
\(2|y|\cos(t-g)u(t)\) from \(g-\pi/2\) to \(\pi/2\). Orthogonal
components vanish by symmetry. Dotting with \(w\) gives the second
identity.

The kernel is jointly \(C^2\) away from zero vectors, including parallel
and antiparallel pairs. Near parallelism subtract the smooth dot-product
term \(w\cdot y/2\). Near antiparallelism use the kernel itself. In both
cases the remaining angular numerator is
\(B(\delta)=\sin\delta-\delta\cos\delta\) with \(\delta\) the small
angle to the nearer line. If \(z=e\mp y/|y|\) is the corresponding
chord, \(\delta=2\arcsin(|z|/2)\). The numerator is \(|z|^3\) times a
smooth function of \(|z|^2\). The first two derivatives of \(|z|^3\)
extend continuously at zero. Expanding the loss into pairwise kernels
proves the claimed regularity also at all positive splits.

Write \(R_x=f_T(x)-f_W(x)\) and use the scaled force
\(F(e)=2\pi\mathbb E[R_x\mathbf1_{e\cdot x>0}x]\). Then
\(2\pi\nabla_i L=-F(e_i)\), \(e_i=w_i/r_i\), \(r_i=|w_i|\).
Differentiation under the expectation for the first derivative follows
by domination by a constant times \(|x|^2\). A nonzero gate vector has a
null switching hyperplane off the origin, and the integrand vanishes at
the origin. For coplanar data define

\[q(t)=\sum_{y\in T}|y\cdot v(t)|-\sum_j|w_j\cdot v(t)|.\]

With all rows nonzero and in the plane, decompose each variation into
its in-plane and perpendicular parts. The quadratic form of
\(2\pi\nabla^2 L\) is

\[2\pi\mathbb E\left(\sum_i\mathbf1_{w_i\cdot x>0}h_i\cdot x\right)^2
 -\sum_i\frac{q(t_i)}{r_i}\left(2(h_i\cdot v(t_i))^2+|h_i^\perp|^2\right).
 \tag{C.1}\]

The square comes from varying the residual. For the other term, freeze
the residual and differentiate the test gate via the first kernel
identity. For a single feature \(y\) and a tangent displacement \(\eta\)
of \(e\), put \(p=y/|y|-(\cos g)e\). The derivative dotted with \(\eta\)
is \(|y|(\sin g\,|\eta|^2+(p\cdot\eta)^2/\sin g)\) by differentiating
\(\cos g\). Indeed differentiating the first identity cancels the
components along \(e\), leaving
\(|y|(\sin g\,\eta+p(p\cdot\eta)/\sin g)\). Since \(|p|=\sin g\), the
derivative extends by zero at collinearity. The force is constant on
rays, and the gate derivative in row coordinates contributes a factor
\(1/r_i\). In the plane \(p=\pm\sin g\,v(t_i)\), giving (C.1) after
signed summation.

For later use the planar gate blocks of the square in (C.1) are

\[G_{ij}=(\pi-g_{ij})I_2+\sin g_{ij}
 \begin{pmatrix}
 \cos(t_i+t_j)&\sin(t_i+t_j)\\
 \sin(t_i+t_j)&-\cos(t_i+t_j)
 \end{pmatrix}.
 \tag{C.2}\]

Indeed integrate \(2u(t)u(t)^T\) over the intersection of the two active
semicircles, of length \(\pi-g_{ij}\) and midpoint \((t_i+t_j)/2\)
modulo \(\pi\). Each perpendicular coordinate has gate entries
\(\pi-g_{ij}\) by Gaussian independence. The perpendicular Gaussian
coordinates are centered, independent of the plane and mutually
independent, so every mixed gate block vanishes. The residual term in
(C.1) is already diagonal between these subspaces. Coincident gates give
\(\pi I_d\) and opposite gates give zero in the gate square.

\subsection{A scalar equation}

Work in \(0<b<\min(a,\pi-a,\pi/2)\). Set \(c=\cos b\),
\(D=s\sin b-\sin a\). Then \(q(\pi)=-2D\) and \(q(b)=(1-r)\sin b-2Dc\)
by adding the absolute sines. Reflection reduces stationarity to the two
components at \(b\) and the radial component at \(\pi\). The force
identity gives

\[\begin{aligned}
 F_x(u(b)) &= q(b)c+\pi-b+2(\pi-a)\cos a-2(\pi-b)sc+br,\\
 F_y(u(b)) &= q(b)\sin b-2bD,\\
 -F_x(u(\pi)) &= 2B(a)-2sB(b)-\pi r .
\end{aligned} \tag{C.3}\]

For example the two outside teachers at the first gate have coefficients
\(\pi-a+b,\pi-a-b\) multiplying their vectors. The two student
coefficients are \(\pi,\pi-2b\). At the last gate the teacher at zero
contributes nothing. Perpendicular forces vanish.

Use the entire functions, with removable values filled in,

\[U(x)=\frac{\sin x}{x},\qquad J(x)=\frac{U(x)-\cos x}{x^2},\qquad
 N(x)=\frac{1-U(x)}{x^2}.\]

Thus \(B(x)=x^3J(x)\) and \(U(0)=1\), \(J(0)=1/3\), \(N(0)=1/6\). Put
\(t=b/a\), abbreviate \(U=U(b)\), and define

\[P=1+Uc,\quad d_0=\frac{U}{2P},\qquad s_0=\frac{U(a)}{tU}+d_0 .\]

The vertical equation in (C.3) gives \(2D(b+\sin b\,c)=(1-r)\sin^2 b\).
Hence \(s=s_0-rd_0\). Substituting into the last equation gives the
following explicit elimination and remaining scalar equation.

\[\begin{aligned}
 R &=\frac{2(J(a)-t^3J(b)s_0)}{\pi-2b^3J(b)d_0},&
 r&=a^3R,& s&=s_0-rd_0,\\
 h&=2(1-r)d_0,& 2D&=bUh,& q(b)&=bh,\\
 E(a,t)&=bhc+\pi-b+2(\pi-a)\cos a-2(\pi-b)sc+br=0 .
\end{aligned} \tag{C.4}\]

Here \(R\) denotes a rescaled length. In the stated sector
\(0<d_0\le1/2\) and \(0<B(b)<1\) by \(B'(b)=b\sin b\), so the
denominator is positive. The formulas extend regularly to \(a=0\) at
positive \(t\). For \(a>0\), \(0<r<1\) implies \(h>0\), \(s>0\) and
\(2D>0\).

At any root in this sector with \(0<r<1\), \(q(\pi)<0\) proves positive
loss directly. Equality in mean square would imply equality on the
entire sphere by continuity and angular averaging, whereas \(q(\pi)\) is
the sum of residuals at \(v(\pi)\) and \(-v(\pi)\).

\subsection{Positive definiteness reduced to scalar inequalities}

All blocks below use the scale \(2\pi\) in (C.1). Define

\[H=h/s,\qquad V=4N(2b),\qquad
 p=bP=b+\sin b\,c,\qquad n=b^3V=b-\sin b\,c.\]

Reflection in the horizontal axis accompanied by exchange of rows 1 and
2 preserves the Hessian. In either parity take the first two variations
to be \((x,y)/\sqrt2\) and \(\pm(x,-y)/\sqrt2\). Take the last variation
to be \((z,0)\) in even parity and \((0,z)\) in odd parity. From (C.1)
and (C.2) the blocks are

\[\begin{pmatrix}
 2\big[\operatorname{diag}(l_1,l_2)-bH v(b)v(b)^T\big]&\sqrt2\,j\\
 \sqrt2\,j^T& L_3
 \end{pmatrix},\qquad
 \begin{array}{c|c|c|c}
 & (l_1,l_2)&j^T&L_3\\ \hline
 +&(\pi-n,p)&(n,-\sin^2 b)&\pi\\
 -&(n,\pi-p)&(-\sin^2 b,p)&\pi+4D/r
 \end{array} . \tag{C.5}\]

In fact \(G_{12}\) is diagonal with entries \(\pi-2b\pm\sin(2b)\), while
\(G_{13}\) has diagonal \(n,p\) and off-diagonal \(-\sin^2 b\). This
gives the table including the factors from the normalized pair. For this
reduction assume \(s,r,D>0\) in the open sector. The last pivot is
positive in both cases. For the odd inverse pivot use

\[Z=a^2R,\qquad T_0=\frac{Z}{\pi Z+2tUh}=\frac1{\pi+4D/r}.\]

The first expression cancels a factor \(a\) and extends to zero. Divide
the Schur complement by two. In even parity it equals
\(\left(\begin{smallmatrix}X&b^2 M\\b^2 M&bY\end{smallmatrix}\right)\)
with

\[X=\pi-n-b^3HU^2-n^2/\pi,\quad
 Y=P-Hc^2-b^3U^4/\pi,\quad
 M=HUc+nU^2/\pi .\]

In odd parity it equals
\(\left(\begin{smallmatrix}b^3 X&b^2 M\\b^2 M&Y\end{smallmatrix}\right)\)
with

\[X=V-HU^2-bU^4T_0,\quad
 Y=\pi-p-bHc^2-p^2T_0,\quad
 M=HUc+U^2pT_0 .\]

These follow by subtracting \(jj^T/L_3\) from the bracket in (C.5). The
two determinants of the half Schur complements are \(b(XY-b^3M^2)\) and
\(b^3(XY-bM^2)\) respectively. Since \(b>0\), the tests for positive
definiteness are

\[\begin{array}{ll}
 + : & X>0,\quad XY-b^3M^2>0,\\
 - : & X>0,\quad XY-bM^2>0 .
 \end{array} \tag{C.6}\]

For each perpendicular coordinate the block entries are
\(\pi-g_{ij}-\delta_{ij}q(t_i)/r_i\). The antisymmetric eigenvalue is
\(b(2-H)\), and the normalized symmetric pair and last row give

\[\begin{pmatrix}
 2(\pi-b)-bH & \sqrt2 b\\
 \sqrt2 b & \pi+2D/r
 \end{pmatrix}.\]

The last pivot is at least \(\pi\) for \(D\ge0\), so the subtraction
from the first diagonal entry in its Schur complement is at most
\(2b^2/\pi\). Sufficient tests are

\[2-H>0,\qquad 2(\pi-b)-bH-2b^2/\pi>0 . \tag{C.7}\]

\subsection{Existence and verification on the full interval}

\textbf{Finite interval lemma.} Write \(a_0=A-1/100\).

\begin{itemize}
\tightlist
\item
  On \([0,a_0]\) there is a partition into closed intervals with
  disjoint interiors. For each interval \(I\) there is a bracket
  \([l,u]\subset[0.48,0.84]\) with \(E(I,l)<0<E(I,u)\). Throughout
  \(I\times[l,u]\) one has \(E_t>0\), \(a+b<\pi\), \(2b<\pi\),
  \(R,s>0\), \(r<1\), and (C.6), (C.7).
\item
  On \([a_0,A]\) use \(t=1/2+(A-a)z\) with \(0.36\le z\le0.53\). The
  derivative of \(E(a,t)\) with respect to \(a\) at fixed \(z\) is
  positive on the lower face \(z=0.36\) and negative on the upper face
  \(z=0.53\). The corresponding derivative of \(r\) is positive
  throughout. Also \(E_t>0\), \(t<1\), \(2b<\pi\), \(R,s>0\) and (C.6),
  (C.7) hold throughout.
\item
  At every join, \(E_t>0\) on the hull of the two adjacent brackets at
  the join.
\end{itemize}

\paragraph{Why these checks suffice, including both endpoints}

At \(a=0\), (C.4) gives \(s=1/t+1/4\) and \(E=\pi(5/2-2/t)\). The unique
root is \(4/5\). At this root \(P=2\), \(d_0=1/4\), \(s=s_0=3/2\), and

\[R=\frac{2}{3\pi}\left(1-\left(\frac45\right)^3\frac32\right)
 =\frac{58}{375\pi}.\]

Also \(h=1/2\), \(H=1/3\), \(V=2/3\), \(p=n=Z=0\), \(T_0=0\) and both
values of \(M\) are \(1/3\). The even limiting \((X,Y)\) is
\((\pi,5/3)\) and the odd one is \((1/3,\pi)\). Thus the rescaled
determinant tests stay strict at the collapsed end. These are limits of
the rescaled expressions. The actual limiting student has a zero row and
gives an exact fit to three coincident teachers.

At \(a=A\), \(t=1/2\), the student vectors are exactly the negatives of
the three teacher vectors up to permutation. Their sum is zero, so
\(\sigma(y)-\sigma(-y)=y\) gives equality of the functions. Equivalently
\(s=r=1\) solves (C.3) by continuity, and the elimination remains
nonsingular. Thus \(E=0\) and \(r=1\) at the common endpoint of all the
\(z\) curves. At fixed \(z\) the derivative operator is
\(\partial_a-z\partial_t\). For \(G=E,r\) one has

\[G(a,1/2+(A-a)z)=G(A,1/2)-
 \int_a^A (G_a-zG_t)(x,1/2+(A-x)z)\,dx .\]

Thus for \(a_0\le a<A\) the lower face has \(E<0\), the upper has
\(E>0\), and \(r<1\) throughout the curved region. At \(A\) the bracket
is the singleton \(\{1/2\}\). The geometry follows from
\(\pi-a-b=(A-a)(3/2-az)>0\) for \(a_0\le a<A\), since \(0.53A<3/2\).

For \(a<A\) the intermediate value theorem and \(E_t>0\) give exactly
one root in each specified bracket. At each common boundary the hull
contains both roots and \(E\) is strictly increasing on it, so they
agree. The root is interior to each positive-width bracket by the strict
face signs. On the cap the faces vary continuously and squeeze the root
to \(1/2\) at \(A\). By the implicit function theorem the roots form a
smooth branch, with smooth one-sided extensions from the analytic
formula (C.4) at both ends. This proves the claimed limits. The signs in
(C.4), the sector conditions, and (C.6), (C.7) prove assertions 1, 2 and
the width-three part of 4.

\paragraph{Proof of the finite lemma by rational arithmetic}

Use integer interval endpoints in units of \(1/S\), \(S=10^{48}\). The
following finite calculation, implemented by the default command
\textbf{python3 sim/three\_certify.py} with assertions enabled, gives
117 accepted main intervals and one cap. All constants written as finite
decimals are rational.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  For sums and differences use endpoint arithmetic. For products take
  the extreme endpoint products and round outwards. For division by a
  positive interval multiply by its outward reciprocal, checking strict
  positivity before inversion. Division by a positive integer can round
  the two quotients directly. Use
  \([3141592653589793238,3141592653589793239]\,10^{-18}\) for \(\pi\).
  The program verifies this enclosure with the first 16 terms and the
  next-term bound for both arctangents in
  \(16\arctan(1/5)-4\arctan(1/239)=\pi\) (if \(\theta=\arctan(1/5)\)
  then \(\tan(2\theta)=5/12\) and \(\tan(4\theta)=120/119\), so
  \(4\theta-\arctan(1/239)\) is in \((0,\pi/2)\) and has tangent one).
\item
  In order \(\cos x,U(x),N(x),J(x)\) use Horner evaluation in \(x^2\)
  for \(i=0,\ldots,32\) with coefficients
\end{enumerate}

\[(-1)^i\left(\frac1{(2i)!},\frac1{(2i+1)!},
 \frac1{(2i+3)!},\frac{2i+2}{(2i+3)!}\right).\]

For derivatives use the differentiated polynomials, evaluating the
series with coefficients \(2i\) times the original ones for \(i\ge1\) in
descending order, followed by multiplication by \(x\). Add \([-1,1]/S\)
to either result for the tail. For \(0\le x\le4\) the omitted series
alternate with decreasing magnitudes (compare consecutive factorials
starting at \(i=33\)). The first omitted term for either evaluation is
bounded by \(70\cdot4^{66}/66!<1/S\). The value arguments lie in
\([0,\pi]\). Even after rounding, \(a<2.1\) and \(b<1.77\) in the
search, and \(2b\) is used only after its sector test against the lower
bound for \(\pi\). All four functions decrease there. Indeed
\(U(x)=\int_0^1\cos(tx)\,dt\), \(J(x)=\int_0^1t^2 U(tx)\,dt\) by
integration, and \(N(x)=\int_0^1t J(tx)\,dt\) by the series. Thus for
values use endpoint evaluations. For derivatives evaluate on the whole
interval. Propagate value and derivative pairs by the ordinary sum,
product and quotient rules, using \((f/g)'=(f'-(f/g)g')/g\).

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\setcounter{enumi}{2}
\item
  Evaluate (C.4) in the displayed order with \(b=at\). For the stability
  test require \(R,s>0\) everywhere and \(r<1\) on the main intervals.
  On the upper cap the derivative test already proves \(r\le1\) on the
  curved domain, so intersect the enclosure for \(h\) with
  \([0,\infty)\) there. Compute \(P,V,H,Z,T_0,n,p\) and test (C.6),
  (C.7) by strict lower bounds. For the upper cap use the whole
  rectangle \([a_0,A]\times[1/2,1/2+(A-a_0)0.53]\) for these enclosures,
  applying the intersection only for the curved domain. Use the same
  rectangle for \(E_t\) and the sector bounds \(t<1\), \(2b<\pi\). For
  each of the three fixed-\(z\) derivative tests use the pair \((a,1)\)
  and construct \(t\) by its displayed formula with constant \(z\), once
  for each endpoint and once for the full \(z\) interval. Check
  \(0.53A<3/2\).
\item
  For the main interval, use the upper endpoint of the enclosure for
  \(a_0\) as right limit. Starting with the entire interval, try the
  procedure below. On failure bisect \(I\) at its grid midpoint and
  process the right child first. All midpoints round down on the grid. A
  strict sign means a sign of the whole interval evaluation, denoted by
  negative or positive below.

{\footnotesize
\begin{verbatim}
 L = 0.48, Uright = 0.84
 require E(I,L) negative and E(I,Uright) positive
 left = L, right = Uright
 repeat 13 times
     m = midpoint(left,right)
     if E(I,m) negative
         L = left = m
     else if E(I,m) positive
         Uright = right = m
     else
         right = m
 left = right, right = Uright   (simultaneous)
 repeat up to 13 times while Uright - L > 1/8000
     m = midpoint(left,right)
     if E(I,m) positive
         Uright = right = m
     else
         left = m
 bracket = [L,Uright]
 require a+b < pi and 2b < pi on I times bracket
 require the stability test and E_t > 0 on I times bracket
 accept
\end{verbatim}
}

  Only signed evaluations ever update the retained faces. In the search
  (C.4) defines an auxiliary expression on a larger domain. Only the
  accepted boxes need the geometric interpretation. Evaluate \(E_t\)
  with input derivatives \((0,1)\) for \((a,t)\).
\item
  At each acceptance check \(E_t>0\) on the hull with the preceding
  accepted bracket at their common boundary. For the first acceptance
  use the upper cap rectangle's \(t\) interval and the entire enclosure
  for \(a_0\) as the join angle. Check adjacency and arrival at zero.
  Require every denominator tested for inversion to have strictly
  positive lower endpoint. Before each subdivision require fewer than
  50000 intervals visited and width greater than \(10^{-8}\).
\end{enumerate}

The face, derivative, sector, stability and adjacency comparisons above
all succeed. The main recursion visits 233 intervals, of which 116 are
bisected. Every pair of children covers its parent and meets at a single
endpoint. The rightmost accepted interval has width larger than the
rounding uncertainty in \(a_0\) by the subdivision bound. Restrict it to
end at the exact \(a_0\). All its bounds survive restriction, and the
join test includes that exact angle and both brackets. This gives the
partition in the lemma.

\subsection{Splitting a nonzero row}

The following argument also applies to noncoplanar teachers. At a local
minimum with all student and teacher rows nonzero select a row \(w\)
with unit direction \(e\). Freeze the residual there and let \(B_w\)
denote the Hessian at \(w\) of the function

\[y\longmapsto -\mathbb E[R_x\,\sigma(y\cdot x)].\]

It is continuous in the configuration by the kernel regularity. It
annihilates \(w\) by homogeneity. Suppose \(B_w\) is positive definite
on \(e^\perp\). In the planar setting this is precisely \(q<0\) by
(C.1), and the same sign suffices for planar configurations in higher
dimensions. For the theorem, (C.4) gives \(q(\pi)=-2D<0\), so the third
row has this property in every dimension.

Split \(w\) into \(N\) rows \(\lambda_i w\) with \(\lambda_i>0\),
\(\sum_i\lambda_i=1\). Denote the other rows by \(Y\). Near the split
use coordinates

\[y=\sum_i y_i,\qquad
 p_i=\frac{e\cdot y_i}{e\cdot y},\qquad
 z_i=y_i-p_i y .\]

Thus \(\sum p_i=1\), all \(p_i>0\), \(z_i\perp e\) and \(\sum z_i=0\).
These are smooth coordinates with inverse \(y_i=p_i y+z_i\), keeping
\(e\) fixed. At \(z=0\) the split loss equals the merged loss at
\((Y,y)\) for \textbf{every} nearby \(Y,y,p\). Its derivative in \(z\)
is zero there because all split gates coincide and the variations sum to
zero.

At the specified split the second derivative in the \(z\) variables on
this constrained space is

\[\sum_i \lambda_i^{-1} z_i^T B_w z_i .\]

Indeed the gate square vanishes, and the Hessian of a degree-one
homogeneous function scales by the inverse length factor. This is
positive definite. By continuity it is bounded below by a positive
constant times \(\sum|z_i|^2\) in a neighbourhood for this fixed split.
Integrating twice along the segment from zero to \(z\) shows that the
split loss is at least the merged loss plus a positive multiple of
\(\sum|z_i|^2\). Local minimality follows, even without a nonsingular
merged Hessian. If the merged minimum is strict, equality locally
requires the original \(Y,y\) and \(z=0\), leaving exactly the
proportions free.

For the theorem the merged Hessian is positive definite. In the new
coordinates the mixed second derivatives involving \(z\) vanish at
\(z=0\) by the identically zero first derivative there. The restriction
to \(z=0\) is independent of \(p\). At a critical point the Hessians in
smooth coordinates are congruent, so the only kernel directions change
\(p\) with zero total change. A change \((\delta p_i)\) gives variations
\(\delta p_i w\) with \(\sum_i\delta p_i=0\). Taking \(N=m-2\) proves
assertions 3 and 4.

\textbf{Boundary of the proportion simplex.} At any configuration with
positive loss, stationary nonzero rows and at least one active row, a
zero row admits strict descent. Indeed, radial stationarity of every
active row gives \(\mathbb E[R_x f_W(x)]=0\), so

\[\sum_{v\in T}\mathbb E[R_x\sigma(v\cdot x)]=\mathbb E R_x^2>0.\]

Choose a teacher \(v\) with positive summand \(C\). Changing a zero row
to \(\tau v\) for \(\tau>0\) changes the loss by
\(-\tau C+\tau^2|v|^2/4\), strictly negative for sufficiently small
\(\tau\). This argument uses only one-sided variations.

In fact the loss is nondifferentiable in that row. A linear directional
derivative would force \(\mathbb E[R_x|v\cdot x|]=0\) for every \(v\) by
adding the derivatives in opposite directions. The even part of \(R_x\)
is a linear combination of such absolute values and is orthogonal to the
odd part. Hence its squared norm would vanish. The remaining odd part
has the form \(p\cdot x\) by the ReLU identity. At any active student
row \(w\), the force would then equal \(\pi p\) by central symmetry and
isotropy. Stationarity would imply \(p=0\), contradicting positive loss.

\subsection{Openness and additional teachers}

Fix \(a\) in the open interval and fix the dimension. The width-three
student gradient is jointly \(C^1\) in the nonzero student and teacher
vectors. Its student derivative is invertible by (C.5) to (C.7). The
implicit function theorem therefore continues the critical point to all
triples in an open neighbourhood. Positive definiteness, positive loss
and positivity of \(B_w\) on the complement of the continued third row
persist by continuity (use a local orthonormal frame). All conditions
hold on one teacher neighbourhood chosen at width three. For every
teacher list there, every finite width and every positive proportion
vector, Section C.5 gives a local minimum with the stated kernel. Its
student neighbourhood may depend on all these choices.

For any desired cone choose an interior unit direction as \(u(0)\) and
take \(a>0\) small enough to place the three directions strictly inside
it. The neighbourhood can be shrunk to keep them there. For \(k>3\)
choose \(k-3\) more distinct unit directions inside, avoiding the first
three. Add their ReLU features with scalar coefficients \(\epsilon_j\).
Allow real coefficients in the continuation argument. The loss is
polynomial in them with jointly \(C^2\) kernel coefficients near the
chosen nonzero vectors. At \(\epsilon=0\) the same width-three implicit
function theorem applies. Hence all sufficiently small positive
coefficients preserve the three open conditions. For these coefficients
the added features are precisely teachers with vectors
\(\epsilon_j u_j\) by positive homogeneity. Polar coordinates give an
open neighbourhood of these nonzero vectors by varying the coefficients
and unit directions near the selected values. Shrink the neighbourhood
to preserve distinctness and cone membership. The width-three conditions
hold throughout this open set before choosing a width or proportions.
For each such teacher list, split the continued third student row into
\(m-2\) parts. This works locally for every \(m\ge3\). For \textbf{every
\(m\ge k\)} the original \(k\) teacher vectors themselves provide a
zero-loss competitor with any surplus width supplied by splits, proving
spuriousness as claimed.

%% file: appD.tex
\section{Proof of Theorem~\ref{thm:cone}: narrow cones}
\label{app:cone}
Let \(e(t)=(\cos t,\sin t)\) in a fixed plane of \(\mathbb R^D\),
\(D\ge2\), and let \(v=e'\). The input \(X\) is rotationally invariant
with \(\mathbb E|X|^2=D\). Any finite positive second radial moment
gives the same minima by rescaling. Write \(\sigma(s)=s_+\) and fix
\(k\ge2\), \(x_1<\cdots<x_k\) and \(p_j>0\). Set
\[f^*(X)=\sum_j p_j\sigma(e(ax_j)\cdot X),\qquad
 f_W(X)=\sum_{i=1}^m\sigma(w_i\cdot X),\qquad
 L=\tfrac12\mathbb E(f^*-f_W)^2 .\] At widths \(m\ge k\) an exact fit is
possible, so a local minimum of positive loss is spurious. All smallness
assertions for \(a>0\) are uniform in the indicated widths for fixed
data.

For \(\mu=\sum p_j\delta_{x_j}\) and
\(\nu=\sum_{i=1}^n s_i\delta_{y_i}\) with \(s_i>0\) and
\(y_1<\cdots<y_n\), put
\[f_\nu(x)=\int(x-t)_+\,d\nu(t),\quad u=f_\nu-f_\mu,\quad
 J=\tfrac12\int_{\mathbb R}u^2,\quad h(z)=-6\int_{\mathbb R}|z-t|u(t)\,dt .\]
Require equal masses and first moments, equivalently equal outer lines.
Criticality means that \(u\) is orthogonal to affine functions on each
open knot gap. Call a nonexact critical spline eligible if the
constrained Hessian of \(J\) at fixed \(n\) is positive semidefinite.
The empty Hessian counts as positive definite.

\textbf{H1.} Suppose every eligible spline has positive definite Hessian
and has no common zero of \(h'\) and \(u\). If some eligible spline has
a strict local maximum of \(h\), there are spurious minima at every
\(m\ge k\). Otherwise every local minimum at every \(m\ge k+1\) is
global.

\textbf{H2.} For three teachers normalize the middle mass to one. Write
\(P,R\) for the other masses and \(t=(x_2-x_1)/(x_3-x_1)\). Besides the
one-knot centroid, the nonexact critical splines correspond to roots
\(0<\tau<1\) of \[g(\tau)=\tau-t+(1-t)\tau A-tw B,\qquad
 w=1-\tau,\quad A=w^2/P,\quad B=\tau^2/R,\quad d=A-B .\] The Hessian is
positive definite exactly when \(1+(w-\tau)d-AB>0\). The function \(h\)
has a strict local maximum exactly when \(-2/(1+2\tau)<d<2/(1+2w)\).

\textbf{H3.} For masses \(1,\rho,1\) at angles \(-a,0,a\) put
\(\rho_*=(2+4\sqrt7)/3\). If \(0<\rho<\rho_*\) there are spurious minima
at all widths at least three. If \(\rho\ge\rho_*\) every local minimum
at every width at least four is global.

\textbf{H4.} For all sufficiently large fixed \(\rho\) there is a
spurious minimum at width three.

\textbf{H5.} Eligible splines cannot be replaced by nonexact local
minima of \(J\) at fixed \(n\) in H1.

\begin{itemize}
\tightlist
\item
  If the replacement is made in the hypothesis and in the maximum test,
  the statement is false for \(P=32/75\), \(R=21/475\), \(t=21/85\).
\item
  If it is made in the hypothesis only, the statement is false for
  \(P=64/75\), \(R=27/725\), \(t=27/155\).
\end{itemize}

\subsection{Lemma 1. Reduction and curvature}

Every row of a local minimum lies in the teacher plane. At positive loss
all rows are nonzero.

\textbf{Proof.} Angular integration of degree-two homogeneous functions
permits standard Gaussian input. We give the span argument of Section
B.7. Take a normal coordinate \(Z\) and write the other coordinates as
\(Y\). Write rows as \((v_i,z_i)\) and the pointwise half squared
residual as \(H(Y,Z)\). Replacing the rows by \((v_i+z_i b,s z_i)\)
gives loss \(U(b,s)=\mathbb E H(Y,b\cdot Y+sZ)\). Writing
\(Y=r\omega,Z=rt\), integrating \(r\) with weight
\(r^{D+1}\exp(-r^2(1+t^2)/2)\) and changing variable to
\(x=b\cdot\omega+st\) gives
\[U=c_D\int_{S^{D-2}}\int_{\mathbb R}H(\omega,x)
 \frac{s^{D+1}}{(s^2+(x-b\cdot\omega)^2)^{(D+2)/2}}\,dx\,d\omega .\] The
kernel and its first two derivatives decay locally uniformly as
\(O(|x|^{-D-2})\) for \(s>0\), against at most quadratic growth.
Differentiation gives \(\Delta_bU+U_{ss}-(D/s)U_s=0\). A local minimum
at \((0,1)\) forces local constancy by the strong minimum principle. The
binomial series in \((s^2-s_0^2)/(s_0^2+x^2)\), uniformly absolutely
convergent near each \(s_0>0\), gives analyticity of \(U(0,s)\).
Constancy contradicts the limit of \(U(0,s)/s^2\), which by dominated
convergence is \(\tfrac12\mathbb E(\sum_i(z_i Z)_+)^2>0\) if any
\(z_i\ne0\). This applies to every normal.

Let \(\mathcal R=f^*-f_W\). Radial stationarity gives
\(\mathbb E\mathcal R f_W=0\). Thus at positive loss some teacher
feature has positive correlation with \(\mathcal R\), providing descent
from a zero row even if all rows vanish.

Write \(w_i=r_i e(t_i)\). Use \(D_0=\sum p_j e(ax_j)-\sum w_i\) and
\[q(t)=\sum p_j|\sin(t-ax_j)|-\sum r_i|\sin(t-t_i)|,\qquad
 F(t)=\mathbb E[\mathcal R X\,1_{e(t)\cdot X>0}] .\] Then
\(2\mathcal R(\pm v)=q\pm D_0\cdot v\). Integrating over the plane with
angular weight \(1/\pi\) and differentiating the semicircle endpoints
gives \[F(t_i)=0,\quad F(t)+F(t+\pi)=D_0/2,\quad \pi F'=qv,\quad
 4\pi L=\pi|D_0|^2/2+\int_l^{l+\pi}q^2 .\] The first identity is
stationarity. As in Section C.1, integration over the intersection of
two active semicircles at angular distance \(g\in[0,\pi]\) gives twice
the unit feature inner product \[\begin{gathered}K(g)=\frac{\sin g+(\pi-g)\cos g}{\pi}
 =\cos g+B_0(g)/\pi,\\
 K(\pi-g)=B_0(g)/\pi,\quad B_0(g)=g^3/3-g^5/30+O(g^7).\end{gathered}\] Indeed the
integrand before angular weighting is \(2\cos t\cos(t-g)\) on
\([g-\pi/2,\pi/2]\). The remainder at either end is the cube of the
chord to the nearer signed direction times a smooth function of its
squared length. Thus the loss is \(C^2\) at all configurations with
nonzero rows.

For planar variations \(h_i\), the form of \(2\pi\nabla^2L\) is
\[2\pi\mathbb E\left(\sum_i1_{w_i\cdot X>0}h_i\cdot X\right)^2
 -2\sum_i q(t_i)(h_i\cdot v(t_i))^2/r_i .\] The terms come from varying
the residual and differentiating the frozen force. In each normal
coordinate the matrix is
\[C_{ij}=\pi-\operatorname{dist}(t_i,t_j)-\delta_{ij}q(t_i)/r_i .\] The
gate term follows by Gaussian independence. For the frozen term, tilting
one row by a normal displacement \(s\) changes its length to
\(r_i+s^2/(2r_i)+o(s^2)\) and multiplies each angle cosine by
\(1-s^2/(2r_i^2)+o(s^2)\). Using
\(K-\cos g\,\partial_{\cos g}K=\sin g/\pi\) yields the stated diagonal.
Mixed blocks vanish by reflection. The sum of the planar forms on
\(h_i=c_i e(0)\) and \(h_i=c_i v(0)\) is \(2c^TCc\), since the planar
gate overlap has trace \(2(\pi-g)\). Thus planar positive definiteness
implies full positive definiteness. A single tangent test gives
\(q(t_i)\le\pi r_i/2\).

Merging coincident rays preserves minimality by embedding changes at
fixed proportions. A repeated ray with positive \(q\) has a negative
direction by opposite tangent variations. For negative \(q\) any
positive split preserves minimality, as in Section C.5. Indeed write
nearby parts as \(p_i y+z_i\) with sum \(y\), \(p_i\) the ratios of
projections onto the original direction, and \(z_i\) perpendicular to it
with zero sum. At \(z=0\) the loss is the merged loss and the first
variation in \(z\) vanishes identically. The gate square cancels and the
frozen terms give positive definite curvature in \(z\) at the split.
Continuity and integration twice give the assertion locally for each
fixed split. For a strict merged minimum only the proportions remain
free. \(\square\)

From here on, statements on stationary points and their rays are about
planar configurations with nonzero rows. Lemmas 3, 5, 6 and 8 are about
sequences of local minima with positive loss as \(a\downarrow0\), with
coincident rays merged, and limits are taken along subsequences. Lemma 4
needs only planar stationarity and its stated separation.

\subsection{Lemma 2. A uniform bound on distinct rays}

A planar stationary configuration with nonzero rows and positive loss
has at most \(4k\) distinct rays, for a narrow teacher arc. If there are
at least two student lines and one of them lies in the closed sector
complementary to the open teacher arc, then \(D_0\ne0\) and no antipodal
pair occurs.

\textbf{Proof.} Count lines modulo \(\pi\). On an interval of length
below \(\pi\) centred at \(c\), plotting \(q/\cos(t-c)\) against
\(\tan(t-c)\) makes sinusoids affine. Teacher corners jump upwards and
student corners downwards. Equal forces at endpoints imply
\(\int qv=0\). A positive centred cosine excludes one sign and a sine
through a single sign transition excludes just one change. Consequently
a gap between consecutive student lines with equal forces vanishes or
has positive endpoints and an interior teacher line, by convexity.

In the closed sector complementary to the open teacher arc,
\(q\le |D_0\cdot v|\) since one lift has all teacher projections
nonnegative. A single line has at most two rays.

Suppose there are at least two lines and \(D_0=0\). Then both lifts of
every line have zero force. A vanishing gap propagates by continuity and
gives exactness. Otherwise every gap contains an interior teacher line,
distinct gaps contain distinct ones, and \(q\) is positive at every
student line. Hence there are at most \(k\) lines and at most \(2k\)
rays. No student line lies in the closed complementary sector, where
\(q\le0\). This settles the case \(D_0=0\). In the rest of the proof
there are at least two lines and \(D_0\ne0\). Then no antipodal pair
occurs, since it would give \(D_0=0\).

Mark the lifts occupied or vacant. Their forces are respectively zero
and \(D_0/2\). Marks reverse after \(\pi\), so there are oddly many
switches per period. We derive the local comparison of Section B.3.
Start a switching gap at the occupied lift of its initial line, with
orthonormal axes pointing along that ray and towards the gap. This works
in either sense of rotation by reflection. Write \((d_0,p_0)\) for the
components of \(D_0\). For gap length \(g\) set
\(s=\sin g,c=\cos g,\Delta=g^2-s^2\). Subtract the sinusoid
\(v^TM^{-1}D_0\), where \[\pi M=2\int_0^g vv^T=
 \begin{pmatrix}g-sc&-s^2\\-s^2&g+sc\end{pmatrix}.\] The remainder has
zero moments by the force difference and is convex in the plot.
Inverting gives
\[q(0)\ge A_0d_0+B_1p_0,\qquad q(g)\ge-L_1d_0-J_1p_0,\qquad
 (A_0,B_1,L_1,J_1)=\pi(s^2,g-sc,gs,s-gc)/\Delta .\] Here \(B_1>1\) since
\(M\) has eigenvalues \((g\pm s)/\pi<1\), and \(L_1>s\). Also
\(J_1>|c|\) since for \(g\le\pi/2\) one has
\(s-gc=\int_0^g t\sin t\,dt\ge2g^3/(3\pi)\) and \(\Delta\le g^4/3\),
while otherwise \(\Delta(J_1+c)=\pi s-c(g(\pi-g)+s^2)>0\).

If a line between two switches has \(q(0)\le |p_0|\), choose the side
\(p_0\ge0\). Then \(-A_0d_0\ge(B_1-1)p_0\) and \(d_0<0\) since
\(D_0\ne0\). On the side \(p_0\le0\) the far bound directly exceeds
\(|cp_0-sd_0|\). For \(p_0>0\) the same follows by substitution since
multiplication gives
\[\begin{gathered}(L_1-s)(B_1-1)-A_0(J_1+c)=s((\pi-g)^2-s^2)/\Delta>0,\\
 (L_1+s)(B_1-1)-A_0(J_1-c)=s(\pi^2-g^2+s^2)/\Delta>0 .\end{gathered}\] In particular a
negative value requires two switches and strictly positive neighbours.

In a consecutive triple in a teacher-free sector, a nonswitch gap would
vanish. The strict downward corner at the middle line would make the
third value negative, adjacent to zero, which is impossible. Thus the
marks alternate. The outer forces agree, so the concave plot with one
strict corner has negative outer values and positive middle by the two
sign changes. Overlapping triples contradict each other. There are at
most three lines per open teacher gap, plus at most \(k\) teacher lines.
In the closed complementary sector a triple is impossible since its
middle line would force its neighbours strictly above \(|D_0\cdot v|\).
The same comparison forbids switches on either outside edge of a
switching pair in that sector. \(\square\)

\subsection{Lemma 3. The unscaled limit}

Along any sequence of positive-loss minima with \(a\downarrow0\), the
limiting positive mass is exactly the total teacher mass at angle zero.

\textbf{Proof.} Suppose there are at least two lines, \(D_0\ne0\) and
just one switch. Cut at it and choose the occupied lift \([l,r]\) of
length below \(\pi\). On \(E=[r,l+\pi]\) all student gates at \(v(t)\)
are inactive, so \[q=2f^*(v)-D_0\cdot v,\qquad D_0=(2/\pi)\int_E qv .\]
An inner zero gap propagates through the occupied arc. Convexity on
\(E\) then gives \(q\le0\) there and
\(|D_0|^2=(2/\pi)\int_E q(2f^*(v)-q)\le0\), impossible. All occupied
values are therefore positive. Also the arc cannot contain all teacher
rays, since then \(f^*(v)=0\) on \(E\), again forcing \(D_0=0\).

Merge copies. By radial stationarity \(\|f_W\|_2\le\|f^*\|_2\), and the
Gaussian mean \(\sum r_i/\sqrt{2\pi}\) bounds total length. Lemma 2
permits subsequences of fixed merged size with convergent lengths and
directions. Positive limiting rows are stationary for a single teacher
\(T=(\sum p_j)e(0)\) by continuity of force. Suppose these rows are
nonempty and the limiting fit is nonexact. One ray is excluded by
\(K'<0\) on \((0,\pi)\) and radial stationarity at either endpoint.
Antipodal rays alone would give \(D_0=0\), hence collinearity with \(T\)
and zero length on the backward ray by radial stationarity.

For several lines \(D_0\ne0\), since by the proof of Lemma 2 zero
mismatch would need two distinct teacher lines. The complementary sector
now covers the entire line circle. If a line is at the teacher, include
that endpoint just once, so the extreme lines still span less than
\(\pi\). Lemma 2 gives at most two lines, hence one switch. The inner
gap must contain the teacher line, with the teacher reversed.
Consequently \(f^*(v)=T\cdot v\) on \(E\), so with
\(M_E=(2/\pi)\int_E vv^T\) one has \[D_0=2(I+M_E)^{-1}M_E T .\] At the
midpoint of \(E\) the vector \(v\) is an eigenvector of \(M_E\) by
symmetry, with eigenvalue below one because the omitted arc has positive
length. The displayed formula makes the projection of \(D_0\) smaller
than that of \(T\) there, whereas all rows project strictly negatively
and \(T\) positively. Thus the limit is exact. Equality of functions
fixes the mass on each line by the jumps of the absolute-sine sum, and
the vector sum fixes the orientation for a single teacher.

If all lengths tend to zero, radial stationarity and positivity of \(K\)
except at \(\pi\) imply every direction tends to the opposite ray. Let
\(b\) be the largest distance of a student direction from a teacher
antipode. Each length is \(O(b^3)\) by the radial equation and
nonnegative student correlations. At a row attaining this distance the
teacher contribution to \(q\) is at least \(c b\) and the whole student
deduction is \(O(b^3)\) by bounded count. This violates Lemma 1.
\(\square\)

\subsection{Lemma 4. Localization at a variable scale}

Take \(b\to0\) with \(a=O(b)\) and a nonempty core consisting of all
rays at angles \(O(b)\) about zero. By subsequences assume each
remaining angle \(t_i\in[-\pi,\pi]\) has \(g_i=|t_i|\) with
\(g_i/b\to\infty\). Write \(m_i\) for its length. Put \(I=[l,r]\)
between the core extremes, \(E=[r,l+\pi]\) and \(\delta\) equal to the
largest distance from a teacher to its nearest core angle. Then
\[S=\sum_{\rm outside}m_i g_i^2,\qquad S+|D_0|+\int_I|q|=O(\delta^2). \tag{D.1}\]

\textbf{Proof.} On each core gap the core contribution is sinusoidal and
\(q\) has zero sinusoidal moments. Thus \(q\) is the projection residual
of the teacher absolute sines less the outside absolute sines. On \(E\)
write \(H_i(t)=(e(t_i)\cdot v(t))_+\) and \(G=f^*(v)-\sum m_iH_i\). Core
inactivity and endpoint forces give
\[q=2G-D_0\cdot v,\qquad (I_2+M_E)D_0=(4/\pi)\int_E Gv .\] These
equations include a single core ray. The resulting operator
\(Q:G\mapsto q|_E\) is self-adjoint. On the sinusoids its eigenvalues
are \(2/(1+\lambda)\) for eigenvalues \(\lambda\) of \(M_E\) in
\([0,1]\), and on their orthogonal complement it acts by two.

Vary an outside length and compensate by changing one core vector to
keep \(D_0\) fixed. In the derivative of Lemma 1's integral the core
changes on inner gaps pair to zero, and boundary terms cancel by
continuity and periodicity. This gives
\[2\int_E qH_i+\int_I q|\sin(t-t_i)|=0 . \tag{D.2}\] An angular
variation with the same compensation gives the identity with both tests
differentiated in \(t_i\), after division by the positive length. There
is no lower bound required on this length.

On a gap \([0,h_0]\) of size \(O(b)\) the basis \(\cos t,\sin t/h_0\)
has Gram matrix divided by \(h_0\) tending to the positive affine Gram
matrix. Thus the projection kernel is \(O(1/h_0)\). For a corner at
\(x\) with \(y=h_0-x\) and \(d_1=\min(x,y)\), subtract the continuation
from the longer side, leaving a function bounded by \(2d_1\) on length
\(d_1\). The residual has integral norm \(O(d_1^2)\), supremum
\(O(d_1)\) and far endpoint value \(O(d_1^2/h_0)\). For the near
endpoint a uniform lower bound follows from the same projection as in
Section B.4. In fact the moments of \(2\sin(x-t)1_{t<x}\) against cosine
and sine are \(x\sin x,\sin x-x\cos x\). Inverting the Gram matrix gives
left endpoint residual
\[\frac{2(h_0 y\sin x-x\sin h_0\sin y)}{h_0^2-\sin^2 h_0}
 =2h_0\xi(1-\xi)^2(1+O(h_0^2)),\qquad \xi=x/h_0 .\] The numerator
vanishes at \(\xi=0\) and twice at \(\xi=1\), so division by these
factors in its analytic expansion is uniform. Reflection gives the right
endpoint. Both values are nonnegative and the nearer one is at least
\(c d_1\).

An outside corner in \(I\) requires \(g_i\to\pi\). The teacher tails on
\(E\) have integral \(O(\delta^2)\) since only teachers beyond the
extremes contribute and their triangular supports have length at most
\(\delta\). Also \(\int_E H_i=O(g_i^2)\) by the same estimate for small
angles and boundedness otherwise. Hence
\[\int_I|q|\le C(\delta^2+b^2 S),\qquad |D_0|\le C(\delta^2+S).\]
Separate \(S_s\) from angles tending to zero and \(S_f\) from the
others. In the first group the inner test in (D.2) is sinusoidal. On
\(E\) the feature has height \(O(g_i)\) and squared integral at least
\(c g_i^3\) since \(b=o(g_i)\). Keeping its self term and dropping all
other nonnegative feature products gives
\[m_i g_i^3\le C\{g_i\delta^2+g_i^2(\delta^2+S)\}.\] Division by \(g_i\)
and bounded count give \(S_s\le C\delta^2+o(1)S\).

For \(H_f=\sum_f m_iH_i\), nonnegativity, bounded count and positive
limiting individual squared norms imply
\(\langle QH_f,H_f\rangle\ge c S_f^2\). Sum (D.2) weighted by these
masses. The other exterior terms are bounded by \(C S_f(\delta^2+S_s)\)
since \(QH_f\) has supremum \(O(S_f)\) by the exterior formula. Each
inner test differs by \(O(b)\) from its value at \(l\) times
\(\cos(t-l)\), whose pairing vanishes. Thus
\[S_f^2\le C S_f\{\delta^2+S_s+b(\delta^2+b^2 S)\}.\] Dividing for
\(S_f>0\) and substituting the small-angle bound gives
\(S\le C'\delta^2+o(1)S\), also when \(S_f=0\). Absorption proves (D.1).
\(\square\)

\subsection{Lemma 5. The cone scale and exclusion of exact limits}

There is a core at scale \(a\). Its limiting rescaled measure matches
both teacher moments, is critical and cannot be exact along a
positive-loss sequence.

\textbf{Proof.} At any scale of Lemma 4, \(\delta=O(b)\) gives
\(\sum m_i=o(1)\) and \(\sum m_i|\sin t_i|=o(b)\) by division by the
minimum outside \(g_i^2\) and \(g_i\) respectively. Horizontal and
vertical components of the vector sum, the latter divided by \(b\),
therefore give matched limiting moments in coordinates \(t/b\). Using
these moments to cancel the linear parts of the absolute values gives
\(q(bx)/b\to-2u(x)\) uniformly on compact sets, with \(u\) formed from
the limiting measures at this scale. The moment tests
\(\cos t,\sin t/b\) on gaps pass to the two affine moments between
distinct limiting locations. Removing zero masses adds adjacent moments.

If there were no core at \(a\) on a subsequence, take \(b\) the least
absolute angle, tending to zero by Lemma 3, with \(a/b\to0\). The
teacher collapses to zero. Jensen's inequality gives \(u\ge0\), so gap
moments give equality inside the student hull and the matched moments
give equality outside. A single positive atom would itself have to be at
zero. In either case equality of second distributional derivatives
requires mass at zero, impossible since the scaled angles avoid
\((-1,1)\).

Now take \(b=a\). Suppose the smallest positive outside angle \(g\)
tends to zero. The force difference between \(r\) and \(g\) gives zero
moments on \([r,g]\) against \(\cos(t-r),\sin(t-r)\). Put
\(T=\int_r^g f^*(v)\). The teacher term is supported within \(O(a)\) of
\(r\). Small negative outside angles contribute nothing there. Each
small positive outside feature equals \(\sin(g_i-t)\) there. Its sine
moment is at least \(cg\) times its cosine moment, since \(g-r\sim g\)
and the mean of \(t-r\) against the linear weight \(g_i-t\) is at least
\((g-r)/3\). The sine and linear weights are uniformly comparable. The
other rows and \(D_0\) cost \(O(g\delta^2)\) and \(O(g^2\delta^2)\) in
the two moments by (D.1). Thus the sum of small positive feature cosine
moments weighted by length is comparable to \(T\) up to
\(O(g\delta^2)\), and at most \(C(aT+g^2\delta^2)/g\). Hence
\[T\le C\{(a/g)T+g\delta^2\}. \tag{D.3}\] Reflection gives the left
version.

Exact limiting measures would give \(\delta=o(a)\). If \(\delta=0\),
(D.1) removes all outside rows and the vector mismatch. The projections
and exterior formula give \(q=0\) throughout, hence zero loss. Otherwise
choose a teacher attaining \(\delta\) and a nearest core ray. Compute
\(q\) there from each incident side. In an inner gap containing this
teacher its contribution is at least \(c\delta\) by Lemma 4. The other
teachers contribute nonnegatively and outside corners cost at most
\(O(a S_f)\). If the teacher lies beyond an extreme, the exterior
formula gives the same lower bound up to \(O(\delta^2)\). Indeed a small
outside row on that side is impossible by (D.3), since then
\(T\ge c\delta^2\). Small outside rows on the other side are inactive at
this endpoint.

On the opposite incident side any contributing teacher in an inner gap
is at distance at least \(ca\) from the chosen ray by teacher
separation, and within \(\delta\) of the far endpoint. Its contribution
is \(O(\delta^2/a)\) and outside corners only decrease the value. If
this side is exterior no teacher lies beyond that extreme, again by
separation and the definition of \(\delta\). Its value is at most
\(O(\delta^2)\). These upper bounds are \(o(\delta)\), contradicting
continuity. \(\square\)

\subsection{Lemma 6. Spline geometry and the second variation}

The core has exactly \(n\le k-1\) distinct limiting knots, each with
positive limiting mass and one row. The limiting spline is eligible. No
outside angle tends to zero.

\textbf{Proof.} On each nonvanishing inner gap, concavity and
orthogonality give two sign changes, strictly negative endpoints and a
positive middle. A vanishing interval propagates, and zero extreme
values force zero outer errors since the left error is minus the left
teacher hinge sum and the right error is minus the reflected right sum.
This would give exactness. With a single knot the centroid lies strictly
inside the teacher hull and has negative error there. Thus each inner
gap needs an interior teacher and there must be teachers strictly beyond
both ends. This proves the bound.

These signs apply even with zero limiting masses retained at distinct
positions. At an interior zero mass \(u\) would be concave across the
joint interval, incompatible with positive values on either side of a
negative value. At an extreme zero mass the adjoining gap still follows
the outer student line, contradicting positivity somewhere in it. Two
different core rays cannot coalesce after scaling, since a shrinking gap
with zero cosine moment forces a zero of \(q\) tending in scaled
coordinates to that knot. This contradicts uniform convergence to
\(-2u\) after division by \(a\). Hence every core ray has \(q>0\) and
cannot be repeated. The two exterior tails have integrals comparable to
\(a^2\), contradicting (D.3) or its reflection for any small outside
angle.

Use the \(n-1\) affine pieces between knots as local coordinates, with
outer lines fixed. Positive slope jumps ensure smooth intersections and
the inverse is obtained by reading off the lines. For variations by
affine functions \(b_i\) with \(b_0=b_n=0\), the moving boundaries
cancel in the first derivative. The intersection velocity is
\((b_{i-1}(y_i)-b_i(y_i))/s_i\). Therefore
\[J'=\sum_{i=1}^{n-1}\int_{y_i}^{y_{i+1}}u b_i,\qquad
 J''=\sum_{i=1}^{n-1}\int_{y_i}^{y_{i+1}} b_i^2+
 \sum_{i=1}^n\frac{u(y_i)}{s_i}(b_{i-1}(y_i)-b_i(y_i))^2 . \tag{D.4}\]

Hold the actual core vector sum fixed. The constraints on masses and
scaled angles, using vertical component divided by \(a\), converge
smoothly to mass and first moment. The two columns for one row limit to
\((1,y_i)^T,(0,s_i)^T\), giving smooth local coordinates by solving for
that row. The cosine part of the core and teacher loss is constant on
these coordinates. For the remaining part, the kernel expansion gives,
after division by \(a^3\), convergence with two derivatives to
\[\frac1{12\pi}\iint|x-y|^3\,du''(x)\,du''(y)=\frac{2J}{\pi}.\] The
identity follows by integrating twice in each variable, since the fourth
derivative of \(|x|^3\) is \(12\delta_0\) and \(u\) is compactly
supported. The scaled cubic is \(C^2\) even at coincidence. For each
outside interaction subtract the sinusoid matching the kernel value and
derivative at core angle zero. Its sum is fixed, and the remainder is
\(O(a^2)\) with two scaled derivatives by bounded second derivatives.
Total outside length is \(O(a^2)\) by (D.1), so these terms disappear in
the scaled Hessian. Semidefiniteness passes to (D.4). \(\square\)

\subsection{Lemma 7. The function controlling opposite rays}

Write \[L_0=\sum_{x_j<y_1}p_j(y_1-x_j)^2,\quad
 R_0=\sum_{x_j>y_n}p_j(x_j-y_n)^2,\quad H_0=L_0+R_0 .\] For any nonexact
critical spline, \(L_0,R_0>0\), \(h>0\) and strict local maxima are
exactly the points with \(h'=0,u>0\).

\textbf{Proof.} Integrating the outer hinges and using the gap moments
gives \(\int u=-H_0/2\). Integrating twice by parts gives
\[h(z)=\sum p_j|z-x_j|^3-\sum s_i|z-y_i|^3,\quad
 h''=-12u,\qquad \sum p_j x_j^2-\sum s_i y_i^2=H_0 .\] On each gap
subtract from \(|z-t|\) its affine interpolant at the two crossings of
\(u\). By convexity the difference is nonpositive between them and
nonnegative outside, so the integral against \(u\) is nonpositive. The
tails give strictly negative integral. This proves positivity. The only
internal zeros of \(u\) in the teacher hull are strict crossings, with
both one-sided slopes of the same strict sign by concavity. A stationary
point of \(h\) there cannot be an extremum since \(h''\) changes sign.
Outside the hull \(|h'|=3H_0\). The second derivative now gives the
assertion. \(\square\)

\subsection{Lemma 8. Finite and opposite angles}

There is at most one outside ray whose limiting angle differs from both
zero and \(\pi\). Such a finite ray has positive \(q\) and excludes all
other outside rays. Otherwise all outside rays are at \(\pi+a z_i\) with
bounded \(z_i\), and for a nonempty group the limits satisfy
\[h'(z_i)=0,\qquad u(z_i)\ge0,\qquad
 h(z_i)=3\pi\lim a^{-3}\sum_{\rm outside} m_j .\] Their scaled limits
are distinct, at most one per inner gap.

\textbf{Proof.} Let \(C_*(t)\) be twice the correlation of the unit
feature at \(t\) with the teacher minus the core. The core vector
mismatch is \(O(a^2)\) by (D.1) and Lemma 6. Thus mass and angular first
moment errors are \(O(a^2)\) by expanding cosine and sine. At a
direction tending to \(\pi\), Taylor expansion in the core angle through
degree two gives \(C_*=o(a^2)\), since \(K,K',K''\) all vanish at
\(\pi\) and the second derivative is uniformly continuous. Radial
stationarity equates this to the sum of nonnegative outside
correlations. All limiting outside directions have strictly positive
correlation with this direction, so all outside lengths are \(o(a^2)\).

In that case the exterior formula gives
\[a^{-2}D_0\longrightarrow (R_0-L_0)v(0)/\pi .\] Indeed the right and
left teacher tails have areas \(a^2 R_0/2+o(a^2)\) and
\(a^2 L_0/2+o(a^2)\) with opposite vertical normals and \(M_E\to I_2\).
A finite right ray at limiting \(g\in(0,\pi)\) would therefore have
\[\lim a^{-2} C_*(g)=
 \tfrac12 H_0(K+K'')(g)-K'(g)(R_0-L_0)/\pi
 =c(g)=\frac{\sin g}{\pi^2}[(2\pi-g)R_0+gL_0]>0 . \tag{D.5}\] Here the
horizontal mismatch adds \(a^2H_0/2\) when converted into a mass
mismatch, and the second angular moment difference is \(a^2H_0+o(a^2)\).
The expansion holds locally uniformly, contradicting radial
stationarity. Reflection handles a left ray.

If only finite rays occur outside, their lines lie in the complementary
sector and differ from the core lines, so \(D_0\ne0\) and at most two of
them occur by Lemma 2. On the lift from \(r\) to \(l+\pi\) the endpoint
marks are occupied and vacant. Two equal intermediate marks would give
one switch and a teacher-free nonswitch gap, impossible by Lemma 3. Two
differing marks must have nonswitching outside edges by Lemma 2. The
actual rays then flank the core on an occupied arc shorter than \(\pi\)
containing all teachers, again impossible. With one intermediate mark
there is one switch, so the finite ray has \(q>0\) by Lemma 3. These
arguments include a single core ray, with its two lifts as endpoints.

For opposite angles \(\pi+\eta\) suppose \(|\eta|/a\to\infty\). In the
derivative of \(C_*\), expand
\(\operatorname{sgn}(\eta-t)B_0'(|\eta-t|)/\pi\) in the forward angle
\(t\). The constant and linear coefficients tend to zero and the
quadratic coefficient tends to \(\operatorname{sgn}(\eta)/\pi\) along a
fixed side, since \(B_0'(x)=x\sin x\). The Taylor remainder is
\(O(a^3)\) on that side. Thus the derivative divided by \(a^2\) tends to
\(\operatorname{sgn}(\eta)H_0/\pi\), contradicting angular stationarity
since the outside lengths are \(o(a^2)\). For bounded \(z\),
\(C_*(\pi+az)/a^3\to h(z)/(3\pi)\) with two scaled derivatives by the
cubic expansion. Outside mutual kernels tend to one. The radial
equations give the claimed common level and total length of order
\(a^3\). Their scaled angular derivatives contribute \(O(a^2)\) times
total length, giving \(h'=0\). Lemma 1 gives \(q/a\le O(a^2)\) there,
hence \(u\ge0\) by periodicity.

Two distinct rays approaching the same positive point of \(u\) have
strictly negative \(q\) between them, impossible by equal forces. At a
crossing, \(q\) is strictly monotone locally for small \(a\). Indeed the
derivatives of the absolute sines on either side tend to the
corresponding slopes of \(-2u\), with any coincident teacher jump fixed
at its scaled location and all outside jumps together \(O(a^3)\). There
is no core knot there. Both slopes have the same strict sign, precluding
two sign changes. Finally \(h'\) decreases strictly across each closed
positive portion of \(u\). Under H1 the crossing case is excluded
altogether, so every opposite row has strictly negative \(q\), including
before merging. \(\square\)

\subsection{Lemma 9. Continuation and H1}

A nonexact critical spline with positive definite Hessian and a strict
local maximum of \(h\) gives a strict merged spurious minimum at width
\(n+1\) whenever that width allows exact fitting, and a positive-loss
local minimum at every larger width.

\textbf{Proof.} Use the coordinates of Lemma 6, now allowing the teacher
minus core vector to be \(a^2 B\). Denote the free shape variables by
\(\xi\). The solved row depends smoothly on \(\xi,a,a^2B_x,aB_y\). The
loss without an outside row is
\[a^4|B|^2/4+a^3 U(\xi,a,a^2B_x,aB_y),\qquad
 U(\xi,0,0,0)=2J/\pi ,\] with \(U\) of class \(C^2\) by the kernel
expansion. One opposite row of length \(a^3 b\) at \(\pi+a z\) adds
\[a^6\{b^2/4-b h_\xi(z)/(6\pi)+o(1)\} . \tag{D.6}\] Here \(h_\xi\) is
computed at the limiting matched shape. Convergence holds with two
variable derivatives by the antipodal kernel expansion. The stationary
equations for shape, vector mismatch and outside variables divided
respectively by \(a^3,a^4,a^6\) extend continuously with continuous
variable derivatives. The first is independent of later variables at
zero. The second limits to \(B/2+(0,U_4)\) where \(U_4\) is the
derivative in the last scalar argument at zero. The final equations
limit to the gradient of (D.6) after removing \(a^6\).

At a strict maximum the solution \(b=h(z)/(3\pi)>0\) has diagonal
outside Hessian entries \(1/2,-b h''/(6\pi)>0\) and zero cross term. The
limiting system has triangular derivative with positive definite
diagonal blocks, so the parameter implicit function theorem supplies a
branch for all small positive \(a\). The actual Hessian is positive
definite since scaling each block of coordinates by the inverse square
root of its indicated power makes the mixed blocks tend to zero by
symmetry and the bounded scaled equations. Lemma 1 gives full positive
definiteness. The leading loss is \(2a^3J/\pi>0\). The opposite value
satisfies \(q/a\to-2u(z)<0\), so splitting that row gives all larger
widths with only proportions free locally.

Since \(n+1\le k\), this proves existence in H1. Conversely if no
eligible spline has such a maximum, a sequence violating H1 with widths
at least \(k+1\) would have no opposite row by Lemmas 7 and 8. There are
at most \(k-1\) core rays and one finite ray, all with positive \(q\)
and hence unrepeated. This contradicts the widths. The sequence argument
permits arbitrary varying widths. In the existence direction the same
merged branch works for all splits, although the neighbourhood of
minimality may depend on the proportions. \(\square\)

\subsection{Lemma 10. The three-teacher equations}

H2 holds, and a double root of the cubic is not a spline minimum.

\textbf{Proof.} By Lemma 6 the only nonexact possibility beyond the
centroid is two knots. Translate and dilate to put them at \(0,1\). The
middle teacher is at \(\tau\). Such changes multiply the energy and
\(h\) by positive factors in the corresponding coordinates. The moments
of \((x-\tau)_+\) on the unit interval are \(w^2/2\) and
\(\tau w^2/2+w^3/3\). Multiplication by the inverse Gram matrix with
rows \((4,-6),(-6,12)\) gives fitted intercept \(-w^2\tau\) and slope
\(w^2(1+2\tau)\). Matching the two outer lines therefore gives
\[\begin{gathered}e_1=-u(0)=\tau w^2,\quad e_2=-u(1)=w\tau^2,\quad
 x_1=-e_1/P,\quad x_3=1+e_2/R,\\
 s_1=P+w^2(1+2\tau),\quad s_2=R+\tau^2(1+2w).\end{gathered}\] Thus
\(t=\tau(1+A)/(1+\tau A+wB)\), equivalent to \(g=0\), and conversely
these formulae construct the critical spline.

In endpoint values of the varying line the diagonal entries in (D.4) are
\(1/3-e_i/s_i\) and the off-diagonal is \(1/6\). Write
\(U_1=1+(1+2\tau)A,U_2=1+(1+2w)B\). The diagonals simplify to
\((1+wA)/(3U_1),(1+\tau B)/(3U_2)\). Consequently
\[36 U_1U_2\det J''=4(1+wA)(1+\tau B)-U_1U_2
 =3[1+(w-\tau)d-AB].\] Differentiating \(\tau(1+A)-t(1+\tau A+wB)\) and
substituting the root relation gives \((1+\tau A+wB)g'=1+(w-\tau)d-AB\)
at a root.

The left affine error starts at \(-e_1\) with slope \(w^2(1+2\tau)\) and
the right ends at \(-e_2\) with slope \(-\tau^2(1+2w)\). Thus the
crossings are \(z_-=\tau/(1+2\tau)\) and \(z_+=1-w/(1+2w)\). At both
knots \(h'=3(L_0-R_0)=3\tau^2w^2d\). Integrating \(-12u\) over the two
end triangles adds \(6e_1z_-\) on the left and subtracts \(6e_2(1-z_+)\)
on the right. Dividing by \(3\tau^2w^2\) gives \(d+2/(1+2\tau)\) and
\(d-2/(1+2w)\). Strict decrease between the crossings proves H2.

For the type of a multiple root, return to full scaled span
\(H=x_3-x_1\) and let the two knots be
\(x_2-\lambda\tau,x_2+\lambda w\). Allow the inner line to vary
independently of the endpoints, with the two exterior student lines
fixed. The resulting half integrated squared error has a positive
definite line block. For a fixed line its endpoint derivatives are
differences of adjacent half squared errors. At continuity both endpoint
second derivatives are \(s_i e_i\lambda>0\) and the cross derivative is
zero, by the slope jumps. Thus eliminating endpoints recovers the
continuous problem by local minimization. Eliminating the line by
projection instead preserves the same local minimum test, since in
either case the full function is bounded below locally by its minimized
value with equality at the candidate.

Put \(d_1=tH/\lambda-\tau,d_2=(1-t)H/\lambda-w\). After projection the
exterior error magnitudes less the inner ones in gap units are
\[U=P d_1-e_1,\qquad V=R d_2-e_2 .\] Factoring the differences of
squares, the derivatives in \(\lambda,\tau\) are a common positive
factor times
\[-\tau c_1 U-w c_2 V,\qquad \lambda(-c_1 U+c_2 V), \tag{D.7}\] where
\(c_i\) are the positive sums of the two error magnitudes in gap units.
Both \(U,V\) decrease strictly in \(\lambda\). Thus the first equation
eliminates \(\lambda\) with positive curvature at a root, where
\(\lambda=H/(1+\tau A+wB)\). Along this equation
\(V=-\tau c_1 U/(w c_2)\). The second expression in (D.7), giving the
derivative in \(\tau\), is therefore a positive smooth multiple of
\[-(1-t)U/P+t V/R=g(\tau).\] A double root gives no minimum and a triple
root gives a strict one since the cubic leading coefficient is
\((1-t)/P+t/R>0\). \(\square\)

\subsection{Lemma 11. The first angular correction}

With two core rays and one opposite ray, set
\[l=a(x_2-\lambda\tau),\quad r=l+\epsilon,\quad
 \epsilon=a\lambda,\qquad \theta=\pi+l+\epsilon z,\qquad m_{\rm opp}=a^3 b .\]
Near a limiting cubic root with an interior opposite point, stationarity
implies
\[0=g(\tau)+\epsilon C_0 d\left(\frac{1-t}{P}+\frac{t}{R}\right)+O(\epsilon^2),
 \qquad C_0=\frac{\tau^2w^2}{2\pi}. \tag{D.8}\] At a strict maximum of
\(h\), after local minimization in the other variables the first
derivative in \(\tau\) is a positive factor times the right side of
(D.8) with an additional \(O(\epsilon|g|)\) error. The error terms may
be differentiated as specified below.

\textbf{Proof.} Use the frame at \(l\). With \(d_i\) as in Lemma 10 the
two exterior teacher tails have widths \(\epsilon d_i\). In the exterior
equation of Lemma 4, \(M_{yy}=1-2\epsilon/\pi+O(\epsilon^3)\) and
\(M_{xy}=O(\epsilon^2)\). Integrating the tails gives vertical moment
\(\epsilon^2(Rd_2^2-Pd_1^2)/2+O(\epsilon^4)\) and horizontal moment
\(O(\epsilon^3)\). The opposite feature on the exterior, in local angle
\(s\in[\epsilon,\pi]\), is \(\sin(s-\epsilon z)\). Its vertical moment
is \(O(\epsilon)\) before multiplication by length. Consequently
\[(D_0)_y=\frac{\epsilon^2}{\pi}(Rd_2^2-Pd_1^2)(1+\epsilon/\pi)+O(\epsilon^4),
 \qquad (D_0)_x=O(\epsilon^3). \tag{D.9}\] The exterior values at
\(l+\pi,r\) are \(2P\sin(\epsilon d_1)+(D_0)_y+O(\epsilon^4)\) and
\(2R\sin(\epsilon d_2)-D_0\cdot v(r)+O(\epsilon^4)\). The inner residual
divided by \(2\epsilon\) is the negative of the fitted unit-gap error of
Lemma 10 up to \(O(\epsilon^2)\) uniformly. Indeed the outer teachers
give sinusoids, the middle absolute sine divided by \(\epsilon\) differs
from \(|x-\tau|\) by \(O(\epsilon^2)\), and the scaled projection basis
differs from \(1,x\) by that order. The opposite contribution after
division is \(O(a^3)\). Thus the two exterior minus interior differences
divided by \(2\epsilon\) are
\[\widehat U=U-\epsilon W+O(\epsilon^2),\qquad
 \widehat V=V+\epsilon W+O(\epsilon^2),\qquad
 W=(Pd_1^2-Rd_2^2)/(2\pi). \tag{D.10}\] Continuity makes both zero, so
\(W=C_0d+O(\epsilon)\). Taking the combination in Lemma 10 proves (D.8).

For the minimum assertion we justify the elimination independently of
continuity. Use the independent intervals of Section B.4, with the
opposite row retained. For arbitrary vectors \(C,D_0\) define
\[\begin{gathered}4\pi\Phi=\pi|D_0|^2/2+\int_l^r q_I^2+\int_r^{l+\pi}q_E^2,\\
 q_I=\sum p_j|\sin(s-ax_j)|-a^3 b|\sin(s-\theta)|-C\cdot v(s),
 \quad q_E=2G-D_0\cdot v .\end{gathered}\] For actual core vectors \(C\) is right
minus left and \(D_0\) fixes their sum. This is an invertible affine
change at fixed opposite row. For fixed coefficients and fixed physical
opposite row the endpoint derivatives of \(4\pi\Phi\) are differences of
adjacent squares. At continuity the endpoint block is diagonal with
entries \(4r_i q(t_i)>0\) by the downward jumps \(-2r_i\). Locally
minimizing in endpoints therefore recovers actual loss. Conversely a
stationary pair of endpoints with both adjacent values positive gives
continuity, hence the reconstructed vectors lie along the prescribed
lines by subtracting the expressions for \(q\). Their orientations and
positive lengths follow from the limiting jumps. More explicitly, on the
left the derivative of \(q_I\) less that of \(q_E\) at the matching
lifts is minus twice the reconstructed left vector projected on
\(e(l)\), and likewise on the right with the pieces exchanged. The
scaled residuals converge piecewise with their slopes at the endpoints
to the fitted and exterior pieces, so these projections tend to
\(s_i>0\) at the root.

Minimizing instead in \(C,D_0\) gives a positive definite quadratic
block and the two projections already used. Call the minimized value
\(\Psi\). The equivalence of the two local minimum tests follows as in
Lemma 10. At fixed physical opposite row the endpoint derivatives are
unchanged by this minimization. Hence (D.7) holds with hats and with
\(c_i\) now the sums of the adjacent \(q\) values divided by
\(2\epsilon\), up to a common positive factor of order \(a^3\). This
also holds after stationary elimination of \(b,z\), since their
derivatives then vanish.

Here are the regularity and scale details of that elimination. The inner
Gram matrix in the variable \(x=(s-l)/\epsilon\) for
\(\cos(\epsilon x),\sin(\epsilon x)/\epsilon\) is nonsingular through
zero. The exterior matrix \(I_2+M_E\) is uniformly invertible. After
projection the terms involving \(b\) are quadratic. Their linear
coefficient is \(O(a^6)\) since inner height, test height and width are
\(O(a)\), and the same bounds hold on the exterior teacher tails. The
exterior correction pairs (D.9) with an opposite test having vertical
moment \(O(a)\) and bounded horizontal moment. The quadratic coefficient
divided by \(a^6\) tends to \(1/4\) since the inner contribution
vanishes and the minimized exterior numerator for the limiting test
\(H(s)=\sin s\) is
\[4\int_0^\pi H^2-(4/\pi)\left|\int_0^\pi Hv\right|^2=\pi .\] These
expansions have two continuous variable derivatives after rescaling.
Indeed on the tails one substitutes the distance divided by
\(\epsilon\), and in the inner projection all integrals of one absolute
sine split smoothly at its interior corner. For the product of two
absolute sines the change from using the same sign on both factors is an
integral between the corners. Substitution \(x=\tau+(z-\tau)y\) gives
\(|z-\tau|^3\) times a smooth factor after the two sine factors are
divided by \(\epsilon\). This is \(C^2\) through coincidence. Endpoint
values involve only single-corner projections, so (D.10) holds with
bounded first derivatives of the scaled remainders.

At the limiting root the linear coefficient divided by \(a^6\) tends to
\(-\lambda^3 h(z)/(6\pi)\) with \(h\) in unit-gap coordinates. To see
this, set \(b=0\) at the root and its limiting \(\lambda\). The endpoint
mismatches are \(O(a^2)\) by (D.10), and the reconstructed vector
projections tend to \(s_i\) as above. Thus their directions differ from
the endpoints by \(O(a^2)\). With these vectors fixed, the true
absolute-sine expression differs from the independent one only in strips
of width \(O(a^2)\) by \(O(a^2)\) there. Differentiating in physical
opposite length with the core fixed pairs this error against a bounded
test, costing \(O(a^4)\). The coefficient derivatives from changing
\(D_0\) vanish by minimization. The true correlation has the cubic limit
of (D.6), proving the claim.

Thus the \(b,z\) equations divided by \(a^6\) at a strict maximum have a
positive definite limiting derivative as in Lemma 9. They eliminate
these variables with bounded first derivatives near the root. The
remaining \(\lambda\) equation divided by \(a^3\) has positive
derivative at the limiting root by (D.7), so eliminates \(\lambda\) with
positive curvature. Along it \(\widehat V=-\tau c_1\widehat U/(w c_2)\).
The remaining derivative is a positive factor times
\[-(1-t)\widehat U/P+t\widehat V/R
 =g+\epsilon W((1-t)/P+t/R)+O(\epsilon^2). \tag{D.11}\] The relation and
(D.10) give \(U,V=O(|g|+a)\), with derivatives \(O(|g'|+|g|+a)\) by
solving the two linear combinations with smooth bounded weights and
determinant bounded away from zero. Therefore replacing \(W\) by
\(C_0d\) costs \(O(a|g|+a^2)\) in (D.11), with derivative
\(O(a|g'|+a|g|+a^2)\). This proves the claimed control. \(\square\)

\subsection{Lemma 12. The symmetric triple and H3}

For the symmetric triple the threshold is \(\rho_*\), with equality on
the global side.

\textbf{Proof.} Divide all lengths by \(\rho\), which rescales the loss
under an invertible linear change of student variables. Then
\(P=R=1/\rho,t=1/2,H=2\) and \[g=(\tau-1/2)(1-\rho\tau w).\] Below four
the central root has positive derivative and \(d=0\), so Lemma 9
applies. At four this root still has a strict maximum of \(h\). Write
\(\delta=\tau-1/2\). Then \(g=4\delta^3,d=-8\delta,C_0(1/2)=1/(32\pi)\)
and the limiting gap length is one. The eliminated length is
\(1+O(|\delta|+a)\) by (D.10), (D.11) and the length equation. Hence the
derivative up to a positive factor is
\[4\delta^3-a\delta/\pi+O(a\delta^2+a^2).\] By Lemma 11, substituting
\(\delta=\sqrt a\,v\) and dividing by \(a^{3/2}\) gives convergence with
one derivative on bounded intervals to \(4v^3-v/\pi\). Its outer roots
have strictly positive derivative. Thus two strict minima occur at
\[\tau=\tfrac12\pm\sqrt{a/(4\pi)}+o(\sqrt a).\] The eliminated blocks
are positive definite, so the positive curvature in the final variable
gives positive definiteness of the full independent Hessian by
completing squares, and hence of the actual planar Hessian by endpoint
elimination. Lemma 1 extends this to all dimensions and permits
splitting because \(q<0\) at the opposite row. The loss is positive by
the nonexact limiting spline.

Above four the central root has negative derivative. The two asymmetric
roots satisfy \(\tau w=1/\rho\) and have positive derivatives. For the
smaller one put \(v_0=w-\tau=\sqrt{1-4/\rho}\). Then
\(A=w/\tau,B=\tau/w,d=\rho v_0\), and the active maximum test reduces to
\[\frac{4v_0}{1-v_0^2}<\frac2{2+v_0}
 \quad\Longleftrightarrow\quad 3v_0^2+4v_0-1<0 .\] The endpoint
\(v_0=(\sqrt7-2)/3\) gives \(\rho_*\). Reflection gives the other root.
Lemma 9 therefore covers \(4<\rho<\rho_*\). Above the threshold Lemma 8
excludes all opposite rays because the strict failure leaves no
stationary point with \(u\ge0\). The centroid has \(u<0\) inside the
teacher hull. The width count of H1 applies.

At equality the only remaining candidate up to reflection is
\(z_+=1-w/(1+2w)\) at the smaller root \(\tau_0\). By Lemma 8 there is
just one opposite direction after merging, regardless of its original
multiplicity. For the actual residual let \(C_{\mathcal R}\) be twice
its correlation with a variable unit feature. For \(s=l+\epsilon z\),
\[C_{\mathcal R}'(\pi+s)=-D_0\cdot v(s)-(2/\pi)\int_s^r q(t)\cos(t-s)\,dt .\]
Indeed \(C_{\mathcal R}'(t)=2F(t)\cdot v(t)\) and \(F(r)=0\).
Stationarity requires this derivative to vanish at the opposite row. The
minimum over a fixed small neighbourhood of the crossing, after
multiplication by \(\pi/(\epsilon^2\tau^2w^2)\), is
\[d-\frac{2}{1+2w}+\frac{\epsilon}{\pi}d(1+\tau A+wB)+O(\epsilon^2). \tag{D.12}\]
To verify this, (D.10) at continuity gives
\(Pd_1=e_1+\epsilon C_0d+O(\epsilon^2)\) and
\(Rd_2=e_2-\epsilon C_0d+O(\epsilon^2)\). Squaring yields
\[Pd_1^2-Rd_2^2=\tau^2w^2d\{1+\epsilon(\tau A+wB)/\pi\}+O(\epsilon^2).\]
In (D.9) the horizontal component contributes only \(O(\epsilon^4)\)
before normalization. The integral term after normalization equals
\(4\int_z^1 u(x)\,dx/(\tau^2 w^2)+O(\epsilon^2)\) uniformly, using the
unit-gap fitted error at the current \(\tau\). The main term is
minimized at the current right crossing and equals \(-2/(1+2w)\) there.
Uniform error controls the minimum even if its location moves. This
proves (D.12).

By (D.8),
\[\tau-\tau_0=-\epsilon\,\rho_* C_0(\tau_0)d(\tau_0)/g'(\tau_0)+O(\epsilon^2).\]
The leading coefficient is negative. The derivative of \(d-2/(1+2w)\) is
\(-2\rho_*-4/(1+2w)^2<0\). Thus the shift raises the minimum by a
strictly positive multiple of \(\epsilon\), and the explicit correction
in (D.12) also raises it. So no opposite ray near this crossing is
stationary, which excludes the remaining candidate. This argument also
excludes a repeated ray with zero \(q\). With at most two unrepeated
core rays and one unrepeated finite ray, widths at least four are
excluded along every positive-loss sequence. \(\square\)

\subsection{Lemma 13. A finite-angle minimum and H4}

A positive definite critical spline with a nondegenerate local maximum
on \(0<g<\pi\) of \[M_f(g)=c(g)/\sqrt{D_f(g)},\qquad
 D_f=1-K(g)^2-K'(g)^2\] gives a strict positive-loss minimum with one
additional finite ray.

\textbf{Proof.} Use Lemma 9's core coordinates. At a fixed limiting
matched shape put \(H_\xi=\sum p_j x_j^2-\sum s_i y_i^2\). Taylor
expansion in the core angle, expressing the mass and first moment
differences by the two components of \(a^2 B\), gives
\[a^{-2}C_*(g)=p(g)\cdot B+\tfrac12 (K+K'')(g)H_\xi+o(1),
 \qquad p(g)=(K(g),-K'(g)).\] This holds with two variable derivatives
locally since the finite angle stays away from both ends. A ray of
length \(a^2 b\) adds \(a^4 b^2/4-a^2 b C_*(g)/2\). At fixed shape the
order-four polynomial in \(B\) from the core alone is
\(|B|^2/4+B_y U_4\), up to constants, by Lemma 9. At the critical shape
its minimizer is \((0,(R_0-L_0)/\pi)\). Indeed the core-only equations
in Lemma 9 give a stationary branch, and the exterior equation of Lemma
4 gives exactly this limit. Hence (D.5) gives the coefficient at the
minimizing \(B\). Completing the square in \(B\) shifts its minimizer by
\(b p(g)\) and leaves, up to constants, \[b^2D_f/4-b c/2 .\] Here
\(\pi^2 D_f=N=\pi^2-(\pi-g)^2-\sin^2g-2(\pi-g)\sin g\cos g\) is positive
because \(N(0)=0\) and \(N'=4(\pi-g)\sin^2 g\). Eliminating
\(b=c/D_f>0\) gives \(-M_f^2/4\). Thus at the indicated maximum the
whole order-four block is positive definite. The shape equation has
order three and the remaining equations order four, with a triangular
limiting derivative and positive definite diagonal blocks as in Lemma 9.
This gives a strict minimum in every dimension.

For the smaller asymmetric root in Lemma 12 the ratio
\(L_0/R_0=A/B=w^2/\tau^2\) tends to infinity as \(\rho\to\infty\). After
multiplication by \(\pi/L_0\) the function \(M_f\) tends locally with
two derivatives to \(g\sin g/\sqrt N\). Differentiating and using \(N'\)
gives
\[N^{3/2}(g\sin g/\sqrt N)'=(g^2-\sin^2g)\{\sin g+(2\pi-g)\cos g\}.\]
The bracket decreases from \(2\pi\) to \(-\pi\) with derivative
\(-(2\pi-g)\sin g<0\). Its simple zero gives a nondegenerate maximum
continuing to sufficiently large fixed \(\rho\). The two core rays and
the finite ray give a width-three spurious minimum, proving H4.
\(\square\)

\subsection{Lemma 14. The double root and H5}

For both data in H5 every nonexact spline minimum satisfies the
regularity conditions and gives no maximum of \(h\). The first data
admit spurious minima at every width \(m\ge3\). For the second the
double root is eligible and gives a strict maximum of \(h\), but every
local minimum at every width \(m\ge4\) is global.

\textbf{Proof.} For the first data substitution gives
\[g(\tau)=\left((1-t)/P+t/R\right)(\tau-1/5)^2(\tau-21/25).\] At
\(21/25\) the derivative is positive and \(d=-159/10\) fails the
crossing test strictly. The centroid has no common zero of \(h',u\) by
Lemma 7 and its strict negative error inside the teacher hull. These are
all the nonexact minima, since the double root is excluded by Lemma 10.
Neither gives a maximum of \(h\).

At \(\tau_0=1/5\) one has \(A=3/2,B=19/21,d=25/42\), strictly between
the two bounds in H2. Thus Lemma 11 applies. Write
\(\lambda_0=H/(1+\tau_0 A+wB)\) at this root. Substitution
\(\tau=\tau_0+\sqrt a\,v\) in (D.11) and division by \(a\) gives
convergence with one derivative on bounded intervals to
\[\tfrac12g''(\tau_0)v^2+
 \lambda_0 C_0(\tau_0)d(\tau_0)((1-t)/P+t/R).\] The quadratic
coefficient is negative and the constant is positive. The negative zero
is simple with positive derivative. The resulting minimum has positive
definite planar Hessian by the two eliminations of Lemma 11, positive
loss by its limiting spline and strictly negative \(q\) at the opposite
ray. Lemma 1 gives a strict width-three minimum in every dimension and a
minimum at each larger width by splitting.

For the second data \[g(\tau)=\tfrac{175}{31}(\tau-1/5)^2(\tau-27/35).\]
At \(27/35\) one has \(d=-780/49\) and the crossing test fails strictly.
As before, the centroid and this root are all the nonexact minima. At
\(1/5\) one has \(A=3/4,B=29/27,d=-35/108\), strictly between the two
bounds in H2. Consider a sequence of positive-loss minima at widths at
least four. By Lemmas 6 and 8 it has an opposite ray, since the core
rays and a finite ray are unrepeated. The ray can only occur at the
double root, and it is unique after merging. Near this root \(g\le0\),
while the second term in (D.8) is at most \(-c\epsilon\) with \(c>0\).
Thus (D.8) fails for small \(a\). This proves H5. \(\square\)

%% file: appE.tex
\section{Proof of Theorem~\ref{thm:explicit}: explicit angles}
\label{app:explicit}
\subsection*{Theorem}

Let \(D\ge2\) and let \(X\) in \(\mathbb R^D\) have a rotationally
invariant distribution with \(0<\mathbb E|X|^2<\infty\). In a fixed
orthonormal plane write \(e(t)=(\cos t,\sin t)\) and \(v(t)=e'(t)\).
Angles are in radians. For \(a,\rho>0\) let the teacher pairs of lengths
and angles be \(\mathcal T=\{(1,-a),(\rho,0),(1,a)\}\). With
\(\sigma(u)=u_+\), set
\[f^*(X)=\sum_{(p,b)\in\mathcal T}p\sigma(e(b)\cdot X),\qquad
 f_W(X)=\sum_{i=1}^m\sigma(w_i\cdot X),\qquad
 \mathcal L(W)=\tfrac12\mathbb E(f^*(X)-f_W(X))^2 .\] All output weights
are one. Local minimality is in \((\mathbb R^D)^m\) with no constraints
on the rows.

For every integer \(m\ge3\) a local minimum of positive loss exists in
each of the following ranges.

\begin{longtable}[]{@{}ll@{}}
\toprule\noalign{}
Angle & Middle mass \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(0<a\le .01\) & \(.1\le\rho\le4.16\) \\
\(0<a\le .001\) & \(.1\le\rho\le4.19\) \\
\(0<a\le .00001\) & \(.1\le\rho\le4.194\) \\
\end{longtable}

For every integer \(m\ge4\) every local minimum is global when
\[0<a\le .00002,\qquad 4.195\le\rho\le4.8 .\] At every width considered
the global loss is zero, by copying the three teachers and splitting any
row into positive multiples with the same sum.

\subsection{Existence}

\paragraph{Identities at a fixed angle}

Normalize \(\mathbb E|X|^2=D\). This multiplies the loss by a positive
constant since its integrand is homogeneous of degree two. The same
angular integration permits standard Gaussian input. By Appendix D,
Lemma 1, every local minimum lies in the teacher plane and at positive
loss has no zero row. For planar nonzero rows \(w_i=s_i e(t_i)\) write
\[\begin{aligned}
 T_*&=\sum_{\mathcal T}p e(b),\qquad D_0=T_*-\sum_i w_i,\\
 q(t)&=\sum_{\mathcal T}p|\sin(t-b)|-\sum_i s_i|\sin(t-t_i)|,\\
 F(t)&=\mathbb E[(f^*-f_W)X1_{\{e(t)\cdot X>0\}}].
\end{aligned}\] The identities of Appendix D, Lemma 1 are
\[\begin{gathered}2(f^*-f_W)(v(t))=q(t)+D_0\cdot v(t),\qquad
 4\pi\mathcal L=\pi|D_0|^2/2+\int_l^{l+\pi}q^2,\\
 \pi F'=qv,\qquad F(t)+F(t+\pi)=D_0/2 .\end{gathered}\] At stationarity
\(F(t_i)=0\). Taking the radial component equates the sums of length
times \(K(g)\) for teachers and students, where \(g\in[0,\pi]\) is
angular distance from \(t_i\) and twice the unit feature inner product
is \[K(g)=\frac{\sin g+(\pi-g)\cos g}{\pi}.\] Throughout,
\(3.14<\pi<22/7\).

\paragraph{Projection on a short interval}

On an interval of length \(0<h<\pi\) with equal endpoint forces, \(q\)
is orthogonal to the span of cosine and sine. Each corner therefore
contributes its signed weight times the residual of its absolute sine
after orthogonal projection off this span. Terms without interior
corners are sinusoids and disappear.

Take \(0<h\le .41\), write the interval as \([0,h]\) and set \(x=t/h\).
For a unit corner at \(b=h\xi\), \(0\le\xi\le1\), write \(R_\xi(x)\) for
the residual divided by \(2h\), suppressing \(h\). Put \(w=1-\xi\). The
corresponding affine projection residual of \((x-\xi)_+\) is
\[P_\xi(x)=\xi w^2-w^2(1+2\xi)x+(x-\xi)_+ .\] Direct integration gives
zero moments against \(1,x\). The values at \(0,\xi,1\) are
\(\xi w^2,-2\xi^2w^2,w\xi^2\), so \(\|P_\xi\|_\infty\le4/27\).

For the exact projection use the Gram inversion in Appendix D, Lemma 4.
Subtract the continuation from the right, leaving \(2\sin(b-t)1_{t<b}\)
with moments \(b\sin b,\sin b-b\cos b\). The Gram matrix is
\[\frac12\begin{pmatrix}h+\sin h\cos h&\sin^2 h\\ \sin^2 h&h-\sin h\cos h\end{pmatrix}.\]
Subtracting the fitted cosine coefficient at zero and dividing by \(2h\)
gives, with \(\operatorname{sinc}(t)=\sin(t)/t\) extended by one,
\[R_\xi(0)=\frac{h(h-b)\sin b-b\sin h\sin(h-b)}{h(h^2-\sin^2 h)}
 =\xi w\,\frac{\operatorname{sinc}(\xi h)-\operatorname{sinc}(h)\operatorname{sinc}(wh)}
 {1-\operatorname{sinc}^2(h)} .\] For independent uniforms \(U,V\) on
\([-1,1]\) put \(f(s,t)=\cos(h(s-wt))\). The numerator of the last
fraction is \(\mathbb E[f(U,U)-f(U,V)]\). Symmetrizing gives
\[\frac{wh^2}{2}\mathbb E\int_U^V\int_U^V\cos(h(s-wt))\,ds\,dt .\] The
expected area of the square is \(2/3\). For the integrand \((s-wt)^2\)
the expected integral is
\[(1+w^2)\mathbb E[(V-U)(V^3-U^3)]/3-w\mathbb E[(V^2-U^2)^2]/2
 =2(1+w^2)/15-4w/45 .\] Thus the numerator lies between \(wh^2/3\) times
\(1-h^2(1/10-w/15+w^2/10)\) and \(wh^2/3\). The denominator is the
numerator for \(w=1\). The quadratic coefficient is at most \(2/15\) and
\((2/15)/(1-2(.41)^2/15)<.137\). Hence
\[R_\xi(0)=\xi w^2(1+\theta),\qquad |\theta|\le .16h^2 .\] Reflection
gives the other endpoint. At endpoint corners both residuals vanish
identically.

The difference \(R_\xi-P_\xi\) has continuous derivative since both
jumps are one at an interior corner. Off it the second derivative of the
difference is \(-h^2R_\xi\). Linear interpolation, whose error for
bounded second derivative is at most one eighth of its bound on the unit
interval, gives for \(M_h=\|R_\xi\|_\infty\)
\[\|R_\xi-P_\xi\|_\infty\le h^2(.16(4/27)+M_h/8),\qquad
 M_h\le\frac{(4/27)(1+.16h^2)}{1-h^2/8}<.17 .\] For \(h\le .021\) this
gives \(M_h<.16\) and \(\|R_\xi-P_\xi\|_\infty\le .07h^2\). The
derivative error is at most \((.32(4/27)+.16)h^2<.21h^2\) by bounding
its mean by the endpoint errors and its oscillation by the integral of
the absolute second derivative.

We also use the convexity argument of Appendix D, Lemma 2. On a gap of
length below \(\pi\) centred at \(c\), divide by \(\cos(t-c)>0\) and use
\(\tan(t-c)\) as abscissa. Sinusoids become affine and absolute sines
and positive parts of sinusoids become convex. A nonzero continuous
function with both sinusoidal moments zero must change sign at least
twice. Otherwise a constant or an affine function through the transition
in these coordinates gives a sinusoidal test with strictly positive
pairing after choosing its sign. For a convex plot this implies positive
endpoints with two crossings.

Pairing such a residual with any test convex in this plot gives a
nonnegative integral. Subtract the sinusoid interpolating the test at
the crossings. The test lies below its chord between them and above its
continuation outside, and the sinusoid pairs to zero.

\paragraph{Minimization in two vector variables}

Take forward angles \(l=-\epsilon\tau\), \(r=\epsilon w\) with
\(w=1-\tau\), and a third row of length \(s\) at \(\pi+n\),
\(n=l+\epsilon z\). Suppose \(-a<l<0<r<a\), \(0<z<1\), \(s\ge0\). Use
the independent intervals of Appendix D, Lemma 11. For free planar
vectors \(C,D_0\) set \(I=[l,r]\), \(E=[r,l+\pi]\) and \[\begin{aligned}
 \mathcal A&=\pi|D_0|^2/2+\int_I q_I^2+\int_E q_E^2,\\
 q_I(t)&=\sum_{\mathcal T}p|\sin(t-b)|-s|\sin(t-n)|-C\cdot v(t),\\
 q_E(t)&=2(f^*(v(t))-s\sin(t-n))-D_0\cdot v(t).
\end{aligned}\] For actual forward vectors \(C\) is right minus left and
\(D_0\) is the mismatch. Then \(\mathcal A=4\pi\mathcal L\) by the
identities above and inactivity of the forward gates on \(E\).

Minimize \(\mathcal A\) in \(C,D_0\) and call the value \(\Psi\). The
first block has a nonsingular Gram matrix and the second has the extra
positive term \(\pi|D_0|^2/2\). The solutions depend continuously on the
parameters and give \[\int_I q_Iv=0,\qquad \int_E q_Ev=\pi D_0/2,\qquad
 R(x)=q_I(l+\epsilon x)/(2\epsilon)=\rho R_\tau(x)-sR_z(x).\] Indeed the
outer teachers have no corner in \(I\). Put
\[J=\pi^{-1}\int_I vv^T,\quad T_0=2\epsilon^{-2}\int_E f^*(v)v,\quad
 B_0=\pi D_0/\epsilon^2,\quad N=B_0-4\int_0^z R(x)v(l+\epsilon x)\,dx .\]
Writing \(\mathbf1\) for the identity, \(\int_E vv^T=\pi(\mathbf1/2-J)\)
and \(\sin(t-n)=-e(n)\cdot v(t)\) give
\[B_0=(\mathbf1-J)^{-1}\{T_0+(\pi s/\epsilon^2)(\mathbf1-2J)e(n)\}.\]

Let \(I_i,E_i\) be the inner and exterior endpoint values divided by
\(2\epsilon\), in left and right order, using \(l+\pi\) on the exterior.
Write \(c_i=E_i+I_i\), \(U_i=E_i-I_i\). Then
\[\frac{d\Psi}{4\epsilon^2}=c_1U_1\,dl-c_2U_2\,dr+
 \tfrac12(N\cdot e(n)\,ds+sN\cdot v(n)\,dn).                 \tag{E.1}\]
The coefficient derivatives vanish by minimization. At fixed physical
\(s,n\) the moving endpoints give \(q_E(l+\pi)^2-q_I(l)^2\) and
\(q_I(r)^2-q_E(r)^2\). For \(d(se(n))=e(n)\,ds+sv(n)\,dn\) the exterior
differential is \(4\int_E q_Ev\cdot d(se(n))\). On \(I\) the sign of
\(e(n)\cdot v(t)\) changes at \(n\), giving
\(-4\int_l^n q_Iv\cdot d(se(n))\) by the zero moment. These
differentiations follow by splitting at the corners, where the moving
boundary terms cancel by continuity. At zero mass use the right
derivative.

\paragraph{The compact sets and rational inequalities}

Put \(p=\tau w\), \(\eta=w-\tau\), \(B=a/\epsilon=(1+\rho p)/2+u\),
\(d_1=B-\tau\), \(d_2=B-w\). Subdivide each mass band in the table into
consecutive closed intervals \([L,H]\) of width \(.001\) from its left
endpoint. For \(\rho\in[L,H]\) and \(0<a\le\alpha\) use the box
\[|\eta|\le v_b,\qquad |u|\le b,\qquad 1-Z\le z\le Z,\qquad 0\le s\le2\rho a^3 .\]

\begin{longtable}[]{@{}llllll@{}}
\toprule\noalign{}
\(\alpha\) & Mass band & \(v_b\) & \(b\) & \(Z\) & Intervals \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
.01 & .1 to 3.8 & \(.01L\) & \(.013L\) & .71 & 3700 \\
.01 & 3.8 to 4.1 & .19 & .02 & .72 & 300 \\
.01 & 4.1 to 4.16 & .212 & .02 & .724 & 60 \\
.001 & 4.16 to 4.19 & .2145 & .02 & .725 & 30 \\
.00001 & 4.19 to 4.194 & .21515 & .005 & .7255 & 4 \\
\end{longtable}

The following finite rational inequalities are given with their uses.
The finite inequalities are verified by the function \textbf{certify} in
\url{cone_explicit.py}, with one evaluation of \textbf{check\_box} for
each of the \(4094\) intervals. All decimal constants in the
inequalities denote rationals.

Write \(P=3.14\), \(j=(1-v_b)/2\), \(k=1-j\), \(t=jk\) and
\[\begin{gathered}B_-=(1+Lt)/2-b,\quad B_+=(1+H/4)/2+b,\\
 h=\alpha/B_-,\quad m_0=2H\alpha^3,\quad d=B_+-j,\quad d_-=B_--k .\end{gathered}\] The
first tests are
\[\begin{gathered}0<d_-\le d<1,\quad 0<h<.021,\quad 0<v_b<.216,\quad t>.238,\\
 k<Z<1-k/(1+2k),\quad 1-Z\le .29 .\end{gathered}\] Thus \(j\le\tau,w\le k\),
\(t\le p\le1/4\), \(B_-\le B\le B_+\), \(d_-\le d_i\le d\). This proves
the required strict angle order. We have \(\epsilon\le h\) and
\[0\le s/\epsilon^i\le 2H\alpha^{3-i}B_+^i\qquad (0\le i\le3)\] by
\(s\le2\rho a^3\) and \(\epsilon=a/B\). The continuous function \(\Psi\)
attains a minimum on the box.

Define \[\begin{aligned}
 T&=2d^2,\quad Y=1/(1-h/P),\quad W=v_b(H/4+2b),\\
 V_0&=Th^2((1+d)^2/2+d^2/12+.1),\quad V=V_0+4m_0B_+/\alpha,\\
 E_0&=.07Hh^2+.16m_0,\quad A=d^3h^2/6+E_0+hV/(2P)+m_0,\\
 F_0&=V_0+2m_0+4(E_0+.08Hh^2),\quad G=(WY+.64H+F_0)m_0/2 .
\end{aligned}\] Projection gives \(\|R-\rho P_\tau\|_\infty\le E_0\). To
estimate \(B_0\) put
\[M=\frac{d_2^2-d_1^2}{1-\epsilon/\pi}=\frac{-\eta(\rho p+2u)}{1-\epsilon/\pi},\qquad |M|\le WY .\]
For \(t'\in I\) we have
\[|B_0\cdot v(t')-M|\le V,\qquad |B_0\cdot v(n)-M|\le V_0+2m_0 .\]
Indeed the two tails in \(T_0\) have unsigned integrated weights
\(2(1-\cos(\epsilon d_i))/\epsilon^2\) between
\(d_i^2-d_i^4\epsilon^2/12\) and \(d_i^2\) by the cosine bounds. Reverse
the left normals and use a minus sign.

In the Neumann series for \((\mathbf1-J)^{-1}\) the term with \(i\)
insertions of \(J\) has weight \(\gamma^i\),
\(\gamma=\epsilon/\pi<.007\), times an average of products of cosines.
The separation of the tail normal from the first inner normal is at most
\((1+d)\epsilon\), and each of the other \(i\) separations is at most
\(\epsilon\). Telescoping costs at most \(\epsilon^2((1+d)^2+i)/2\).
Replacing all products by one and the weights by \(d_i^2\) gives \(M\).
With \(C_0=(1+d)^2/2+d^2/12\le25/12\), the error is at most
\[Th^2\left(\frac{C_0}{1-\gamma}+\frac{\gamma}{2(1-\gamma)^2}\right)
 \le Th^2(C_0+.1)=V_0 .\] The mass matrix is
\((\mathbf1-J)^{-1}(\mathbf1-2J)=\mathbf1-(\mathbf1-J)^{-1}J\). Since
\(\|Je(n)\|\le\epsilon^2/\pi\), projection of the mass term costs at
most \(\pi s/\epsilon+Ys\le4m_0B_+/\alpha\) using \(Yh<4-22/7\). At
\(n\) only \(Ys\le2m_0\) remains. Thus
\[\left|N\cdot v(n)-\left(M-4\rho\int_0^z P_\tau\right)\right|\le F_0,\qquad
 |H_s|\le G,\qquad H_s=sN\cdot v(n)/2 .\] Here replacing the cosine in
the inner integral by one costs at most \(.08Hh^2\) before
multiplication by four, since \(|P_\tau|<.16\).

For \(t_1=l,t_2=r\), using the upper sign on the left,
\[E_i=\frac{\sin(\epsilon d_i)}{\epsilon}
 \ \pm\frac{\epsilon}{2\pi}B_0\cdot v(t_i)-s\frac{\sin|t_i-n|}{\epsilon}.\]
Subtracting \(\rho P_\tau(i-1)\) from \(d_i\) gives
\(u\pm\eta(1-\rho p)/2\). Hence with
\(D'=\eta(1-\rho p)/2+\epsilon M/(2\pi)\), \[|U_i-(u\pm D')|\le A,\qquad
 |c_i-(2\rho P_\tau(i-1)+u\pm D')|\le A .\] The costs are \(d^3h^2/6\)
for sine, \(E_0\) for the inner projection, \(hV/(2P)\) for the mismatch
and \(m_0\) for the third row.

The rational tests \[\begin{aligned}
 C_*&=\min(d_--h(YW+V)/6-d^3h^2/6-m_0,\ Lt j-E_0)>0,\\
 Lt(1+2k)(1-k/(1+2k)-Z)/2&> E_0
\end{aligned}\] give \(E_i,I_i\ge C_*\) and \(R(z)<0\). Indeed
\(2\pi>6\) and \(P_\tau(i-1)\ge tj\). The zeros of \(P_\tau\) are
\(\tau/(1+2\tau)\) and \(1-w/(1+2w)\). Each allowed \(z\) is between
them at distance at least \(1-k/(1+2k)-Z\) from both. The slope
magnitudes are \(w^2(1+2\tau)\) and \(\tau^2(1+2w)\). Both are at least
\(j^2(1+2k)\ge t(1+2k)/2\) since \(x^2(3-2x)\) increases on \([0,1]\)
and \(2j\ge k\).

\paragraph{The four coordinates at a box minimum}

\textbf{Mass.} At \(s=0\) each tail in \(T_0\) pairs negatively with
\(e(n)\), with magnitude per unit weight at least
\(\sin((1-Z)\epsilon)>.27\epsilon\). The inverse correction costs at
most \(Y\epsilon^2/\pi<.01\epsilon\) by symmetry of \(J\). The rational
tests here are \(1-Z-(1-Z)^3h^2/6>.27\) and \(Yh/P<.01\). The inner
pairing subtracted in \(N\cdot e(n)\) is nonnegative by the convexity
argument above applied to the middle residual and \((\sin(n-t))_+\) on
\(I\). Thus \(N\cdot e(n)<0\).

At \(s=2\rho a^3\) use the test
\[.99P\,2LB_-^3>T(1+d+.01)+2(.16H+E_0).\] In \(N\cdot e(n)/\epsilon\)
the mass term is at least \(.99\pi s/\epsilon^3\) since
\(Y\epsilon^2/\pi<.01\). The tails cost at most \(T(1+d+.01)\) by the
angular separations and inverse correction. The inner term costs at most
\(2(.16H+E_0)\) by integrating \(4(z-x)\) on \([0,z]\). This proves
positivity. By (E.1) both faces admit descent, so \(0<s<2\rho a^3\).

\textbf{Scale.} Define \[D_b=v_b\max(|1-Lt|,|1-H/4|)/2+hYW/(2P),\qquad
 \beta=\frac{b+D_b+A}{4Lt^2-b-D_b-A}.\] The denominator is positive and
the rational bound is \[U_b=\min(1,\beta)D_b+A+G/(2C_*)<b .\] We have
\(|D'|\le D_b\). In \(\tau c_1,w c_2\) the leading terms are both
\(2\rho p^2\) and the remaining absolute errors sum to at most
\(b+D_b+A\). Thus \(|\tau c_1-w c_2|/(\tau c_1+w c_2)\le\min(1,\beta)\).
Vary \(\epsilon\) at fixed \(\tau,z,s\). The derivative from (E.1) is
\[-\tau c_1U_1-wc_2U_2+(z-\tau)H_s\] in the units of (E.1). After
division by \(\tau c_1+w c_2\ge2C_*\) it differs from \(-u\) by at most
\(U_b\). If \(|u|>U_b\), changing \(\epsilon\) in the direction of the
sign of \(u\) gives descent and decreases \(|u|\) since
\(du/d\epsilon=-a/\epsilon^2\). Therefore \(|u|\le U_b<b\) and this
derivative vanishes.

\textbf{Asymmetry.} On \(\eta=v_b\) we have \(p=t\) and
\[D'\ge v_b(1-Ht)/2-hYv_b(Ht+2U_b)/(2P)>A+G/(2C_*),\] where the strict
inequality is the rational test. Put
\[X_1=c_1U_1+(1-z)H_s,\qquad X_2=c_2U_2-zH_s .\] Stationarity in
\(\epsilon\) gives \(\tau X_1+wX_2=0\). On the other hand
\[\frac{X_1}{c_1}-\frac{X_2}{c_2}
 =U_1-U_2+H_s\left(\frac{1-z}{c_1}+\frac z{c_2}\right)
 \ge2D'-2A-\frac G{2C_*}>0 .\] All weights and both \(c_i\) are
positive. Hence \(X_1>0>X_2\). Increasing \(\tau\) at fixed
\(\epsilon,z,s\) changes \(l,r,n\) each at rate \(-\epsilon\), so (E.1)
gives derivative \(\epsilon(X_2-X_1)<0\) in its units. This moves
\(\eta\) inwards. Since \(|u|<b\), the induced change of \(u\) is
feasible for every sufficiently short step. Reflection takes
\((\eta,z)\) to \((-\eta,1-z)\) and excludes the opposite face.

\textbf{Position of the third row.} Put \(y=1-Z\). The last face test is
\[L[4j^2(ky-(1+2k)y^2/2)-v_b t]>
 v_b[2U_bY+(Y-1)H/4]+F_0 .\] At \(z=Z\), zero mean and \(Z>k\) give
\[-4\int_0^Z P_\tau=4(1-w)^2[wy(1-y)-y^2/2].\] The derivative in \(w\)
has sign given by \((1-3w)y(1-y)+y^2\), decreasing through at most one
zero. The minimum occurs at an endpoint. Subtracting the value at \(j\)
from the value at \(k\) gives \(4v_b[y^2/2-ty(1-y)]<0\) since
\(y\le .29\), \(t>.238\). Also \(|\eta|p\le v_b t\) since \(x(1-x^2)\)
increases up to \(.216\). Thus \[M\ge-\rho v_b t-v_b[2U_bY+(Y-1)H/4].\]
The bracket multiplying \(L\) in the test is positive, so we may replace
\(L\) by \(\rho\). The estimate with \(F_0\) gives \(N\cdot v(n)>0\). As
\(dn/dz=\epsilon\) and \(s>0\), decreasing \(z\) gives descent.
Reflection excludes \(1-Z\).

\paragraph{Reconstruction and arbitrary width}

At this interior minimum \(l,r,n,s\) are free local coordinates since
\(\epsilon=r-l\), \(\tau=-l/\epsilon\), \(z=(n-l)/\epsilon\). By (E.1)
and \(c_i>0\) both \(U_i\) vanish. Put
\[A_s=T_*+se(n)-D_0,\qquad u_l=(A_s-C)/2,\qquad u_r=(A_s+C)/2 .\] Near
\(l\) the inner expression minus the exterior continued at \(t+\pi\)
equals \(2u_l\cdot v(t)\) by substitution. Near \(r\) the exterior minus
the inner equals \(2u_r\cdot v(t)\). Continuity gives the prescribed
lines, and \(v'=-e\) gives derivative jumps \(-2u_i\cdot e(i)\) for
\(i=l,r\).

At \(l\) the inner derivative differs from \(-2\rho w^2(1+2\tau)\) by at
most \[2H(.21)h^2+2m_0(1+.21h^2)<.01\] by the derivative estimate and
\(|P_z'|\le1\). The exterior derivative differs from
\(2\cos(\epsilon d_1)\) by at most
\[2s+|D_0|\le 2m_0+Y(Th^2/P+m_0)<.002\] by the formula for \(B_0\) and
\(\|\mathbf1-2J\|\le1\). Both strict bounds are rational tests.
Reflection gives the estimates at \(r\) with \(\tau,w\) exchanged.
Taking negative half jumps and using \(\cos(\epsilon d_i)\ge1-h^2/2\)
gives positive lengths at least
\[.98+\rho w^2(1+2\tau),\qquad .98+\rho\tau^2(1+2w)\] respectively. The
reconstructed configuration attains \(\Psi=4\pi\mathcal L\). Every
sufficiently close actual planar configuration has its four coordinates
in the box and its numerator dominates the corresponding projected
value. Thus we have planar local minimality. The continuous residual has
\(q(n)=2\epsilon R(z)<0\), so the loss is positive.

By Appendix D, Lemma 1, the loss is \(C^2\) here and the normal blocks
of \(2\pi\nabla^2\mathcal L\) are
\[C_{ij}=\pi-\operatorname{dist}(t_i,t_j)-\delta_{ij}q(t_i)/s_i\] with
angular distance on the circle. At the left row the deduction divided by
\(\epsilon\) is at most \(2\tau/(1+2\tau)+2E_0/.98\), and at the right
interchange \(\tau,w\). The tests \(2k/(1+2k)<.55\) and
\(2E_0/.98<.001\) make both less than \(.6\). Before deduction the
forward block has least eigenvalue \(\epsilon\), so at least
\(.4\epsilon\) remains. The third diagonal exceeds \(\pi\) and both
couplings are at most \(\epsilon\). Its Schur complement exceeds
\(\pi-2\epsilon^2/(.4\epsilon)>0\). Normal derivatives vanish at all
planar configurations by reflection. Continuity and integration twice
along normal segments give full local minimality.

Finally use the splitting argument of Appendix D, Lemma 1. Split the
third row in any positive proportions. Write nearby parts as
\(p_i y+z_i\) where \(y\) is their sum, the \(p_i\) are the proportions
of their projections on the original direction, and the \(z_i\) are
perpendicular to that direction and sum to zero. At \(z_i=0\) the first
variation in these variables vanishes for every nearby merged
configuration since the gates agree.

At the split the squared gate variation cancels and the remaining planar
tangent and normal coefficients in the Hessian are \(-q(n)/(\pi s_i)\)
and \(-q(n)/(2\pi s_i)\), both positive. Integration twice gives
minimality for each fixed split. This proves existence for every stated
width.

\subsection{Converse}

Assume a local minimum of positive loss with \(m\ge4\),
\(4.195\le\rho\le4.8\) and \(0<a\le2\cdot10^{-5}\). The reduction above
gives nonzero planar rows. By Appendix D, Lemma 1 the planar Hessian
satisfies
\[2\pi\mathbb E\left(\sum_i1_{\{w_i\cdot X>0\}}h_i\cdot X\right)^2
 -2\sum_i q(t_i)(h_i\cdot v(t_i))^2/s_i\ge0 .\] A single unit tangent
gives \(q(t_i)\le\pi s_i/2\). Opposite tangent changes in two copies
exclude repetition wherever \(q>0\). Merge equal rays, recording their
multiplicities. Minimality persists since a change of a merged row can
be embedded at the original proportions.

\paragraph{Step 1. There is a reverse ray}

Call angles in \((-a,a)\) central and angles \(\pi+n\) with \(|n|<a\)
reverse. Count lines modulo \(\pi\). One line is impossible. Its teacher
value in \(q\) is positive and its student deduction zero, so at most
two rows could lie on it.

\textbf{1.1. At zero mismatch all occupied values are positive and all
lines are interior.}

We use the following fixed angle conclusions of Appendix D, Lemma 2. If
\(D_0=0\) both lifts of each line have zero force. Every consecutive gap
has a convex plot and two zero moments, so it vanishes or has positive
endpoints and an interior teacher line. A zero gap propagates and gives
zero loss. Hence all occupied values are positive and all lines lie
inside the open teacher arc modulo \(\pi\), since on the complementary
closed sector \(q\le|D_0\cdot v|\).

\textbf{1.2. At nonzero mismatch there are at most two complementary
lines, and a switch between them forces nonswitches on both outer
edges.}

For \(D_0\ne0\) an antipodal pair is impossible by the force sum. Mark a
lift occupied or vacant. The forces are zero and \(D_0/2\) respectively.
Switches are changes of mark between consecutive lines, odd in number
per period since marks reverse after \(\pi\).

We detail the comparison of Appendix D, Lemma 2 on a switching gap of
length \(0<g<\pi\). Start at the occupied lift of one end and take axes
along that ray and towards the gap. This allows either sense of
rotation. Write \((d_0,p_0)\) for \(D_0\) in these axes, \(s=\sin g\),
\(c=\cos g\) and \(\Delta=g^2-s^2\). The force change gives
\(\int_0^g qv=\pi D_0/2\) in these coordinates. Subtract
\(v^TM^{-1}D_0\) with \[M=\frac2\pi\int_0^g vv^T
 =\frac1\pi\begin{pmatrix}g-sc&-s^2\\-s^2&g+sc\end{pmatrix}.\] The
remainder has a convex plot and zero moments, hence nonnegative
endpoints. Inversion gives
\[q(0)\ge A d_0+B p_0,\qquad q(g)\ge -L d_0-J_1p_0,\qquad
 (A,B,L,J_1)=\frac{\pi}{\Delta}(s^2,g-sc,gs,s-gc).\] Here \(B>1\) since
the eigenvalues \((g\pm s)/\pi\) of \(M\) are below one, and \(L>s\)
since \(\Delta<\pi g\). Also \(J_1>|c|\). For \(g\le\pi/2\) use
\(s-gc=\int_0^g t\sin t\,dt\ge2g^3/(3\pi)\) and \(\Delta\le g^4/3\) by
the cubic sine bound. For \(g>\pi/2\) use
\(\Delta(J_1+c)=\pi s-c(g(\pi-g)+s^2)>0\).

At a line between two switches suppose \(q(0)\le |p_0|\). Choose first
the side with \(p_0\ge0\). Then \(-A d_0\ge(B-1)p_0\) and \(d_0<0\)
since \(D_0\ne0\). On a side with \(p_0\le0\) the far bound exceeds
\(|cp_0-sd_0|\) directly. On a side with \(p_0>0\) substitute the bound
on \(-d_0\) and use \[\begin{aligned}
 (L-s)(B-1)-A(J_1+c)&=s((\pi-g)^2-s^2)/\Delta>0,\\
 (L+s)(B-1)-A(J_1-c)&=s(\pi^2-g^2+s^2)/\Delta>0 .
\end{aligned}\] Thus both neighbours have \(q>|D_0\cdot v|\). In
particular a negative value has strictly positive neighbours since it
cannot abut a nonswitch by the convexity and moment argument.

On the closed complementary sector \([a,\pi-a]\) all lines satisfy
\(q\le|D_0\cdot v|\) since all teacher projections on \(v\) have one
sign. In a consecutive triple there, a nonswitch gap would vanish by its
zero moments and absence of interior teachers. The strictly downward
middle corner would give a negative neighbour of zero, impossible. Two
switches violate the comparison at the middle line. Thus there are at
most two lines in this sector. If the gap between them is switching,
both adjacent gaps are nonswitching by the comparison at either end.
This includes lines at the sector endpoints.

\textbf{1.3. With one switch all occupied values are positive and the
occupied arc omits a teacher ray.}

For exactly one switch, cut at that gap and take the short occupied lift
\([b,c]\). As in the first proof paragraph of Appendix D, Lemma 3, on
\(E'=[c,b+\pi]\) all student gates at \(v(t)\) are inactive and
\(\int_{E'}qv=\pi D_0/2\). Hence
\[|D_0|^2=(2/\pi)\int_{E'}q(2f^*(v)-q).\] A vanishing inner gap would
propagate through the lift and give \(q\le0\) on \(E'\) by convexity, a
contradiction. Thus occupied values are positive and every inner gap
needs an interior teacher. The lift cannot contain all teacher rays
since \(f^*(v)\) would vanish on \(E'\).

\textbf{1.4. In the absence of a reverse ray at most three rows are
possible.}

Suppose now that no reverse ray occurs. At zero mismatch only central
rays remain and only the middle teacher can separate them, so at most
two rows occur. At nonzero mismatch, if there are no central rays there
are at most two lines and hence one switch, again with no repetitions.

Otherwise go from the last central ray to the antipode of the first. All
switches of a period occur on this path, whose end marks are occupied
and vacant. Zero or one intermediate line gives one switch. Two
intermediate lines with equal marks also give one switch but their gap
would need an interior teacher.

With different marks the outside edges are nonswitching. The pattern is
occupied, occupied, vacant, vacant. If the intermediate angles are
\(b_1<b_2\), the occupied lift then extends from \(b_2-\pi\le-a\) to
\(b_1\ge a\). This contains all teachers.

Thus the only possible cases have one switch and at most one
complementary line. There are at most two central rays since each
intervening gap needs a teacher. Positivity forbids repetitions,
contradicting \(m\ge4\).

\paragraph{\texorpdfstring{Step 2. A nonempty forward group carries
all but at most \(1650a^3\) of the
length}{Step 2. A nonempty forward group carries all but at most 1650a\^{}3 of the length}}

Fix a reverse ray \(\pi+n\). Take as forward group all rays with
principal angle of magnitude at most \(.2\). Its noncentral rays are
called extensions. Write \(S\) for the total length outside the group.
Then
\[S\le1650a^3\le .033a^2 .                                      \tag{E.2}\]
In fact \[K(\pi-x)=\pi^{-1}\int_0^x t\sin t\,dt
 \le x^3/(3\pi),\qquad K(\pi-x)\ge (x^3/3-x^5/30)/\pi .\] The teacher
cubic sum at the fixed ray is \((a+n)^3+(a-n)^3+\rho|n|^3\le12.8a^3\).
Every outside ray has distance at most \(\pi-(.2-a)\) from it, by the
triangle inequality about \(\pi\). At \(x=.19998\) the lower bound
exceeds \(.00083\). The radial equation and
\(12.8/(3(3.14)(.00083))<1650\) give (E.2). If the group were empty then
\(q(n)\ge2\sin a\cos n-S\ge\sin(2a)-S>\pi S/2\), contrary to the tangent
test.

\paragraph{Step 3. The exterior moment determines the mismatch}

For group extremes \(l,r\) take \(I=[l,r]\), \(E=[r,l+\pi]\),
\(J=\pi^{-1}\int_I vv^T\). For outside rows write
\(H_i(t)=(e(t_i)\cdot v(t))_+\) and \(G=f^*(v)-\sum_{\rm out}s_iH_i\).
The exact exterior identities of Appendix D, Lemma 4 are
\[q|_E=QG=2G-D_0\cdot v,\qquad
 D_0=(2/\pi)(\mathbf1-J)^{-1}\int_E Gv .\] Indeed the forward gates are
inactive and \(\int_E qv=\pi(F(l+\pi)-F(r))=\pi D_0/2\), also when
\(l=r\). Substitution gives the formula and shows that \(Q\) is
self-adjoint by symmetry of the inverse. If \(T_e\) is the sum of
teacher masses times squared distances to \(I\), then
\[|D_0|\le .64T_e+3S .                                           \tag{E.3}\]
Each teacher outside \(I\) contributes a sine tail with integral per
unit mass \(1-\cos u\le u^2/2\) for its distance \(u\), and
\(\int_E H_i\le2\). Thus the bound is \((T_e+4S)/(\pi-.4)\) or smaller.
Here and below these formulas hold also for an enlarged group of span at
most \(.4\) in \([-.36,.36]\) containing the original group, with the
corresponding outside sum.

\paragraph{Step 4. Each forward gap gives a signed endpoint
estimate}

On a gap of length \(h\) between consecutive forward rays the forces
agree. The projection formula gives the contribution to \(q/2\) at an
endpoint from a teacher of mass \(p'\) at distance \(x\) inside the gap
as
\[p'x(1-x/h)^2(1+\theta),\qquad |\theta|\le .16h^2 .             \tag{E.4}\]
There is no contribution from teachers at the endpoints. Outside student
corners enter with a minus sign and deduct between zero and
\(.4(.17)S\le S\) in total by the endpoint and supremum bounds. No
exclusion of intervening antipodal lifts is required.

\paragraph{Step 5. There is a central ray}

Otherwise extensions on both sides use both complementary lines, so both
endpoints of the gap across zero are extreme. Here \(T_e=0\) and
\(q/2\le1.5S\) at each by the exterior formula. At the nearer endpoint
the middle teacher gives at least \((1-.16(.4)^2)\rho a/4>.24\rho a\) by
(E.4), exceeding \(2.5S\).

If all extensions are on one side reflect to the right and put
\(g=l\ge a\). Now \(T_e=(2+\rho)g^2+2a^2\le8.8g^2\), so
\(|D_0|\le(.64(8.8)+.099)g^2<5.8g^2\). Horizontal balance gives forward
length at least \(\rho+2\cos a-5.8(.2)^2-S>5\). Vertical balance then
gives \(|D_0|\ge5\sin g-S>5.8g^2\), using \(g\le .2\),
\(\sin g\ge g-g^3/6\) and \(S\le .033g^2\). This is impossible.

\paragraph{Step 6. The compensated equation bounds an exterior
pairing}

Let \(\delta\) be the greatest distance of a teacher from its nearest
forward ray. We have \(\delta\le2a\) and \(T_e\le6.8\delta^2\). Write
\(H=(\sin(t-n))_+\) for the fixed reverse gate at \(v(t)\). Then
\[2\sum_{\rm out}s_i\int_E H_i QH
 =2\int_E f^*(v)QH+\int_I q|\sin(t-n)|
 \le 6.8\delta^2\left(\sup_{\rm tails}|QH|+.136\right),\] taking the
supremum to be zero for empty tails.

For the identity use the compensated variation of Appendix D, Lemma 4,
equation (E.2). Increase the fixed reverse length at unit speed and
change one forward vector by the opposite vector increment, fixing
\(D_0\). Its inner variation is sinusoidal on each forward gap and pairs
to zero. The reverse row contributes \(-|\sin(t-n)|\) there. On \(E\)
the total variation of \(q\) is \(-2H\) by inactivity and fixed
mismatch. The differentiated integral of \(q^2\) has cancelling boundary
terms by continuity and periodicity. Stationarity gives
\(2\int_E qH+\int_I q|\sin(t-n)|=0\). Substitute \(QG\) and use
self-adjointness.

On each gap the outside corners contribute nonpositively to the inner
pairing by the convexity test for absolute sines.

For a teacher move the orthogonal projection residual operator to the
test. Its residual has supremum at most \(2(.4)(.17)=.136\), also when
the test is sinusoidal. Subtract the sinusoidal continuation from the
longer side of the teacher corner. The remainder on the shorter side of
width \(b\) has area \(2(1-\cos b)\le b^2\le\delta^2\) since the
endpoints are consecutive. Sum over teachers and use the tail area
estimate of Step 3. This proves the bound, also for the enlarged groups
of Step 3 with \(\delta\) recomputed.

\paragraph{\texorpdfstring{Step 7. The reverse test after applying
\(Q\) is close to
sine}{Step 7. The reverse test after applying Q is close to sine}}

For the original group,
\[|QH-\sin t|<.015\quad(t\in E),\qquad |QH|<.016\quad\text{on the teacher tails}.\]
Indeed \(\|Q\|_{\infty\to\infty}\le2+2/(1-.4/\pi)<5\) by the exterior
formula and \(|E|\le\pi\). Replacing \(H\) by \(\sin(t-n)\) costs at
most \(2a\) before applying \(Q\) since \(r\ge-a\), \(l\le a\). On a
sinusoid \(c\cdot v\) the output coefficient is \((\mathbf1-J)^{-1}c\),
by \(\int_E vv^T=\pi(\mathbf1/2-J)\). Thus for \(c=-e(n)\) the change
has norm at most \(\int_I|t-n|\,dt/(\pi-.4)\). Replacing \(\sin(t-n)\)
by \(\sin t\) costs another \(a\). The total is bounded by
\[11a+(.04+.4a)/(\pi-.4)<.015\] since \(\int_{-.2}^{.2}|t|\,dt=.04\).
Tail angles lie within \(a\) of zero or \(\pi\) since there is a central
ray.

More generally if \(|QH-\sin t|\le b\) with \(b\le .025\), the negative
part of \(H_i QH\) has integral at most \(b^2/.99+2a\). On \([0,\pi]\)
only distances below \(.03\) from the ends can contribute. There
\(\sin t\) is at least \(.99\) times the distance, so the two triangles
have total area \(b^2/.99\). Outside this interval the excess length is
at most \(2a\) and \(|QH|\le a+b<1\) there.

\paragraph{Step 8. The total outside length satisfies the relative
estimate}

\[S\le4000\delta^2 .                                             \tag{E.5}\]

For each outside angle reflect the picture if necessary so that its
principal angle is \(g\in[.2,\pi]\). Reflection sends the exterior
parameter to \(\pi-t\), preserving the pairings by the vector formula
for \(Q\). Use \(l,r\) in that orientation.

If \(r\le .04\), then \([.04,.16]\subset E\). On it
\(H_i=\sin(g-t)\ge\sin(.04)>.0399\) and \(\sin t\ge .99t\). Step 7 gives
\[\int_E H_iQH\ge .0399(.12)(.099-.015)-.015^2/.99-2a>.00013 .\] If
\(g\ge .36\), then \([.24,.32]\subset E\) for every \(r\le .2\). On it
\(H_i>.039\) and \(\sin t>.237\), giving
\[\int_E H_iQH\ge .039(.08)(.237-.015)-.015^2/.99-2a>.00042 .\] If these
cases cover all outside angles, Step 6 gives (E.5) since
\(.152(6.8)/.00026<4000\).

Otherwise fix an orientation with \(.04<r\le .2<g<.36\). The two
distinct complementary lines \(r,g\) exhaust the allowance of Step 1 and
force \(D_0\ne0\). There are no antipodal copies. Thus \(l\) is central
and adjoining \(g\) to the forward group leaves only reverse rays
outside. Denote their length by \(S'\) and use \(I',E',Q'\) for the
enlarged group. Its span is below \(.36002\) and \(\delta\) is unchanged
since a central ray is closer than \(g\) to each teacher. In Step 7 we
may now use \[\int_{I'}|t-n|\,dt\le(.36^2+a^2)/2+.4a,\qquad
 11a+\frac{(.36^2+a^2)/2+.4a}{\pi-.4}<.025 .\] Thus \(|Q'H|<.026\) on
the tails. On \([.5,1.5]\subset E'\) each remaining gate is at least
\(\sin(.5-a)>.479\) and \(Q'H>.454\). Every remaining pairing exceeds
\(.479(.454)-.025^2/.99-2a>.18\). Step 6 yields
\[S'\le (.136+.026)6.8\delta^2/.36\le3.1\delta^2 .\] Since \(S'>0\),
\(\delta>0\) in this case. On \([r,g]\) the residual has zero moments
and no interior corner, hence is identically zero. At \(g\) there is no
teacher or antipodal student. The right derivative has absolute value at
most \(2S'+|D_0|\) by the enlarged exterior formula since no teacher is
active immediately to the right.

The derivative jump is \(-2s_g\), where \(s_g\) is the entire length at
\(g\). Using (E.3) for the enlarged group gives
\[S=S'+s_g\le2S'+|D_0|/2\le3.5S'+.32(6.8)\delta^2<14\delta^2 .\] This
proves (E.5) in all cases.

\paragraph{\texorpdfstring{Step 9. The greatest nearest distance
exceeds \(.04a\)}{Step 9. The greatest nearest distance exceeds .04a}}

The fixed reverse row and (E.5) exclude \(\delta=0\). Suppose
\(0<\delta\le .04a\). By (E.3) and (E.5),
\[S/\delta\le4000(.04)a\le .0032,\qquad
 |D_0|/\delta\le(.64(6.8)+12000)(.04)a<.01 .\] Choose a teacher
attaining \(\delta\) and a nearest forward ray. On the incident side
containing that teacher, an inner gap gives \(q/2\ge .24\delta-S\) at
the ray by (E.4), since \(\delta/h\le1/2\) and \((1-.16(.4)^2)/4>.24\).
An exterior side gives \(q/2\ge\sin\delta-S-|D_0|/2\).

On the opposite side every other teacher is at least \(.96a\) from this
ray. An inner gap there can have only teachers within \(\delta\) of its
far end, hence at most one. If present, the gap has length at least
\(.96a\) and (E.4) gives
\[q/2\le 1.026(4.8)\delta^2/(.96a)\le .2052\delta .\] An exterior side
there has no teacher tail at the ray since any such teacher would be
farther than \(\delta\) from all forward rays. It gives
\(q/2\le |D_0|/2\). Both upper bounds contradict the lower bounds by
continuity.

\paragraph{\texorpdfstring{Step 10. Some central value satisfies
\(q/(2a)>.0095\)}{Step 10. Some central value satisfies q/(2a)\textgreater.0095}}

Take a nearest ray as in Step 9. Now \(T_e\le27.2a^2\) and
\(S/a\le .033a\le6.6\cdot10^{-7}\). In an inner gap the lower bound
divided by \(a\) exceeds \(.24(.04)-S/a>.0095\). On the exterior the
corresponding lower bound is \[\sin(.04a)/a-.32(27.2)a-2.5S/a>.0095 .\]
An extreme extension has only the upper bound
\(|D_0|/(2a)\le .32(27.2)a+1.5S/a<.0095\) since the teacher gates vanish
on that side. Between two extensions on the same side there is no
interior corner by the complementary line count, so zero moments give
zero throughout. These exhaust the extensions because there is a central
ray.

\paragraph{Step 11. There are at most two central rays}

Write \(Q_i=q(t_i)/(2a)\) at forward rays. A gap between central rays
with a positive endpoint must contain zero strictly by (E.4). If there
are several central rays, the one from Step 10 must therefore abut the
unique such gap. Denote the endpoint angles by \(-ax,ay\), \(0<x,y<1\),
and put \[\lambda=x+y,\quad \tau=x/\lambda,\quad w=y/\lambda,\quad
 A_1=\rho xw^2,\quad A_2=\rho y\tau^2,\quad \kappa=3\cdot10^{-10}.\] By
(E.4), since \(.16(2a)^2<\kappa\),
\[(1-\kappa)A_i-S/a\le Q_i\le(1+\kappa)A_i .\] Now
\(A_1^2/A_2=\rho y w^2\le4.8\) and \(A_2^2/A_1=\rho x\tau^2\le4.8\). The
other endpoint thus has
\[Q_i\ge(1-\kappa)(.0095/(1+\kappa))^2/4.8-6.6\cdot10^{-7}>.000018 .\]
Both endpoints are positive, so neither admits another central gap.

\paragraph{Step 12. An extension bounds the teacher contributions at
its end of the gap}

On a side with extensions take the gap of length \(h\) from the
outermost central ray to the nearest extension. Its extension endpoint
is extreme or lies against a gap with zero residual by Step 10. By (E.3)
its \(Q_i\) is at most \(.32T_e/a+1.5S/a\). Thus the sum of teacher
contributions at that endpoint in units of \(q/(2a)\) is at most
\[.32T_e/a+2.5S/a\le a(.32T_e/a^2+.0825) .                    \tag{E.6}\]
This includes any outside deduction from (E.4). If a teacher is at
distance \(ad\) from the central end, put \(b=ad/h\). At \(b=0,1\) there
is no contribution. For \(0<b<1\) the ratio of its extension
contribution to its central contribution is at least \(.98 b/(1-b)\),
since \(h\le .20002\) and \[1-.16h^2>.993,\qquad 1+.16h^2<1.007,\qquad
 (1-.16h^2)/(1+.16h^2)>.98 .\]

\paragraph{Step 13. With two central rays the outer distances
satisfy two approximate equations}

In this case put \(d_1=1-x,d_2=1-y\), in units of \(a\). We claim
\[|1-\lambda\tau(1+\rho w^2)|<.0081,\qquad
 |1-\lambda w(1+\rho\tau^2)|<.0081 .\] On an unextended side
\(T_e\le2a^2\) and the exterior gives
\[|Q_i-d_i|\le .64a+2.5S/a+a^2/6<.00002 .\] On an extended side
\(T_e\le a^2 d_{\rm other}^2\) and (E.6) is at most \(.403a\). Only the
outer teacher contributes. Since \(Q_i>.000018\), its fraction
\(b=ad_i/h\) is strictly between zero and one, and
\[b/(1-b)\le .403(2\cdot10^{-5})/(.98\cdot .000018)<.457,\qquad b<.32 .\]
Thus \(Q_i\ge .45d_i-S/a\) by \(.993(.68)^2>.45\). Combining both types
of side with Step 11 gives \[4.801x\ge .45(1-x)-.00002,\qquad
 4.801y\ge .45(1-y)-.00002 .\] Consequently
\(x,y\ge .44998/5.251>.085\). The function \(x(y/(x+y))^2\) increases in
\(y\), and for fixed \(y\) its only interior extremum in \(x\) is a
maximum at \(x=y\). The smaller endpoint value for \(y=.085\) occurs at
\(x=1\). Both \(A_i\) are therefore at least
\(4.195(.085/1.085)^2>.025\), so \(Q_i>.024\).

For an extended side the ratio estimate now gives
\(b<.403(2\cdot10^{-5})/(.98(.024))<.00042\). Hence
\[.992d_i-S/a\le Q_i\le1.007d_i\] since \(.993(.99958)^2>.992\).
Combining with Step 11 gives \(|d_i-A_i|\le .008+2S/a+4.8\kappa<.0081\),
also valid on an unextended side by its tighter bound. Substitution
proves the claim.

\paragraph{Step 14. With two central rays neither side is extended}

Set \(\eta=w-\tau\), \(p=\tau w=(1-\eta^2)/4\). Adding and subtracting
the expressions in Step 13 gives \[|2-\lambda(1+\rho p)|<.0162,\qquad
 \lambda|\eta|\,|1-\rho p|<.0162 .\] Thus \(\lambda>1.9838/2.2>.9\). If
\(|\eta|\ge .46\) then \(p\le .1971\) and the second left side is at
least \(.9(.46)(1-4.8(.1971))>.022\). Hence \(\tau,w>.27\) and
\(p>.197\). Both \(A_i\) exceed \(4.195(.9)(.197)(.27)>.2\) and each is
at least \(27/73\) times the other.

The side estimates in Step 13 and Step 11 imply
\[\frac{(1-\kappa)A_i-S/a-.00002}{1.007}
 \le d_i\le
 \frac{(1+\kappa)A_i+S/a+.00002}{.992}.\] Using \(S/a+.00002<.000021\)
and \(A_i>.2\) gives \(d_i>.195\) and \[\frac{d_i}{d_{\rm other}}\ge
 \frac{.992}{1.007}\frac{1-\kappa-.000105}{1+\kappa+.000105}\frac{27}{73}>.36 .\]
On an extended side (E.4) gives at the extension at least
\[.993\,a d_i^2(1-b)/h\ge .993(.99958)a d_i^2/.20002>4.9a d_i^2 .\] But
(E.6) is at most \(a(.32d_{\rm other}^2+.0825)\) and
\((4.9-.32/.36^2)(.195)^2>.0825\). This is a contradiction.

\paragraph{Step 15. A single central ray has no left extension after
reflection to a nonnegative angle}

Write the angle as \(pa\), \(0\le p<1\). Suppose a left extension is
present. Only a right tail of width at most \(a\) can remain, so (E.6)
bounds the sum from the leftmost and middle teachers by \(.403a\). If
\(h\ge3a\) the leftmost teacher gives at least
\[.993(1+p)^2(a/h)/3>.403a\] since \(a(1+p)/h\le2/3\) and
\(h\le .20002\). Thus \(h<3a\). The middle teacher gives at least
\(.993\rho p^2/6\) because \(ap/h\le p/(1+p)\le1/2\). This includes
\(p=0\). Hence \(p^2\le6(.403)(2\cdot10^{-5})/(.993(4.195))\) and
\(p<.0035\).

Put \(b=a(1+p)/h\). The leftmost contribution at the extension is at
least \(.993(1+p)^2(a/h)(1-b)\), also at \(b=1\). It follows that
\[1-b\le3(.403)(2\cdot10^{-5})/.993<.000025,\qquad
 h/a\le1.0035/.999975<1.005 .\] Now the middle contribution there is at
least \(.993\rho p^2(.996)/1.005\), so \(p<.0015\) since
\(.993(4.195)(.0015)^2(.996)/1.005>.403(2\cdot10^{-5})\).

At the central end the middle contributes at most \(1.007(4.8)(.0015)\)
and the leftmost at most \(1.007(1.0015)(.000025)^2\). Their sum is
below \(.0095\), contradicting Step 10.

\paragraph{\texorpdfstring{Step 16. A single central ray is the
entire forward group and satisfies
\(|p|<.0001\)}{Step 16. A single central ray is the entire forward group and satisfies \textbar p\textbar\textless.0001}}

Keep the reflection of Step 15. On the left exterior the two teachers
give \[|Q_i-1-(1+\rho)p|
 \le .32(27.2)a+2.5S/a+6.8(8)a^2/6<.0002 .\] This uses (E.3),
\(T_e\le27.2a^2\), widths at most \(2a\) and the cubic sine error. A
right extension would imply \(Q_i\le1.007(1-p)\), so
\(p\le .0072/(2.007+\rho)<.002\). Its teacher contribution at the
extension is at most \[a[.32((1+p)^2+\rho p^2)+.0825]<.404a\] by (E.6).
The central value is at least \(.9998\), so
\(b=a(1-p)/h<.404(2\cdot10^{-5})/(.98(.9998))<.00042\). Just as in Step
14, the extension receives at least \(4.9a(1-p)^2\), a contradiction.
With neither extension, the right exterior value differs from \(1-p\) by
less than \(.0002\) by the same exterior estimate. Thus
\((2+\rho)p<.0004\), proving the claim.

\paragraph{Step 17. The outside gates have small total weighted
area}

The forward group now consists of one or two central rays, each
unrepeated by positivity. For an outside ray reflect to principal angle
\(g\in[.2,\pi]\). Then
\[\int_E H_i\le\min(2,(g+a)^2/2)\le31K(\pi-(g-a)).\] The integral over
any period of the positive sine is two. When \(g+a<\pi\) integrate
\((\sin(g-t))_+\) from \(-a\) up to \(g\), since the next positive
interval starts at \(g+\pi>l+\pi\). This gives the quadratic bound,
which exceeds two for \(g+a\ge\pi\). For \(g\le1\) use
\(t\sin t\ge .8t^2\) up to \(g-a\) in Step 2. The ratio is at most
\[\frac{3\pi(g+a)^2}{1.6(g-a)^3}
 \le\frac{3(22/7)(.20002)^2}{1.6(.19998)^3}<29.5\] by monotonicity in
\(g\). For \(g\ge1\) the lower kernel bound at \(.99998\) exceeds
\(.095\). Since the distance to the fixed reverse ray is at most
\(\pi-(g-a)\), the radial equation gives
\[\sum_{\rm out}s_i\int_E H_i\le31(12.8)a^3/(3\pi)<43a^3 .\]

\paragraph{\texorpdfstring{Step 18. The two tail sums determine
\(D_0\) up to
\(.001a^2\)}{Step 18. The two tail sums determine D\_0 up to .001a\^{}2}}

Let \(L_0,R_0\) be the sums of teacher masses times squared distances to
\(I\), divided by \(a^2\), on the left and right respectively. Both lie
in \([.038,1.01]\). For two rays use \(.195^2>.038\) from Step 14. For
one ray the sums up to reflection are \((1+p)^2+\rho p^2\) and
\((1-p)^2\) by Step 16. We claim
\[\left|D_0/a^2-(R_0-L_0)v(0)/\pi\right|<.001 .                \tag{E.7}\]
In the exterior moment of Step 3 each tail normal differs from its
signed vertical by at most \(a\), since its parameter is within \(a\) of
zero on the right or of \(\pi\) on the left. For a singleton at \(pa\)
with \(p>0\), the leftmost teacher gives width \((1+p)a\), the middle
teacher gives width \(pa\) and the rightmost gives width \((1-p)a\).
Thus the common bound on a width \(u\) is \(2a\). For each positive
width the integrated weight satisfies
\[0\le 1-\frac{2(1-\cos u)}{u^2}\le u^2/12\le a^2/3 .\] Thus the teacher
error before the inverse and the factor \(1/\pi\) is at most
\(2.02(a+a^2/3)\) and the outside term costs at most \(86a\) by Step 17.
With \(j_0=2a/\pi\) we have \(\|J\|\le j_0\) and \(|R_0-L_0|<1\). The
total error in (E.7) is at most
\[\frac{2.02(a+a^2/3)+86a+j_0}{\pi(1-j_0)}<.00057 .\] In particular
\(|D_0|<.33a^2\).

\paragraph{\texorpdfstring{Step 19. No occupied ray lies in the
complementary sector modulo
\(\pi\)}{Step 19. No occupied ray lies in the complementary sector modulo \textbackslash pi}}

Reflect such a ray to \(g\in[a,\pi-a]\). Then \([r,g]\subset E\). In the
exterior formula integrate against \(\cos t\) to get
\[a^{-2}\int_r^g q(t)\cos t\,dt
 =R_0-\frac{R_0-L_0}{\pi}\int_r^g\cos^2t\,dt+\mathcal E,
 \qquad |\mathcal E|<.005 .                                  \tag{E.8}\]
The right tail is included in full and the left tail is absent up to
endpoints. The integrated sine and cosine errors cost at most
\((1/3+1/2)a^2R_0\) after scaling. The other errors cost at most
\(.001\pi+86a\) by (E.7) and Step 17, giving a total below \(.00487\).
The main term is a convex combination of \(L_0,R_0\) since
\(g-r\le\pi\). It is at least \(.038\). But the integral vanishes by
equality of the endpoint forces, a contradiction.

\paragraph{Step 20. Every reverse line lies strictly between two
forward rays}

Suppose a reverse ray has \(g=\pi+n_i\) with \(n_i\le l\). At \(g\in E\)
the leftmost teacher gives \(q(g)\ge2\sin(n_i+a)-2S-|D_0|\). The
individual tangent test gives \(q(g)\le\pi S/2\). Consequently
\[2\sin(n_i+a)\le[(\pi/2+2).033+.33]a^2<.45a^2 .\] Since
\(0\le n_i+a\le2a\), the sine lower bound gives \(n_i+a\le2a^2\). The
computation in (E.8) now includes part of the left tail from \(\pi-a\)
to \(g\), of width at most \(2a^2\). Each active teacher there
contributes at most its mass times \((2a^2)^2/a^2\) in absolute value
after scaling, by integrating twice the sine from its own starting
point. The extra cost is at most \(27.2a^2\), keeping the total below
\(.005\). Again the forces cannot agree. Reflection excludes
\(n_i\ge r\) as well. Since a reverse ray exists, this excludes a
singleton and leaves two forward rays with every other ray reverse and
\(l<n_i<r\).

\paragraph{\texorpdfstring{Step 21. The two endpoint equations have
error below \(4\cdot10^{-6}\) in gap
units}{Step 21. The two endpoint equations have error below 4\textbackslash cdot10\^{}\{-6\} in gap units}}

All outside rays are within \(2a\) of the fixed reverse direction. Since
\(K(2a)\ge\cos(2a)>.99\), the radial equation gives
\(S\le12.8a^3/(3\pi(.99))<6a^3\). Use \(l=-\epsilon\tau\),
\(r=\epsilon w\), \(\epsilon=\lambda a\) and \(B=1/\lambda\). From now
on measure tail widths in gap units, so \(d_1=B-\tau\), \(d_2=B-w\).
Keep \(p=\tau w\) and reflect so \(\eta=w-\tau\ge0\). Step 14 gives
\(.9<\lambda\le2\), \(p>.197\), \(\eta<.46\). We have
\[|d_1-\rho\tau w^2|,\quad |d_2-\rho w\tau^2|<4\cdot10^{-6}.     \tag{E.9}\]
After division by \(2\epsilon\) the inner errors are bounded by
\(.07\rho\epsilon^2+.16S\) by projection. On the exterior the errors are
at most \((S+|D_0|/2+a^3/6)/\epsilon\) since each tail has width at most
\(a\). By (E.7) the sum of these bounds is at most
\[.07(4.8)(2a)^2+.16(6a^3)+(6a^2+.165a+a^2/6)/.9<3.68\cdot10^{-6}.\]
Adding and subtracting in (E.9) yields
\[|2B-1-\rho p|<8\cdot10^{-6},\qquad |\eta(1-\rho p)|<8\cdot10^{-6}.\]

\paragraph{\texorpdfstring{Step 22. The planar curvature test
excludes
\(\eta\le .001\)}{Step 22. The planar curvature test excludes \textbackslash eta\textbackslash le .001}}

Let \(s_1,s_2\) be the two forward lengths. In the planar Hessian above
use increments \(e((l+r)/2),-e((l+r)/2)\) on those two rows and zero
elsewhere. The difference of gates is supported on two wedges of width
\(\epsilon\) about the perpendiculars to the midpoint direction. In
angular coordinates from each wedge centre the squared projection is the
squared radius times \(\sin^2 t\). Integrating with angular weight
\(1/\pi\) after radial integration, the first term of the Hessian form
is \(4\int_{-\epsilon/2}^{\epsilon/2}\sin^2t\,dt\). The two tangent
projections have squared magnitude \(\sin^2(\epsilon/2)\). Thus
\[\frac{\int_{-\epsilon/2}^{\epsilon/2}\sin^2t\,dt}{\epsilon\sin^2(\epsilon/2)}
 \ge \frac{q(l)}{2\epsilon s_1}+\frac{q(r)}{2\epsilon s_2}.\] The left
side is at most \(1/[3(1-\epsilon^2/24)^2]<.334\) by the linear upper
and cubic lower sine bounds. If \(\eta\le .001\) then each
\(q(t_i)/(2\epsilon)\) on the right is at least
\[\rho(.24999975)(.4995)-.07\rho\epsilon^2-.16S>.1248\rho\] by
\(p=(1-\eta^2)/4\) and the inner estimate. Horizontal balance gives
\[s_1+s_2\le(\rho+2+.33a^2+6a^3)/\cos a<\rho+2.00001 .\] The reciprocal
sum is at least \(4/(s_1+s_2)\), so the right side exceeds
\(4(.1248)(4.195)/6.19501>.338\). This is impossible.

\paragraph{\texorpdfstring{Step 23. The asymmetry exceeds
\(.2155\)}{Step 23. The asymmetry exceeds .2155}}

By Steps 21 and 22, \(|1-\rho p|<.008\). This first gives \(\eta>.19\),
since \(4.195(1-.19^2)/4>1.008\). Hence \(|1-\rho p|<.000043\). In
particular \(\eta>.20\) since \(4.195(.24)=1.0068\). Applying Step 21
again gives \[|1-\rho p|<.00004,\qquad \eta>.2155\] because
\(4.195(1-.2155^2)/4=1.0000457878125\).

\paragraph{Step 24. The reverse force gives an incompatible upper
bound}

Write \(n=l+\epsilon z\) for the fixed reverse row, \(0<z<1\). Since
\(F(\pi+n)=F(l)=0\), \(F(n)=D_0/2\). Integrate \(\pi F'=qv\) from \(l\)
and project on \(v(n)\) to obtain \[\pi D_0\cdot v(n)/\epsilon^2
 =4\int_0^z \frac{q(l+\epsilon x)}{2\epsilon}\cos(\epsilon(x-z))\,dx .\]
The left side differs from \(d_2^2-d_1^2\) by less than \(.000032\).
Indeed on \(E\) each reverse gate is \(\sin(t-n_i)\), so the vector
formula for \(B_0\) in the existence proof applies with \(se(n)\)
replaced by \(\sum_{\rm out}s_i e(n_i)\). For each such unit vector the
direct projection on \(v(n)\) costs at most \(\epsilon\) and the inverse
correction at most \(2\epsilon^2/\pi\) since
\(\|Je(n_i)\|\le\epsilon^2/\pi\).

The teacher term has total weight at most \(2/.9^2\). Its inverse
correction has relative norm bound \(\epsilon/(\pi-\epsilon)\). Each
width is at most \(a\) and each signed normal has angular separation at
most \(2a\) from \(v(n)\) after reversing the left normals. The combined
absolute error is at most \[\frac{6\pi a^2}{.9}+12a^3+
 \frac2{.9^2}\left(\frac{2a}{\pi-2a}+\frac{a^2}{12}+2a^2\right)<.000032 .\]
On the right the projection estimate and \(1-\cos t\le t^2/2\) bound the
error from \(4\rho\int_0^zP_\tau\) by
\[4[.15(4.8)(2a)^2+.16(6a^3)]<5\cdot10^{-9}.\] Here \(.15=.07+.08\)
covers the projection and the cosine error using
\(\|P_\tau\|_\infty<.16\). The primitive starts and ends at zero. Its
minimum is at the right crossing since the signs of \(P_\tau\) are
successively positive, negative and positive. The last triangle has base
\(w/(1+2w)\) and height \(w\tau^2\). Therefore
\[4\rho\int_0^z P_\tau\ge -2\rho p^2/(1+2w).\] Using
\(d_2^2-d_1^2=-\eta(2B-1)\) gives
\[\eta(2B-1)\le 2\rho p^2/(1+2w)+.000033 .\] Replacing \(2B-1\) by
\(\rho p\) costs at most \(.46(8\cdot10^{-6})\) by Step 21. Divide by
\(\rho p^2>4.195(.197)^2>.16\) to get
\[\frac{\eta}{p}\le\frac2{2+\eta}+.00023 .\] But Step 23 gives
\[\frac{\eta}{p}>\frac{4.195(.2155)}{1.00004}>\frac2{2.2155}+.001 .\]
This contradiction proves the converse. \(\square\)

\subsection*{Scope}

The assertions give no classification in the open mass interval
\((4.194,4.195)\) or outside the stated ranges of mass and angle. They
do not establish a single transition mass as a function of angle, a rule
at such a transition or a quadratic bound on its displacement. The
converse gives no conclusion at width three. The existence assertion
gives neither uniqueness nor strictness nor positive definiteness of the
planar Hessian.

%% file: main.bbl
\begin{thebibliography}{99}
\bibitem{two} B. Li, M. Li, D. Wu, T. Wang. Gradient Descent on Two ReLU Neurons: Global Landscape and Bifurcation Dynamics. arXiv:2610.42118.
\bibitem{skip} J. P. Zimmermann, A. Balakin, M. Grillo, G. Loho. Removing spurious minima for planar features by skip connections. arXiv:2610.01728.
\bibitem{tian} Y. Tian. An Analytical Formula of Population Gradient for Two-Layered ReLU Network and Its Applications in Convergence and Critical Point Analysis. ICML 2017, arXiv:1703.00560.
\bibitem{common} I. Safran, O. Shamir. Spurious Local Minima are Common in Two-Layer ReLU Neural Networks. ICML 2018, arXiv:1712.08968.
\bibitem{mild} I. Safran, G. Yehudai, O. Shamir. The Effects of Mild Over-parameterization on the Optimization Landscape of Shallow ReLU Neural Networks. COLT 2021, arXiv:2006.01005.
\bibitem{sharp} J. Huang, B. Loureiro, S. Sarao Mannelli. Sharp Description of Local Minima in the Loss Landscape of High-Dimensional Two-Layer ReLU Neural Networks. ICML 2026, arXiv:2604.09412.
\bibitem{annihilation} Y. Arjevani, M. Field. Annihilation of Spurious Minima in Two-Layer ReLU Networks. NeurIPS 2022, arXiv:2210.06088.
\bibitem{poly} Y. Arjevani, J. Bruna, J. Kileel, E. Polak, M. Trager. Geometry and Optimization of Shallow Polynomial Networks. SIAM Journal on Applied Algebra and Geometry, 2026, arXiv:2501.06074.
\bibitem{effective} L. Huang, L. Pang, T. Wang, J. Lin. Local Attraction to Every Effective Width in Shallow ReLU Regression. arXiv:2612.36301, 2026.
\bibitem{plateau} T. Ding, D. Li, R. Sun. A Geometric Characterization of the Stationary Plateau for Two-Layer Neural Networks. arXiv:2606.04327, 2026.
\bibitem{repo} S. Senge. LAIF, topic relu-two-teacher-landscape. \url{https://github.com/ssenge/LAIF}.
\end{thebibliography}
